\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,booktabs,microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The cohomology ring of the first Frobenius kernel in characteristic two},
  pdfauthor={Lucas Wolff},pdfsubject={Algebraic groups and restricted cohomology},
  pdfkeywords={Frobenius kernel, restricted cohomology, algebraic group, Tate cohomology, Kostant cascade, good filtration, orbit closures, Frobenius splitting}}
\calclayout
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Dist}{Dist}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\GL}{GL}
\newcommand{\g}{\mathfrak g}
\newcommand{\bfr}{\mathfrak b}
\newcommand{\tfr}{\mathfrak t}
\newcommand{\m}{\mathfrak m}

\newcommand{\nfr}{\mathfrak n}

\newcommand{\cfr}{\mathfrak c}
\newcommand{\bG}{\mathbb G}
\newcommand{\bP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\kk}{\mathcal K}
\newcommand{\HH}{\mathrm H}
\newcommand{\TT}{\mathcal T}

\newcommand{\NN}{\mathcal N}
\newcommand{\II}{\mathcal I}
\newcommand{\LL}{\mathcal L}
\newcommand{\OO}{\mathcal O}
\newcommand{\RR}{\mathscr R}
\newcommand{\red}{\mathrm{red}}
\newcommand{\scov}{\mathrm{sc}}
\newcommand{\tate}{\widehat{\mathrm H}{}^0}
\newcommand{\dQ}{\mathrm d}
\newcommand{\dd}{\mathrm d}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\isoto}{\xrightarrow{\ \sim\ }}
\newcommand{\kzero}{k_{\mathrm{nil}}}
\newcommand{\cech}{\v{C}ech}

\begin{document}
\title[First Frobenius kernels in characteristic two]{The cohomology ring of the first\\ Frobenius kernel in characteristic two}
\author{Lucas Wolff}
\dedicatory{\normalfont\small\href{https://orcid.org/0009-0007-9259-3497}{ORCID: 0009-0007-9259-3497}}
\subjclass[2020]{Primary 20G10, 17B56. Secondary 14L24, 13D45, 20G05.}
\keywords{Frobenius kernel, restricted cohomology, algebraic group, Tate cohomology, Kostant cascade, good filtration, orbit closures, Frobenius splitting}
\begin{abstract}
For a connected reductive group \(G\) in positive characteristic,
the even cohomology spectrum of its first Frobenius kernel \(G_1\)
is known up to homeomorphism. What is the full ring at two?

Over any field \(k\) of characteristic two, for every isogeny type,
evaluation identifies \(\HH^\bullet(G_1,k)\) with \(k[\NN]^{G_1}\)
as graded \(G\)-algebras. Cup product becomes multiplication on
the reduced square-zero cone \(\NN\subset\Lie G\), graded by
polynomial degree.

Inversion has restricted squaring as quadratic term at \(1\). Its zeroth
Tate cohomology on \(k[G]\) is \(k[\II]^{G_1}\) for the reduced
involution variety \(\II\). Order at \(1\) in \(k[\II]\) filters this
algebra with associated graded \(\HH^\bullet(G_1,k)\) and a unique
\(G\)-algebra splitting.

Assume \(k\) algebraically closed. The Frobenius untwist of
\(\HH^\bullet(G_1,k)\) has a good filtration with one induced module
per self-dual dominant weight in its Kostant cascade degree.
Reduced tangent cones at \(1\) identify the orbit closure posets.
On each closure the \(G_1\)-invariants are normal, Gorenstein and
strongly \(F\)-regular.

A unique \(G\)-equivariant map \(E:\NN(k)\to\II(k)\) makes each
\(t\mapsto E(tx)\) a homomorphism of algebraic groups \(\bG_a\to G\)
with derivative \(x\). This \(E\) is bijective. We characterize when
it is an isomorphism of varieties.
\end{abstract}
\raggedbottom
\maketitle
\section{Introduction}\label{sec:intro}

At odd primes every odd cohomology class squares to zero. At two
the first Frobenius kernel of \(\SL_2\) has polynomial cohomology
on two degree-one classes, while that of \(\PGL_2\) has no odd
cohomology. What accounts for this difference?

Let \(G\) be connected reductive over an algebraically closed field
\(k\) of characteristic two, with Lie algebra \(\g\). For the relative
Frobenius \(F_{G/k}\) put
\[
   G_1=\ker(F_{G/k}:G\to G^{(1)}),\qquad
   H_G=\HH^\bullet(G_1,k)=\Ext^\bullet_{G_1}(k,k).
\]
The kernel \(G_1\) has just one geometric point. Do values on
square-zero elements of \(\g\) determine a class in \(H_G\)?
Which functions occur, and can we compute cup products by multiplying them?

The identity \((1+x)^2=1+x^2\) suggests looking on \(G\).
For \(\SL_m,\mathrm{Sp}_{2n}\), \(x\mapsto1+x\) identifies the reduced
square-zero and involution varieties. In general they need not be
isomorphic, yet both rings of \(G_1\)-invariants give \(H_G\).

Finite generation \cite[Thm.~1.1]{FS} underlies support theory
\cite[Thms.~5.2, 6.7 and Cor.~6.8]{SFBSupp}. For primes up to the
Coxeter number Achar and Riche \cite[Rem.~3.1]{AR} described the ring
problem as open in general. Topology misses nilpotents. At two,
\(k[u^2]\subset k[u]\) induces a homeomorphism on spectra.

\subsection{Evaluation and symbols}
Lemma~\ref{lem:bar} gives a polynomial model
\begin{equation}\label{eq:differential}
 Q=\Sym(\g^*),\qquad (\dQ\ell)(x)=\ell(x^{[2]})\quad(\ell\in\g^*),
      \qquad \HH^\bullet(Q,\dQ)=H_G.
\end{equation}
Linear forms generate \(Q\), so this specifies the degree-one
derivation \(\dQ\). The restricted square \(x^{[2]}\) is \(x^2\)
in any closed matrix embedding. Put
\[
       \NN=\{x\in\g:x^{[2]}=0\}_{\red},\qquad
       \II=\{y\in G:y^2=1\}_{\red}
\]
with the adjoint and conjugation actions, counting \(1\) as an
involution. Boundaries vanish on \(\NN\). After reduction, the proof
of Suslin--Friedlander--Bendel \cite[Thm.~5.11, (5.11.0)--(5.11.1)]{SFB} gives
\begin{equation}\label{eq:known-bounds}
               k[\NN]^2\subseteq(H_G)_{\red}\subseteq k[\NN],
\end{equation}
with \(k[\NN]^2\) the subring of squares (Lemma~\ref{lem:evaluation}).
We must rule out nilpotents in \(H_G\) and identify its image.

Inversion fixes \(\II\) and its quadratic term at \(1\) gives
\(\dQ\). On \(A=k[G]\) denote inversion by \(\sigma\), transfer by
\(\partial=1+\sigma\) and the ideal of \(1\) by \(\m_1\).
For \(a\in\m_1^q,\ q\ge0\), write \(\operatorname{in}_q a\) for
its class in \(\m_1^q/\m_1^{q+1}\).

\begin{lemma}[Leading terms]\label{lem:inversion-d}
For any smooth affine group in characteristic two, \(\partial\)
raises order at \(1\) by at least one and induces \(\dQ\) on the associated graded
algebra \(\gr_{\m_1}A=Q\). For \(a\in A^\sigma\cap\m_1^q\) the symbol
\(\operatorname{in}_q a\) is a cycle. If it is a boundary, adding
a transfer puts \(a\) in \(\m_1^{q+1}\).
Infinitesimal conjugation kills \(\HH^\bullet(Q,\dQ)\) and
\(A^\sigma/\partial A\).
\end{lemma}
\begin{proof}
Inversion acts by \(-1=1\) on the tangent space, hence trivially
on the associated graded. The next term is a derivation since
\(\partial(ab)=a\partial b+b\partial a+\partial a\,\partial b\).
In matrix coordinates \((1+Z)^{-1}=1+Z+Z^2\bmod\m_1^3\).
The entries of \(Z\) span the cotangent space and matrix squaring
gives restricted squaring. To cancel a boundary symbol of degree
\(q>0\), lift its primitive to \(b\in\m_1^{q-1}\) and add
\(\partial b\).

For \(z\in\g\), polarizing \(x^{[2]}\) gives the action
\(\dQ\iota_z+\iota_z\dQ\) on \(Q\), where \(\iota_z\) differentiates
along \(z\). Inversion exchanges the left and right invariant
derivatives \(L_z,R_z\), so on \(a\in A^\sigma\) the action is
\((L_z+R_z)a=\partial(L_z a)\).
\end{proof}

Transfers form an ideal of \(A^\sigma\) vanishing on \(\II\).
Conjugation acts on the filtered Tate algebra
\[
  \TT_G=\tate(C_2,A)=A^\sigma/\partial A,\qquad
  F^q\TT_G=\im(A^\sigma\cap\m_1^q\longrightarrow\TT_G),
\]
with \(\m_1^q=A\) for \(q\le0\). It suffices that \emph{one}
\(\sigma\)-fixed representative have order \(\ge q\).

On \(\SL_2\) and its Lie algebra write
\(\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)\)
and \(\left(\begin{smallmatrix}h&u\\v&h\end{smallmatrix}\right)\),
so \(a-1,b,c\) have symbols \(h,u,v\). Then
\(\dQ u=\dQ v=0,\ \dQ h=h^2+uv\), so writing \(Q\) on \(1,h\)
over \(k[u,v,h^2]\) gives \(H_G=k[u,v]\).

Inversion fixes \(b,c\) and swaps \(a,e\). By
\(a(a+e)=(a+1)^2+bc\), \(b^3+\partial a\) starts with the boundary
\(h^2+uv\). Cancelling leaves \(b^3\) with symbol \(u^3\).
Restriction to the upper unitriangular subgroup kills transfers
and confirms order three.

Both evaluations land in \(G_1\)-invariants by
Lemma~\ref{lem:inversion-d} and \(\Dist(G_1)=u(\g)\).
For symbols to descend, every nonzero transfer must start with a boundary
(Theorem~\ref{thm:relative}). Does every homogeneous class lift to a
fixed function?

\begin{mainthm}[Evaluation and symbols]
Restricting cycles and fixed functions\label{thm:main} gives natural
\(G\)-algebra isomorphisms
\begin{equation}\label{eq:infinitesimal}
      H_G\isoto k[\NN]^{G_1}=k[\NN]^\g,\qquad
      \TT_G\isoto k[\II]^{G_1}=k[\II]^\g .
\end{equation}
The first identifies cohomological and polynomial degrees.
Order at \(1\) on \(k[\II]\) induces \(F\), a separated multiplicative
filtration with natural graded \(G\)-algebra isomorphism
\begin{equation}\label{eq:main}
  \gr_F\TT_G\isoto H_G,\qquad
  [a]\bmod F^{q+1}\longmapsto[\operatorname{in}_q a]
          \quad(q\ge0,\ a\in A^\sigma\cap\m_1^q).
\end{equation}
There is a unique \(G\)-algebra isomorphism
\(\varphi:H_G\isoto\TT_G\) lifting each homogeneous class under
\eqref{eq:main}. This splitting commutes with central isogenies
and Levi restrictions. The latter are surjective on both rings.
The two algebras are finitely generated normal Gorenstein domains,
strongly \(F\)-regular, with actions factoring through Frobenius.
\end{mainthm}

Rigidity gives uniqueness. For each Levi \(L\), every \(L\)-equivariant
\(k\)-algebra map \(H_G\to H_L\) factors uniquely as restriction followed
by a graded \(L\)-equivariant endomorphism of \(H_L\)
(Section~\ref{sec:vertex}).
This and Theorem~\ref{thm:main} hold over any field of characteristic
two (Corollary~\ref{cor:field}). Central isogenies have central kernel
as group schemes and may be inseparable.

The flat deformation of \(\partial\) to \(\dQ\) has constant homology
(Theorem~\ref{thm:relative}). Relative Frobenius kills positive
cohomology but is injective on \(\TT_G\), so need not preserve the splitting.
For \(k=\bar k\), equality on the left in \eqref{eq:known-bounds}
holds exactly when every closed subgroup scheme has smooth centralizer,
as in \(\GL_m\) (Corollary~\ref{cor:square-index}).

\subsection{Weights and degrees}
Why compute on \(G\)? For left and right translation on \(k[G]\),
Donkin--Koppinen gives
one factor \(\nabla(\lambda^*)\boxtimes\nabla(\lambda)\) per dominant
\(\lambda\). On height layers inversion flips factors
(Proposition~\ref{prop:pw}). Distinct dual summands cancel.
For \(\lambda=\lambda^*\), \(v\mapsto[v\otimes v]\) gives the
Frobenius twist \(\nabla(\lambda)^{(1)}\) modulo transfers.
We read the degree along the commuting root groups of the Kostant cascade \(\kk\).

Choose a maximal torus \(T\) and positive Borel \(B=TU\), with
\(P=X^*(T)\), \(Y=X_*(T)\), dominant weights \(P^+\), positive roots
\(\Phi^+\) and longest Weyl element \(w_0\). Set
\[
 \Gamma=\ker(1+w_0:P\to P),\quad \Lambda=\Gamma\cap P^+,\quad
 r=\rk_\Z\Gamma,\quad N=|\Phi^+|,\quad D=N+r .
\]
Thus \(\Lambda\) consists of the self-dual dominant weights
\(\lambda=\lambda^*=-w_0\lambda\). To form \(\kk\),
take the highest root in each component and repeat on the orthogonal
subsystem. Use degree \(d\) for cohomology and height \(h\) for the filtration,
\begin{equation}\label{eq:degrees}
 \eta=\sum_{\beta\in\kk}\beta^\vee,\qquad
 d(\lambda)=\pair{\lambda}{\eta},\qquad
 h(\lambda)=\pair{\lambda}{2\rho^\vee},\qquad
 2\rho^\vee=\sum_{\alpha>0}\alpha^\vee .
\end{equation}

For actions trivial on \(G_1\), untwisting \((-1)\) passes from
\(G^{(1)}=G/G_1\) to \(G\), halving weights and preserving
cohomological degrees. For reduced \(R\), squaring gives
\(R\simeq(R^2)^{(-1)}\) as \(G\)-algebras.
The \(U\)-invariants record highest vectors. A good filtration is
an exhaustive finite or countable filtration from zero with factors
\(\nabla(\lambda)=\ind_{B^-}^G k_\lambda=\HH^0(G/B^-,\LL_\lambda)\)
for the opposite Borel \(B^-\). Write \(W_m M\) for the largest
\(G\)-submodule of \(M\) with weights of height \(\le m\).

\begin{mainthm}[Weights and degrees]
The rings \(H_G,\TT_G\) have dimension \(D\).\label{thm:weights}
For \(R=H_G^{(-1)}\) or \(\TT_G^{(-1)}\) we have algebra isomorphisms
\[
       R^U\simeq k[\Lambda],\qquad
       \gr_W R\simeq\bigoplus_{\lambda\in\Lambda}\nabla(\lambda).
\]
The first respects weights. The second is \(G\)-equivariant with
section multiplication on \(G/B^-\) and grading \(h\). Thus \(R\)
has a good filtration. For each Levi \(L\) the kernel of restriction
on \(R\) has a good \(L\)-filtration. In \(\gr_W(H_G^{(-1)})\) each summand
\(\nabla(\lambda)\) lies in cohomological degree \(d(\lambda)\), so
\begin{equation}\label{eq:character}
 \sum_{q\ge0}\ch\bigl(\HH^q(G_1,k)^{(-1)}\bigr)t^q
       =\sum_{\lambda\in\Lambda}\ch\nabla(\lambda)t^{d(\lambda)} .
\end{equation}
The graded canonical module of \(H_G\) is \(H_G(-D)\), with
invariant generator of degree \(D\), where \(M(-b)_q=M_{q-b}\).
\end{mainthm}

For \(\SL_2\), \(m\omega_1\) gives \(m+1\) classes in degree \(m\).
Only even \(m\) descend to \(\PGL_2\), giving \(k[u^2,uv,v^2]\)
(Example~\ref{ex:sl2}). Since \(d\equiv h\bmod 2\) on \(\Gamma\),
odd cohomology vanishes exactly when \(h\) is even there
(Corollary~\ref{cor:parity}). The ring is polynomial precisely for
products of a torus and copies of \(\SL_2\)
(Corollary~\ref{cor:smooth} at \(w=1\)).

If \(w_0=-1\) on \(P\), each induced module occurs once, a filtration
analogue of a model representation. In \(\SL_4\), \(F\) splits,
\(W\) does not, and height \(12\) carries degrees \(4,6\)
(Proposition~\ref{prop:double}, Example~\ref{ex:nonsplit}).

\subsection{Orbit closures}
We take reduced closures and \(k\)-point representatives \(y\),
with scheme stabilizer \(C_y=C_G(y)\) and \(J_y=(C_y)_{\red}\).
Both invariant rings contain all squares, so \(\varphi\) induces a
homeomorphism \(\psi:\II\to\NN\) of underlying spaces.
What geometric operation pairs the orbit closures?

\begin{mainthm}[Orbit closures]
Taking the reduced tangent cone at \(1\)\label{thm:orbit} gives the order
isomorphism \(Z\mapsto\psi(Z)\) from orbit closures in \(\II\) to those in \(\NN\).
Paired orbits have conjugate connected reduced stabilizers and equal
orbit-map differential ranks. Both \eqref{eq:main} and \(\varphi\)
descend to paired closures.

At \(k\)-points corresponding under \(\psi\) the closures have isomorphic reduced tangent
cones, equal tangent dimensions and equal Hilbert--Samuel multiplicities.
At \(1,0\) both tangent spaces equal the linear span in \(\g\) of the closure
in \(\NN\). At all other corresponding \(k\)-points the closures are
\'etale locally products of the same affine space with paired
closures for a group \(M'\) of smaller
semisimple rank. For invariant spectra the products use a group centrally
isogenous to \(M'\) (Corollaries~\ref{cor:models} and~\ref{cor:interval}).

For \(Z=\overline{G\cdot y}\) in \(V=\NN\) or \(\II\), restriction
\(k[V]^\g\to k[Z]^\g\) is onto. One Frobenius splitting of \(k[V]^\g\)
preserves every restriction ideal. The ring \(k[Z]^\g\) is normal,
Gorenstein and strongly \(F\)-regular. Its untwist has the filtration
of Theorem~\ref{thm:weights} on a face of \(\Lambda\) obtained by setting
simple coroot pairings to zero. Paired closures have the same face
and dimension.

Pullback by \(g\mapsto g\cdot y\) gives, for \(J_y\) acting on the right,
\begin{equation}\label{eq:orbit}
       k[Z]^2\subseteq k[Z]^\g=(k[G]^{J_y})^2
                         \subseteq k[Z]\subseteq k[G]^{J_y}.
\end{equation}
\end{mainthm}

Orbit maps can be inseparable. We use the finite cover
\(G/J_y\to G\cdot y\) (Proposition~\ref{prop:degrees}).
For \(y\) in the dense orbit, \(\Spec R\) in Theorem~\ref{thm:weights}
is the affine closure of the spherical \(G/J_y\), with horospherical
contraction \(\Spec\gr_W R\) \cite[\S2]{Grosshans}.

Hesselink \cite[\S6.2]{Hesselink} related a unipotent closure to nilpotent
closures occurring as components of its tangent cone at \(1\).
In classical types and \(G_2\) the scheme tangent cone to \(\II\) at
\(1\) is \(\NN\) (Corollary~\ref{cor:classical}). The square equations
define reduced schemes exactly for products of symplectic groups
(Theorem~\ref{thm:reduced}).

\subsection{One-parameter subgroups}
Nakano \cite[\S3.4]{Nakano} and the UGA group
\cite[\S4.3]{UGA} report a dimension- and order-preserving bijection
of restricted orbits and ask for an equivariant isomorphism.
Theorem~\ref{thm:exponential} answers this at two.

What becomes of the line \(t\mapsto tx\) under \(\psi^{-1}\)?
For \(\SL_m,\mathrm{Sp}_{2n}\) we get \(t\mapsto1+tx\).
In general we still get a homomorphism, even when \(\psi^{-1}\)
fails to be regular.

\begin{mainthm}[Integration of lines]\label{thm:exponential}
There is a unique \(G\)-equivariant map \(E:\NN(k)\to\II(k)\) for which
\(E_x:t\mapsto E(tx)\) is a morphism of algebraic groups \(\bG_a\to G\) with
derivative \(x\) for every \(x\). This \(E\) is the bijection
\(\psi^{-1}\) on \(k\)-points. On infinitesimal invariants pullback
by \(E^{-1}\) is the splitting \(\varphi\) in Theorem~\ref{thm:main}.

The following are equivalent.
\begin{enumerate}
\item There is a dominant equivariant rational map
\(\NN\dashrightarrow\II\) or \(\II\dashrightarrow\NN\).
\item \(E\) is an isomorphism of varieties.
\item \(\Ad E(tx)\) fixes \(\ker\ad x\) pointwise for every \(x,t\).
It suffices that \(\Ad E(x)\) do so at one point of the dense orbit.
\item Only types \(A,C\) occur (counting \(B_2\) as \(C_2\)) and
the simply connected covering morphism of \(G_{\rm der}\) is \'etale.
\item \(k[\NN]\) or its normalization has a good filtration.
Equivalently, some \(G\)-stable ring between them has one.
\item \(\NN\) and \(\II\) are isomorphic as abstract varieties.
\end{enumerate}
\end{mainthm}

\emph{Refinements of Theorem~\ref{thm:exponential}.}
For paired orbits let \(BwB\) contain the open \(B\)-orbit on
the group side. Condition (1) for the pair is equivalent to (4) for
the Levi containing \(T\) whose roots are those negated by \(w\),
and to \(E\) inducing an isomorphism of the orbits. Equivalently,
test (3) at one point of the Lie orbit, ask for a good filtration
on the normalization of its closure, or ask if the normalized
closures are abstractly isomorphic.

Both (6) and this last test allow products with the same affine space.
Each is equivalent to a contraction by a morphism
\(\mathbb A^1\times V\to V\) from the identity to a constant, for
\(V=\II\) or the normalized closure in \(\II\), respectively.
For the full varieties (4) and (6) remain equivalent over any field
of characteristic two using absolute types.

Over algebraically closed \(k\), postcomposing \(E,E^{-1}\) with
relative Frobenius gives morphisms. Condition (3) completes the
definition of an exponential map in \cite[Def.~2.3]{Sobaje},
where Theorem~3.5 assumes pretty good characteristic. For (1), (2)
and (6) compare Cotner on full nilpotent and unipotent varieties
\cite[Prop.~5.9 and proof, Lemmas~5.11--5.13, Thm.~5.14]{Cotner}.

\subsection{Proof strategy}
We count weights on \(G\), where inversion exchanges the two actions,
and read degrees on \(\g\). The cascade gives the points
\(n\in\II,\ X\in\NN\) of \eqref{eq:cascade-points}.

Evaluation at \(n\) detects highest lines in \(\TT_G\)
(Sections~\ref{sec:cascade}--\ref{sec:inversion}).
Induction at root vectors gives density of \(G\cdot X\) and injectivity
of \(\mathrm{ev}_X\) in high degrees (Sections~\ref{sec:local}--\ref{sec:roots}).

A quadratic correction gives a curve through \(1\) with velocity \(X\)
and reduced stabilizer \(J_X\) off zero (Section~\ref{sec:puncture}).
Evaluation on its conjugates at \(t=1\) identifies \(\TT_G\) with
\(S\), graded by half the weight for \(g\mapsto g\eta(s)^{-1}\).
Leading terms at \(0\) give \(\iota\) in
\[
      \gr_F\TT_G \xrightarrow{\ \iota\ } S=(k[G]^{J_X})^2
                        \xleftarrow{\ \mathrm{ev}_X\ } H_G .
\]
We have \(\im\iota\subseteq\im\mathrm{ev}_X\). Cancelling boundaries makes
\(\iota\) injective in high degrees. Scaling gives
\(F^q\subseteq S_{\ge q}\), hence \(\dim(\TT_G/F^q)\ge\dim S_{<q}\).
Rank-nullity below each cutoff bounds both cokernel dimensions
by \(\dim\ker\iota<\infty\).

Can a class be supported at zero, or a function lift only off zero?
In positive semisimple rank the kernel and cokernel of \(\mathrm{ev}_X\)
occupy columns \(0,1\) of a \cech{} spectral sequence (Section~\ref{sec:vertex}).
Since \(S\) is Cohen--Macaulay with canonical shift \(-D\), the remaining
column \(D\ge2\) has total degrees \(\le0\). Positive total degrees would
survive, yet the limit has none. Constants inject.

Scaling splits \(F\). Reduced tangent cones and local products
compare closures (Sections~\ref{sec:orbits}--\ref{sec:matching}).
The corrected curve integrates \(kX\), hence all lines by Levi compatibility.
Ordinary functions test equivariant isomorphism. Picard and Chow groups
obstruct abstract isomorphism (Section~\ref{sec:ordinary}).
Sections~\ref{sec:degrees}--\ref{sec:symplectic} give cocycles and presentations.

\subsection{Earlier work}
For simple simply connected groups of Coxeter number \(h_G\),
Friedlander--Parshall \cite{FP} for sufficiently large primes
(see \cite[\S7.1]{BNPP}) and Andersen--Jantzen
\cite[\S\S3.7--3.9]{AJ} for \(p>h_G\) identify the untwisted ring
with functions on the nilpotent cone in doubled degrees
\cite[\S\S2.2, 2.5]{Bendel}. For induced coefficients at \(p>h_G\)
in all types, with \(\lambda,w\cdot0+p\lambda\) dominant, see
Kumar--Lauritzen--Thomsen \cite[Thm.~8 and Rem.~4]{KLT}.
At odd very good primes under the Weyl-conjugacy hypothesis of
\cite[Thm.~7.3.1]{BNPP}, higher-induction vanishing (A1) gives
odd vanishing and the even induced formula. Adding normality (A2)
gives the orbit-closure description.

For restricted support varieties see \cite{Jan86},
\cite[Thm.~1.3 and Cor.~1.4]{FPSupport}, \cite[\S1.1]{Nakano}.
At two, Suslin--Friedlander--Bendel \cite[Thm.~1.14.1]{SFB} map
full cohomology to functions on infinitesimal one-parameter subgroups.
Their power and support theorems \cite[Cor.~5.5]{SFB},
\cite[Thm.~5.2]{SFBSupp} treat even cohomology.

For \(\dim H_G\) at two with \(G=\SL_n\) see \cite[Thm.~5.2.1]{NgoDim}.
The \(\SL_2\) ring follows from section multiplication
\cite[\S\S2.4(3), 3.2, 3.10(3)]{AJ} (for higher kernels see
\cite[Thm.~4.4.3]{Ngo}). Andersen--Jantzen
\cite[\S\S6.17--6.20]{AJ} also treat \(A_2\), Borel cohomology
in \(C_2,G_2\) (indicating induction to the group for \(C_2\)
and leaving the \(G_2\) filtration to the reader),
degrees \(1,2\) in \(C_n\) and degree \(3\) in \(\SL_6\).
For universal central extensions of perfect Chevalley Lie algebras
see \cite[Table~1, Cor.~3.14 and Prop.~5.2]{vdK}.
For induction from the Borel in degree two see \cite[\S6.1]{BNP}
and, at two, \cite[\S5.1]{Wright}. Proposition~\ref{prop:parabolic}
proves surjectivity of restriction to parabolics through degree two
and compares selected Borel weights with \cite{Wright}.

For irreducibility of the restricted nullcone see \cite[\S4.3, p.~82]{UGA}
and, at good primes, Nakano--Parshall--Vella \cite{NPV} as applied in
\cite[\S2.2]{CLNP}, \cite[\S2.2]{Nakano}.
For the square-zero criterion for sphericity in \(\mathfrak{sl}\)
and \(\mathfrak{sp}\) at good primes and a \(B_2\) example at two
see \cite[Lemma~4.15(i) and Exs.~4.23(i)]{Fowler}.
For simple groups at two, Costantini \cite[\S3, Thm.~3.18]{Cost}
identified the nontrivial spherical unipotent classes as those
of order two, giving representatives, Bruhat labels and dimensions.
See \cite[Thms.~4.1, 4.4 and~4.8]{Cost16} for dimensions
and reduced Borel stabilizers, \cite[Cor.~2.11 and \S3]{CLT}
for labels and \cite[Rem.~2.14]{CC} for the order isomorphism
onto the image. Sections~\ref{sec:orbits}--\ref{sec:matching} recover
the involution data without orbit classification and give Lie and
scheme counterparts. For spherical weight monoids over \(\mathbb C\)
compare \cite[Lemma~3.8, Thms.~3.10 and~3.14]{CostRing}.

Lusztig \cite[\S\S0.1, 2.3 and Cor.~3.3]{Lusztig09} matched Springer
representations for trivial local systems to embed unipotent classes
into nilpotent orbits, preserving dimension.
For symplectic and special orthogonal groups at two, the criteria in Xue
\cite[\S\S2.3, 2.9 and the proposition in \S3.1]{Xue12} give an order embedding.
Premet and Thomas \cite[v1, Thm.~3, Cor.~5.3.5 and Appendix~A]{PT26}
give the exceptional closure orders and compare them in \(E_7,E_8\) at two.
Their Remark~4.6.4 (added in v2) lists the dense restricted Lie
orbits at bad primes, citing \cite[Thm.~4.2(B)]{UGA}. For groups
see \cite[Thm.~4.1(B)]{UGA}.

Suppose \(p\) is good. Seitz \cite{Seitz} studied canonical lines through elements
of order \(p\) in simple groups. For connected reductive groups Sobaje
\cite[Thm.~3.4, proof of Thm.~3.5 and Props.~4.1, 4.3]{Sobaje}
gives an equivariant bijection on restricted points integrating each
line with prescribed derivative. For simple groups with separable
simply connected cover, Carlson--Lin--Nakano
\cite[\S\S2.6--2.9]{CLN} extended the parabolic exponential to an
equivariant isomorphism of the restricted varieties assuming normality
of the restricted nullcone. Sobaje \cite[Thm.~4.1, Cor.~4.3 and Rem.~4.4]{SobajeSp}
removed this assumption.

At bad primes see Simion \cite[Thm.~3.1 and Prop.~4.2]{Simion} on
connected double centralizers up to isogeny in exceptional types and
abelian unipotent overgroups in \(G_2,F_4,E_6\). At two compare
\(1+tx\) in symplectic groups \cite[Lemma~1.8(2)]{SFB} and the
\(c_\ell\) entry \(r(r+1)\), \(r\in\mathbb F_q\),
in \cite[\S11, (11.2)]{AS} for \(\Omega_d^\pm(q)\), \(d\ge8,\ q>2\) both even.

\subsection*{Methodology}\label{sec:method}
In September 2026 the author began studying computational complexity
with GPT-6 Astra. In November, with GPT-6.2 Astra, the author noticed
an unexpected result and directed its separate study. The author
helped shape the initial ideas and changes of direction, directed the
research and AI checks, critically assessed selected passages and
worked closely on clarity and coherence in revision.

In December, work with GPT-6.3 Astra on Smith normal forms and
representations of general linear groups linked this result to
first Frobenius kernel cohomology at two. Generalization gave
Theorems~\ref{thm:main} and~\ref{thm:weights}. Simplifying their proofs
led to the orbit correspondence (Theorem~\ref{thm:orbit}), then to
integration and classification (Theorem~\ref{thm:exponential}).

GPT-6.2 Astra, GPT-6.3 Astra and Gemini~4 Neon developed the arguments,
searched the literature, checked references and drafted most of the
text, including splitting, Levi restriction, local models, orbit geometry,
Picard and Chow groups and matrices. GPT-6.3 Astra gave the direct
unipotent torsor argument in Corollary~\ref{cor:picard}.

The author coordinated AI reviews and revisions for correctness,
completeness, attribution, readability and simplicity with GPT-6.3 Astra,
Gemini~4 Neon, Gemini~4 Carbon, Claude Fable~5.2 and Claude Opus~5.5.
Astra, Neon and Claude Opus~5.6 also compared the text with the Lean proofs.

\noindent\emph{Computations and data access.}
Python~3.14.2 tests compared cochain ranks with character formulas
and checked root, stabilizer and matrix calculations. Further Python
checks concerned the corrected curve, root strings, orbit labels and
degree-two examples. No proof relies on
\hyperref[sec:formal-scope]{these tests or formal verification}.

\section{The cascade and two Borel orbits}\label{sec:cascade}

Fix Chevalley parameters \(x_\alpha\),
rank-one maps from \(\SL_2\), root vectors \(E_\alpha\) and
\(h_\alpha=\dd\alpha^\vee(1)\in\tfr=\Lie T\).
Use integral pairings \cite[Yale lectures, Thm.~1, Lemma~15
and corollary, Lemmas~19--20]{Steinberg}.
At two, standard lifts permute parameters without signs,
\(E_\alpha^{[2]}=0\), \([E_\alpha,E_{-\alpha}]=h_\alpha\)
(possibly zero), and at a root sum
\begin{equation}\label{eq:string}
 [E_\alpha,E_\gamma]=(a+1)E_{\alpha+\gamma},\qquad
          a=\max\{i\ge0:\gamma-i\alpha\in\Phi\}.
\end{equation}
Perpendicular root groups commute. Length allows only the term at
\(\alpha+\gamma\), where \(s_\alpha(\gamma+\alpha)=\gamma-\alpha\)
gives \(a=1\) and coefficient \(2=0\).

Write \(2\rho=\sum_{\alpha>0}\alpha\). For orthogonality and the
reflection product see \cite[Thm.~1.8 and Prop.~1.10]{Kostant},
and for \(\pair{2\rho}{\eta}=D\) see
\cite[arXiv (3.1) and \S5, before Rem.~5.2]{Panyushev}.
We give the argument to track the lattices.

\begin{lemma}
The roots in \(\kk\) are orthogonal with commuting rank-one
groups,\label{lem:cascade} and
\[
 w_0=\prod_{\beta\in\kk}s_\beta,\quad |\kk|=r,\quad
 2\Gamma\subseteq(1-w_0)P\subseteq\Z\kk\subseteq\Gamma,\quad
 \pair{2\rho}{\eta}=D .
\]
On \(\Lambda\), \(d,h\) have finite sublevel sets and are positive
off zero.
\end{lemma}
\begin{proof}
Each highest root \(\theta\) is long and dominant. Other positive
roots pair to \(0\) or \(1\) with \(\theta^\vee\). Those pairing
to zero define a standard Levi. Outside it the Levi's longest element
preserves positivity and \(s_\theta\) reverses it. Indeed
\(\theta-\alpha>0\) for pairing \(1\). Recurse in the Levi to get
the product. Strong orthogonality follows by length or component separation.

Now \((1-w_0)\lambda=\sum_{\beta\in\kk}\pair{\lambda}{\beta^\vee}\beta\)
gives the rank and inclusions. Since \(\rho\) pairs to \(1\) with each
remaining simple coroot, \(\pair{2\rho}{\theta^\vee}\) counts removed
positive roots with \(\theta\) counted twice, giving \(N+r\) overall.
Simple coroot pairings determine self-dual weights since these kill
the central torus. Full support of \(2\rho^\vee\) and the initial
\(\theta^\vee\) in each component gives the last assertions.
\end{proof}

The reflection product also gives
\begin{equation}\label{eq:parity}
                     d(\lambda)\equiv h(\lambda)\pmod 2
                                  \qquad(\lambda\in\Gamma).
\end{equation}
Over \(\mathbb C\) the product of the rank-one cascade lifts squares
to \(\eta(-1)\), the Tits lift of \(w_0\) to \((2\rho^\vee)(-1)\)
\cite[Lemma~5.1 and proof]{Adams}. The squares differ by \(tw_0(t)\)
for some \(t\in T\), a factor every \(\lambda\in\Gamma\) kills.
This gives \eqref{eq:parity}.

For standard reflection lifts \(n_\beta\) put
\begin{equation}\label{eq:cascade-points}
 n=\prod_{\beta\in\kk}n_\beta,\qquad
 x(t)=\prod_{\beta\in\kk}x_{-\beta}(t),\qquad
 X=x'(0)=\sum_{\beta\in\kk} E_{-\beta}.
\end{equation}
We have \(n_\beta^2=\beta^\vee(-1)=1\), so \(n^2=1\).
Also \(x(t)^2=1,\ X^{[2]}=0\) by additivity, and
\begin{equation}\label{eq:scaling}
 \eta(s)^{-1}x(t)\eta(s)=x(s^2t),\qquad
              \Ad(\eta(s)^{-1})X=s^2X .
\end{equation}

For group representatives and the dimension bound see
\cite[Thm.~3.2 and (3.2)]{Cost}. We compute stabilizers over test
algebras, writing \(\alpha_2=\ker(F:\bG_a\to\bG_a)\).

\begin{lemma}\label{lem:borel}
With \(\Ann_T\) denoting the common kernel of characters, we have
\begin{align}
 B\cap C_G(n)&=\Ann_T((1-w_0)P),\notag\\
 B\cap C_G(X)&=\Ann_T(\Z\kk)\times
  \bigl\{c\in\alpha_2^\kk:\textstyle\sum_\beta c_\beta h_\beta=0\bigr\},
   \label{eq:borel-scheme}
\end{align}
where \(c\) acts by \(\prod x_\beta(c_\beta)\).
Both reduce to the torus \(T_0=\Ann_T\Gamma\). Both
\(B\)-orbits have dimension \(D\).

In \(V_-=\g/\Lie B\), \(B\cdot\bar X\) is dense. For
\(L_\kk=\sum_{\beta\in\kk} k\bar E_{-\beta}\),
\begin{equation}\label{eq:transverse}
                   V_-=(\Lie U)\bar X\oplus L_{\kk}.
\end{equation}
\end{lemma}
\begin{proof}
Since \(B\cap nBn^{-1}=T\), we have \(B\cap C_G(n)=T^{w_0}\).
At a highest-root step write \(X=f+X'\), \(f=E_{-\theta}\).
The extreme \(\theta^\vee\)-grades are \(kf,kE_\theta\) and
\begin{equation}\label{eq:gradeiso}
                  [f,-]:\g(1)\isoto\g(-1).
\end{equation}
Indeed the strings pair \(\gamma,\gamma-\theta\) with unit coefficient.

Test \(\Ad(utu')X=X\bmod\tfr\) with \(t\in T\),
\(u,u'\) in positive and zero grades of \(U\), respectively.
Since \(u'\) fixes \(f\), grade \(-2\) forces \(\theta(t)=1\).
Grade \(-1\) sees only the linear action on \(f\), so
\eqref{eq:gradeiso} kills the grade-one parameters.
Thus \(u=x_\theta(c)\) fixes \(\Ad(tu')X'\) by
perpendicularity and sends \(f\) to \(f+ch_\theta+c^2E_\theta\).
Grade \(2\) forces \(c^2=0\). Recurse on \(X'\), accumulating
toral errors \(ch_\theta\). Their sum must vanish. Commutativity
gives sufficiency, and Lemma~\ref{lem:cascade} with saturation of
\(\Gamma\) gives the reductions.

Each \(\gamma\in\Phi^+\setminus\kk\) leaves at a step with
\(\pair{\gamma}{\theta^\vee}=1\). Earlier terms commute with
\(E_\gamma\), later brackets have grade \(1\) and vanish in \(V_-\).
Thus \eqref{eq:gradeiso} pairs off all noncascade lines. The others
kill \(\bar X\), giving \eqref{eq:transverse}. Hence \(U\times L_{\kk}\to V_-\)
is smooth at \((1,\bar X)\) and dominant. By independence the
full-support points of \(L_{\kk}\) form one \(T\)-orbit.
\end{proof}
\section{Counting classes on the group}\label{sec:inversion}

The flip bounds the dimension of each height layer of \(\TT_G\).
Evaluation at \(n\) attains the bound, giving all squares on \(G/J_n\).

\subsection{The height bound}
For the Grosshans embedding and its equality case compare
\cite[\S2, Lemmas~6--7, Thm.~8 and \S5, Thm.~16]{Grosshans},
\cite[Lemma~26, Def.~27 and Prop.~28]{Franjou}.
For the surjectivity and filtration criterion in
Lemma~\ref{lem:hull}(2) compare \cite[Lemma~2.11]{Lorincz}.
On a rational \(G\)-module \(M\), \(W\) is exhaustive by local
finiteness and \(W_{-1}=0\) by dominance of highest weights.
Write \(M^U_\lambda\) for highest vectors of weight \(\lambda\).

\begin{lemma}\label{lem:hull}
There are natural inclusions
\begin{equation}\label{eq:hull}
 W_m M/W_{m-1}M\lhook\joinrel\longrightarrow
 \bigoplus_{h(\lambda)=m}\nabla(\lambda)\otimes M^U_\lambda
\end{equation}
with trivial action on the multiplicity spaces. For algebras they are
multiplicative (section multiplication on \(\nabla(\lambda)\), the
given product on \(M^U\)). They are isomorphisms if \(M\) has a
good filtration. For \(G\)-maps \(f:M\to N\) we use two consequences.
\begin{enumerate}
\item If \(\ker f\) has a good filtration, each highest vector in
\(\im f\) lifts to one in \(M\).
\item If \(M\) has a good filtration and \(M^U\to N^U\) is onto,
then \(f\) is strictly surjective for \(W\), and both \(N\) and
\(\ker f\) have good filtrations.
\end{enumerate}
\end{lemma}
\begin{proof}
The height-\(m\) spaces in \(W_m M\) are precisely the \(M^U_\lambda\)
at that height. Positive roots raise height and \(U^-B\) is dense,
so a highest vector generates its \(U^-\)-span. Projection \(\pi\)
onto these spaces is \(B^-\)-equivariant. By adjunction,
\(v\mapsto(g\mapsto\pi(g^{-1}v))\) gives \eqref{eq:hull} with
kernel \(W_{m-1}M\). Only top terms attain the sum of height bounds,
giving multiplicativity with highest sections normalized at \(1\).

An extension of a module of height \(\le m\) by \(\nabla(\lambda)\)
with \(h(\lambda)=m\) splits by adjunction. Retract the
\(\lambda\)-space onto the highest line. Thus we may order a finite
good filtration by height and split equal-height blocks.
The stages through \(m\) give
\(W_m\) since every nonzero submodule of the quotient has a higher
weight. Pass to unions.

To lift a highest vector of height \(m\), take a finite submodule
mapping onto its cyclic span, enlarge the kernel to a finite good
stage, and lift factor by factor, returning to the cyclic span at
each step. For a kernel factor \(\nabla(\mu)\) use weights when
\(h(\mu)<m\) and the height-\(h(\mu)\) splitting otherwise.

For (2), naturality in \eqref{eq:hull} makes \(\gr_W f\) onto the
entire right side for \(N\). Induction on height gives strict
surjectivity. Thus \(\gr_W\ker f=\ker\gr_W f\) has the same
description with kernels on multiplicity spaces.

Like \(M\), \(N\) and \(\ker f\) have at most countable dimension.
Fix the summands in each layer.
Enclose any finite set in a finite submodule meeting each layer in
a finite subsum. Lift bases of the required top summands, generate
a finite submodule together with the given set, then repeat on its
kernel one layer lower. Exhaust by nested such submodules. Their
successive quotients inherit finite sums in each layer, giving a
good filtration.
\end{proof}

\subsection{The two actions}
Under \((g_1,g_2)a(z)=a(g_1^{-1}zg_2)\) on \(A=k[G]\), a
\(B\times B\)-eigenfunction is determined on \(UTnU\) by its value at
\(n\) and its weights, necessarily \((\lambda^*,\lambda)\) by the
torus stabilizer. For dominant
\(\lambda\), take \(a_\lambda(z)=\xi(zv)\) with \(v\) a highest vector
of the Weyl module of weight \(\lambda\) and \(\xi\) supported on the
lowest line with \(\xi(nv)=1\). Uniqueness and \(n^{-1}=n\) give
\(a_\lambda a_\mu=a_{\lambda+\mu}\) and
\(\sigma a_\lambda=a_{\lambda^*}\).

For \(\lambda\in\Lambda\), \(a_\lambda\) retains its order at \(1\)
modulo transfers (Section~\ref{sec:vertex}).

\begin{lemma}\label{lem:coefficient}
For every dominant \(\lambda\), \(a_\lambda\) has order \(d(\lambda)\)
at \(1\). Its initial form \(p_\lambda\) belongs to \(k[V_-]^U\),
has weight \(\lambda+\lambda^*\), and satisfies \(p_\lambda(X)=1\).
\end{lemma}
\begin{proof}
Since \(a_\lambda(ub)=a_\lambda(u)\lambda(b)\) on \(U^-B\),
its initial form is on \(\Lie U^-\simeq V_-\). This \(B\)-eigenvector
cannot vanish at \(\bar X\) by Lemma~\ref{lem:borel}, so \(x(t)\)
detects the order. Multiply
\(x_{-\beta}(t)=x_\beta(t^{-1})n_\beta\beta^\vee(t)x_\beta(t^{-1})\)
over \(\kk\) to get \(a_\lambda(x(t))=t^{d(\lambda)}\).
\end{proof}

Over \(\mathbb C\), Kostant's modification of the Lipsman--Wolf
construction gives the initial Poincar\'e--Birkhoff--Witt (PBW)
term of the extremal coefficient, of weight \(\lambda-w_0\lambda\)
\cite[arXiv, Thm.~9]{KostantLW} and degree \(d(\lambda)\)
\cite[(3.25)--(3.26) and Thm.~3.11]{Kostant}. For additivity see
\cite[Thm.~5.3(ii)]{CF}. The PBW step reaching the lowest line
exhausts the irreducible module since positive root operators preserve
each step and generate from that line \cite[\S2.2, Cor.~1]{BBDF}.
In positive characteristic Hague \cite[Lemma~3.1]{Hague} relates
the dual PBW filtration to vanishing order at the base flag.

\begin{proposition}
With summed heights and \(P_m A=W^{G\times G}_{2m}A\),
top projections give\label{prop:pw}
\begin{equation}\label{eq:pw}
 P_m A/P_{m-1}A\simeq
 \bigoplus_{\substack{\lambda\in P^+\\ h(\lambda)=m}}
               \nabla(\lambda^*)\boxtimes\nabla(\lambda).
\end{equation}
Inversion interchanges the summands for \(\lambda,\lambda^*\)
by the flip.
\end{proposition}
\begin{proof}
For the good \(G\times G\)-filtration see \cite[\S1]{Koppinen}
in the semisimple simply connected case and \cite[\S1.4, remark
after (11) and (15)--(17), factors reversed]{Donkin} in general.
Inversion preserves the height filtration of Lemma~\ref{lem:hull}
by exchanging the actions. The lines \(ka_\lambda\) determine the
layers, all of even height \(h(\lambda^*)+h(\lambda)=2h(\lambda)\).
In the adjunction formula inversion exchanges the arguments and
sends \(a_\lambda\) to \(a_{\lambda^*}\). Normalization at
\(n=n^{-1}\) gives the flip with no scalar.
\end{proof}

\subsection{Evaluation on the open orbit}
On either side put \(R_y=k[G]^{J_y}\) (right invariants, left \(G\)-action).

\begin{lemma}\label{lem:sections}
We have \(R_y^{G_1}=R_y^2\) with \((R_y^2)^{(-1)}\simeq R_y\).
Suppose \(B\cdot y\) is open in \(G\cdot y\). Then \(J_y\) is connected
if \((B\cap J_y)_{\red}\) is, and each \(B\)-eigenfunction in \(R_y\)
is determined by its weight and value at \(1\). Its weight kills every
subtorus \(T'\subseteq T\) fixing \(y\). Taking \(T'\) to contain the
central torus gives
\begin{equation}\label{eq:orbitbound}
 \dim W_m R_y\le
       \sum_{\substack{\lambda\in P^+,\ \lambda|_{T'}=0\\ h(\lambda)\le m}}
                          \dim\nabla(\lambda).
\end{equation}
\end{lemma}
\begin{proof}
Left Frobenius quotient and perfection give \(k[G]^{G_1}=k[G]^2\).
Right \(J_y\)-invariance passes to square roots since \(G\times J_y\)
is reduced. Restrict to the dense \(BJ_y\) for the eigenfunction
claims, then apply Lemma~\ref{lem:hull} for \eqref{eq:orbitbound}.
Finitely many translates of the locally closed \(BJ_y^\circ\) cover
\(BJ_y\), so \(BJ_y^\circ\) is dense open. It meets every \(J_y\)-translate,
giving \(J_y=(B\cap J_y)J_y^\circ\) on points.
\end{proof}

Write \(\tau(M)=\tate(C_2,M)\). The Tate sequence is one-periodic
since both differentials are \(1+\sigma\). Exchanged summands
contribute zero. For the flip on \(V\otimes V\) off-diagonal
symmetric sums are transfers and the diagonal classes give a basis.
Thus \(v\mapsto[v\otimes v]\) induces \(V^{(1)}\isoto\tau(V\otimes V)\)
(compare \cite[Lemma~4.1(ii)]{Kaledin}).

\begin{proposition}\label{prop:tate}
The orbit \(B\cdot n\) is dense in \(\II\) and
\(k[\II]^2\subseteq\TT_G\subseteq k[\II]\) by restriction.
For \(y\in G\cdot n\) evaluation gives an isomorphism
\[
       e_y:\TT_G\isoto R_y^2,\qquad
       [a]\longmapsto\bigl(g\mapsto a(gyg^{-1})\bigr).
\]
The \(\TT_m=\tau(P_m A)\) filter \(\TT_G\), with
\begin{equation}\label{eq:tate-size}
 \TT_m/\TT_{m-1}\simeq
       \bigoplus_{\substack{\lambda\in\Lambda\\h(\lambda)=m}}
                \nabla(\lambda)^{(1)},\qquad
 \dim\TT_m=\sum_{\substack{\lambda\in\Lambda\\ h(\lambda)\le m}}
             \dim\nabla(\lambda).
\end{equation}
After untwisting this is the height filtration and the
\([a_\lambda]\) (\(\lambda\in\Lambda\)) form a monoid basis of
the \(U\)-invariants.
\end{proposition}
\begin{proof}
Comparing big-cell factors, \(utnv\) (\(u,v\in U,\ t\in T\)) squares
to \(1\) exactly when \(v=u^{-1}\) and \(w_0(t)=t^{-1}\), in which case
\(u\sqrt t\) conjugates \(n\) to it (by unique square roots in \(T\)).
Thus \(B\cdot n=\II\cap BnB\) is open in \(\II\), of dimension \(D\)
by Lemma~\ref{lem:borel}.

Transfers vanish on \(\II\). By right translation take \(y=n\).
Prove injectivity and \eqref{eq:tate-size} together by induction
from \(\TT_{-1}=0\). In the exact sequence
\[
 \TT_{m-1}\longrightarrow\TT_m\longrightarrow
 \tau(P_m A/P_{m-1}A)\longrightarrow\TT_{m-1}\longrightarrow\TT_m
\]
the outer arrows are injective since evaluation on \(\TT_{m-1}\)
factors through them.
The flip gives \eqref{eq:tate-size}, with finitely many self-dual
weights even for infinite-dimensional \(P_m A\).

A nonzero evaluation kernel on \(\TT_m\) would contain a highest
vector for conjugation. By induction it projects nontrivially to a
highest line of weight \(2\lambda\) in the new layer
(\(\lambda\in\Lambda,\ h(\lambda)=m\)). The diagonal class lifts
to \([a_\lambda]\), uniquely in that weight since \(h(2\lambda)=2m\)
exceeds the earlier height bound. But \(a_\lambda(n)=1\).
This proves injectivity and identifies the highest lines.
Pass to the union.

By Lemma~\ref{lem:inversion-d}, \(e_n\) lands in \(R_n^{G_1}=R_n^2\).
Untwisted, \(\TT_m\subseteq W_m R_n\) attains \eqref{eq:orbitbound}
for \(T'=T_0\), giving the isomorphism and the filtration in
Theorem~\ref{thm:weights}.

Finally, \(a\sigma(a)\) restricts to \(a^2\), so any function on
\(\II\) vanishing on \(G\cdot n\) has zero square, proving density of
\(G\cdot n\) and hence of its open subset \(B\cdot n\).
\end{proof}

One can also deduce \eqref{eq:tate-size} from the dual canonical basis.
Inversion permutes it at two \cite[\S\S1.5, 3.1 and Thm.~4.11]{LusztigCoord},
and subsets span \(P_m A\) \cite[\S2.1 and Thm.~2.3]{BaoSong}.
Thus the height sequences split for inversion.
\section{Restricted cochains and local symbols}\label{sec:local}

We use local models respecting products to confine any nilpotents
of \(H_G\) to the vertex.
For a finite-dimensional restricted Lie algebra \(\bfr\), put
\(Q=Q(\bfr)=\Sym(\bfr^*)\), \(H(\bfr)=\HH^\bullet(Q,\dQ)\) and write
\(\NN(\bfr)\) for its reduced restricted nullcone. In \eqref{eq:differential}
\(\dQ^2=0\) since it is a derivation and \([z,z^{[2]}]=0\).

\subsection{Products and evaluation}
\begin{lemma}\label{lem:bar}
There is a natural graded algebra isomorphism
\(\Ext^\bullet_{u(\bfr)}(k,k)\isoto H(\bfr)\), with \(u(\bfr)\) the
restricted enveloping algebra. In particular \(H_G\simeq H(\g)\)
equivariantly, and the action factors through \(G^{(1)}\).
\end{lemma}
\begin{proof}
Use the Koszul comparison by diagonal evaluation on normalized bar cochains
\cite[Thms.~8, 18, Remarks~10 and formula~(7.8)]{May},
\cite[\S6.3]{Priddy}, \cite[(5.11.0)--(5.11.1)]{SFB}.
For the characteristic-two filtration in the group case compare
\cite[\S\S1.4, 1.6--1.8, 6.17]{AJ},
\cite[Rem.~(1.2)(b) and proof of Thm.~(1.4)]{FPCobar}.

For the augmentation ideal \(J\) of \(u(\bfr)\), restrict each factor
of \((J^*)^{\otimes q}\) to \(\bfr\) and multiply in \(Q\).
The map \(c\mapsto c(z,\ldots,z)\) preserves products and intertwines
differentials by derivation and \(zz=z^{[2]}\).
Filtration \(p\) means vanishing below total PBW degree \(p\).
Place \(Q_q\) in filtration \(q\). Both filtrations are finite in
each degree. On associated gradeds the target differential vanishes
and the source is the bar complex of the exterior algebra
\(\gr u(\bfr)\). Each one-generator factor has zero normalized bar
differential. K\"unneth gives polynomial cohomology on \(\bfr^*\),
and our map fixes the generators.

For \(G_1\), \(\Dist(G_1)=k[G_1]^*=u(\g)\) by finiteness,
locality and \cite[Part~I, Chaps.~7 and~9]{Jantzen},
\cite[11.35--11.37]{Milne}. Apply Lemma~\ref{lem:inversion-d}.
\end{proof}

\begin{lemma}\label{lem:evaluation}
The cycle map makes \(H(\bfr)\) finite over the square subring \(Q^2\).
Evaluation has kernel the nilradical and gives
\[
 k[\NN(\bfr)]^2\subseteq H(\bfr)_{\red}\subseteq k[\NN(\bfr)] .
\]
In particular \(\NN(\bfr)\to\Spec H(\bfr)\) is a finite universal
homeomorphism.
\end{lemma}
\begin{proof}
As \(k\) is perfect, \(Q\) is finite free over \(Q^2\) and \(\dQ\) is
\(Q^2\)-linear. Boundaries vanish on the cone and squares are cycles.
If a cycle \(a\) vanishes on \(\NN(\bfr)\), some power
\(a^s=\sum_i b_i\dQ\ell_i\) (\(\ell_i\) linear) gives
\(a^{2s}=\dQ(\sum_i b_i^2\ell_i\dQ\ell_i)\). The square inclusions
give finiteness, surjectivity and universal injectivity on spectra.
\end{proof}

For example, on abelian \(ke\oplus kf\) with \(e^{[2]}=f,\ f^{[2]}=0\),
dual coordinates satisfy \(\dQ u=0,\ \dQ v=u^2\), giving
\(H=k[u,v^2]/(u^2)\). For \(\g\) we must exclude such nilpotents.

\subsection{Splitting off the orbit directions}
At \(y\in\NN\) put \(D_y=\ad y\), of rank \(i\).
As \(D_y^2=0\), pairing a basis of \(\im D_y\) with preimages leaves
\(\ker D_y/\im D_y\). Testing on linear forms, a map \(Y\) to \(\g\)
intertwines differentials precisely if \(\dQ Y=Y^{[2]}\).
In matrices this Maurer--Cartan equation says \((\dQ+Y)^2=0\)
on columns of functions, so we can change basis.

Call \((V',v')\) a \emph{local model} of \((V,v)\) if a pointed map
to \(V\) defined near \(v'\) is \'etale there. At these \(k\)-points
completions agree \cite[Tag~039M]{Stacks}, including the zero or fixed
ideals for intertwined vector fields vanishing there or involutions
fixing the marks. The schemes and reductions inherit the local models.

For an \'etale map \(A\to B\) of smooth algebras intertwining
square-zero derivations, relative Frobenius gives
\(B=A\otimes_{A^2}B^2\) \cite[Tag~0EBS]{Stacks}. Squares are cycles
and \(A^2\to B^2\) is \'etale, hence flat. Thus
\(\HH(B)=\HH(A)\otimes_{A^2}B^2\) is \'etale over \(\HH(A)\).
Passing to \(D(f)\) inverts \([f^2]\), nonzero at the mark
if \(f(v')\ne0\).

\begin{proposition}
Let \(\cfr\) be a finite-dimensional restricted Lie algebra.\label{prop:local}
Suppose \(s:(\cfr,0)\to(\g,y)\), regular near zero, satisfies
\begin{equation}\label{eq:quadratic}
  \dQ_{\cfr}s=s^{[2]},\qquad
  \dd s_0:\cfr\isoto\ker D_y/\im D_y
\end{equation}
with projection understood in the second map. Then
\(\NN(\cfr)\times\mathbb A^i\) and \(\Spec H(\cfr)\times\mathbb A^i\)
are local models at the origins for \(\NN,\Spec H_G\) at \(y\).
The first also holds for the square-zero schemes. Here the maps
can even be defined on the full products. Completion
gives, compatibly with evaluation,
\begin{align}
 \widehat{\OO}_{\NN,y}&\simeq
   \widehat{\OO}_{\NN(\cfr),0}[[u_1,\ldots,u_i]],\label{eq:tangent}\\
 \widehat H_{G,y}&\simeq
     \widehat{H(\cfr)}[[u_1^2,\ldots,u_i^2]].\label{eq:localgraded}
\end{align}
If \(H(\cfr)\) is a domain, so is \(H_{G,y}\), of dimension
\(i+\dim H(\cfr)\).
\end{proposition}
\begin{proof}
Adjoin \(i\) pairs \(u_j,v_j\) to \(Q(\cfr)\), extending
\(\dQ_{\cfr}\) by \(\dQ u_j=v_j,\ \dQ v_j=0\). Choose \(g(u)\)
through \(1\) in \(U^-TU\) with \(z_j=\partial_{u_j}g(0)\) spanning
a complement to \(\ker D_y\). Conjugate the square-zero operator
\(\dQ+s\) of \eqref{eq:quadratic} to get
\begin{equation}\label{eq:gauge}
 g(\dQ+s)g^{-1}=\dQ+Y,\qquad
 Y=gsg^{-1}+(\dQ g)g^{-1}.
\end{equation}
The logarithmic derivative lies in \(\g\). Squaring in matrices gives
\(\dQ Y=Y^{[2]}\). Since \(\dQ g=\sum_j v_j\partial_{u_j}g\), the
\(u_j,v_j\) derivatives at zero are \(D_y z_j,z_j\). The
\(\cfr\)-directions complete these to a basis by \eqref{eq:quadratic},
so \(Y\) is \'etale there.

Before shrinking, the zero scheme is cut out by \(v=0\) and
restricted squaring on \(\cfr\). Each pair gives homology \(k[u^2]\)
since \(\dQ:u^{2a+1}v^b\mapsto u^{2a}v^{b+1}\). K\"unneth gives
\(H(\cfr)[u_1^2,\ldots,u_i^2]\), with \(u_j^2\) evaluating to
the square of \(u_j\). Localize for both charts.

Clear denominators in \(Y\) by \(f\) with \(f(0)=1\).
Then \(Y'=f^2Y\) has the same derivative at zero and
\(\dQ'Y'=(Y')^{[2]}\) for the square-zero derivation \(\dQ'=f^2\dQ\).
Polynomial cycles agree. Since \(\dQ'b=\dQ(f^2b)\), we have
\(\im\dQ'\subseteq\im\dQ\) and likewise for the generated ideals,
with equality on \(D(f)\). Pullback by \(Y'\) followed by projection
to the original quotients gives maps on the full products,
still \'etale at zero.

Finite generation makes degree and augmentation filtrations cofinal.
If \(H(\cfr)\) is a domain, so is its completion
\(\prod_{q\ge0}H(\cfr)_q\) by lowest terms. Completion of a Noetherian
local ring is faithfully flat and preserves dimension.
\end{proof}
\section{A smaller group at each orbit}\label{sec:roots}

Induct on semisimple rank. For smaller ranks assume only
\begin{equation}\label{eq:induction}
             H_G\text{ is a domain of dimension }D .
\end{equation}
For a torus, \(G_1\) is diagonalizable and \(H_G=k\). Otherwise
put \(H=H_G,\ \m=H_{>0}\).

Every \(0\ne z\in\NN\) degenerates under \(T\) and dilation to
a root vector (Proposition~\ref{prop:offzero}). Thus induction uses
Proposition~\ref{prop:local} only for reflections. General Weyl
involutions give the models of Theorem~\ref{thm:orbit}.

\subsection{Two root systems}
Negated roots give the point, fixed roots the slice groups \(M\)
for cohomology and \(M'\) for varieties (Corollary~\ref{cor:models}).
For \(w^2=1\) put
\[
 P_w=\ker(1+w\mid P),\qquad r(w)=\rk_\Z P_w,\qquad
 a(w)=\rk_{\F_2}(1-w\mid P/2P),
\]
let \(p(w)\) count two-element \(w\)-orbits on roots, and write
\(T_\pm=(1\pm w)T=\{tw(t)^{\pm1}:t\in T\}\),
\(\tfr_\pm=\Lie T_\pm\). Their cocharacter lattices are the integral
eigenspaces \(Y^\pm\subseteq Y\), so \(T_+=\Ann_T P_w\).
Define
\[
 L=Z_G(T_+),\qquad N'=Z_G(T_-),\qquad
 M=T_+[N',N'],\qquad M'=N'/T_- .
\]
A lift of \(w\) lies in \(L\). Since \(w\) negates exactly the
roots of \(L\), it equals \(w_0(L)\). The cascade \(K=\kk_L\)
has size \(r(w)\) and stays strongly orthogonal since roots in its
span lie in \(L\). Use \eqref{eq:cascade-points} with \(B\cap L\)
to choose \(n_w,X_w\). For \(w=w_0\), \(K=\kk\).

The fixed roots \(\Psi\) form the root system of \(N'\), with
coroots in \(T_+\). Thus \(M\) is connected reductive with maximal
torus \(T_+\) and roots \(\Psi\). It maps onto \(M'\) by a central
isogeny since \(T=T_+T_-\) with finite intersection. We have
\begin{equation}\label{eq:longcount}
                  D_M=D-p(w)-r(w).
\end{equation}
Conjugate \(w\) and a generic \(\lambda\in P_w\) together to make
\(\lambda\) dominant. Its walls \(J\) span \(\Psi\). Since \(w\) fixes
\(\Psi\) pointwise and reverses positivity elsewhere, \(ww_J=w_0\),
\(r=r(w)+r(w_J)\) by orthogonality, and \(|\Psi^+|=N-p(w)\).

\subsection{Orbit differentials}
Write \(l=r(w),\ a=a(w),\ p=p(w)\). Then
\(\mathfrak d=(1-w)\tfr\) is a central toral ideal of \(\Lie M\)
since \(1-w=1+w\) in \(k\) and fixed roots kill \(\tfr_-\).
For \(y\in\II\) let \(D_y=1-\Ad y\) be the orbit differential
via right translation.

For \(w=(1\ 4)\) in \(\PGL_4\), \(X_w=E_{41}\) and
\(M=\GL_2\) in the middle block. Modulo scalars
\(h_0=E_{22}+E_{33}=E_{11}+E_{44}\) spans \(\mathfrak d\).
The image of \(\ad E_{41}\) is spanned by \(h_0\) and the five
off-diagonal units in row \(4\) or column \(1\). Its kernel modulo
image has representatives \(m=hE_{22}+xE_{23}+yE_{32}\), with
\(m^{[2]}=hm+xyh_0\).
Modulo \(\mathfrak d\) this gives \(\dQ m=hm\), so \(\dQ(xy)=0\).
The bracket \([E_{41},E_{14}]=h_0\) gives a correction,
\[
 s=E_{41}+m+xyE_{14},\qquad\text{so that}\qquad s^{[2]}=hm=\dQ s .
\]
Here \(M\to M'\) has kernel the scalar \(\mu_2\). Its differential
image \(\Lie M/\mathfrak d\) has dimension three, whereas \(\Lie M'\)
has dimension four.

Write \(\kzero\) for a line with zero restricted square.

\begin{lemma}\label{lem:ranks}
At \(y=n_w,X_w\) the orbit differential \(D_y\) has rank \(p+a\).
In the Lie case its kernel modulo image has underlying space
\begin{equation}\label{eq:long}
    \cfr=\mathfrak e_w\oplus\kzero^{\,l-a},
          \qquad \mathfrak e_w=\Lie M/\mathfrak d .
\end{equation}
\end{lemma}
\begin{proof}
On \(\tfr\), \(1-\Ad n_w\) has rank \(a\) by duality, and on roots
rank \(p\), one per exchanged pair. Its toral kernel is
\(\tfr_++\tfr_-\), since \(v\in Y\) fixed modulo two splits into
\((v\pm wv)/2\). Thus \(\tfr_+\cap\tfr_-=\mathfrak d\) by inclusion and dimension.

For \(y=X_w\) write
\[
 C:\Z^K\longrightarrow P,\quad e_\beta\longmapsto\beta,\qquad
 A:P\longrightarrow\Z^K,\quad
       \lambda\longmapsto(\pair{\lambda}{\beta^\vee})_\beta .
\]
Then \(CA=1-w,\ AC=2\). Modulo two, \(\ker C\subseteq\im A\)
since \(Cv=2\lambda\) integrally gives \(v=A\lambda\). Hence
\(a=\rk(CA)=\rk A-\dim\ker C\), so \(\rk C+\rk A=l+a\)
over \(\F_2\). On \(\pm K\) and \(\tfr\), \(\ad X_w\) gives
\[
      \bigoplus_{\beta\in K}kE_\beta
            \xrightarrow{A^\top}\tfr\xrightarrow{C^\top}
                      \bigoplus_{\beta\in K}kE_{-\beta}.
\]
The ends leave \(2l-\rk C-\rk A=l-a\) classes, the middle
\(\tfr_+/\mathfrak d\). Indeed \(\ker C^\top=\tfr_++\im A^\top\)
as \(C^\top v=2u\) integrally gives \(v-A^\top u\in Y^+\),
and \(\mathfrak d\subseteq\im A^\top\subseteq\tfr_-\).

On other roots \(\ad X_w\) preserves pairing parities with \(K^\vee\).
An odd pairing at \(\beta\) gives an acyclic block by Jacobi,
\((\ad X_w)(\ad E_\beta)+(\ad E_\beta)(\ad X_w)=\ad h_\beta=1\).

In the all-even block \eqref{eq:string} kills fixed roots by
perpendicularity. A moved root pairs to \(\pm2\) with some
\(\beta^\vee\), hence has twice the squared length of \(\beta\).
Two such pairings would exhaust its length, forcing a forbidden sum or
difference of cascade roots. This leaves triples
\(\xi+\beta,\xi,\xi-\beta\) with fixed middle root \(\xi\).
Two partners would give long roots \(\xi+\beta,\xi+\beta'\)
with positive inner product, forcing the root \(\beta-\beta'\).

In each triple the top maps to the middle, then to zero
(coefficients \(1,2\)), leaving the bottom. In \(C_2\),
\(K=\{e_1-e_2\}\) gives \(2e_1,e_1+e_2,2e_2\). A long \(\beta\)
gives no triples. The \(2(p-l)\) moved roots outside \(\pm K\)
contribute half their number, giving rank \(l+a+(p-l)=p+a\).
Represent fixed \(\xi\) in \eqref{eq:long} by \(E_\xi\) (singleton)
or \(E_{\xi-\beta}\) (triple). For nilpotent adjoint ranks in simply
connected exceptional groups see
\cite[corrected v6, Tables~10, 12, 14, 16]{Stewart}.
\end{proof}

\subsection{Lifting the remaining directions}
Squaring linear lifts can leave a toral error, as in \(\PGL_4\).
One coefficient per \(\beta\in K\) corrects both \(E_\beta\)
and the tops of its triples.

For \(w\ne1\) in \(\SL_2,\PGL_2\), \(\mathfrak e_w=0\).
In \(\SL_2\) use \(cE_{-\beta}\) near \(c=1\) since
\(\beta|_{\tfr}=0\). In \(\PGL_2\) use \(E_{-\beta}+bE_\beta\)
near \(b=0\) since \(h_\beta=0\). In \(\mathrm{Sp}_4\) with
\(\beta=e_1-e_2\), the middle roots \(\pm(e_1+e_2)\) give
\(E_{-\beta}+v_+E_{2e_2}+v_-E_{-2e_1}\) with commuting terms.

\begin{lemma}\label{lem:long}
At \(X_w\), Proposition~\ref{prop:local} applies with the restricted
algebra \eqref{eq:long}. For \(w\ne1\) the local ring of \(H_G\)
there is a domain of dimension \(D\).
\end{lemma}
\begin{proof}
Give \eqref{eq:long} the product restricted structure.
We seek \(s\) with \(\dQ_{\cfr}s=s^{[2]}\) and linear term
given by the representatives of Lemma~\ref{lem:ranks}.

\emph{Shifting the middle lines.}
Write \(\Lie M=\mathfrak h\oplus\bigoplus_\beta V_\beta\), with
\(\mathfrak h\) the sum of \(\tfr_+\) and the singleton lines and
\(V_\beta\) spanned by middle vectors with partner \(\beta\).
To see that \(\mathfrak h\) is restricted, suppose two singletons
\(\xi,\xi'\) summed to a middle root with partner \(\beta\).
Then \(\xi+\xi'+\beta\) would pair positively with \(\xi+\xi'\),
hence with \(\xi\) or \(\xi'\), forcing \(\xi'+\beta\) or
\(\xi+\beta\) to be a root. Opposite singletons bracket into \(\tfr_+\).

Shift \(v\in V_\beta\) to \(v^\pm\) by \(E_\xi\mapsto E_{\xi\pm\beta}\).
These shifts intertwine \(T_+\) and the singleton root groups, a fact
we shall use again in Corollary~\ref{cor:interval}. Indeed those
groups preserve \(\mathfrak h\) by the same argument along each
root string. In singleton directions the strings through \(\xi\pm\beta\)
keep all integral \(K^\vee\)-pairings and cannot reach \(\pm\beta\)
since a singleton is never parallel to \(\xi\). Hence they stay among
the shifts with the same sign and partner. Bracketing with
\(E_{\mp\beta}\), fixed by these groups, takes \(v^\pm\) back to
\(v\) by \eqref{eq:string}. In particular \(V_\beta\) is stable and
\([m,v^\pm]=[m,v]^\pm\) for \(m\in\mathfrak h\).

\emph{Brackets of the shifts.}
For a middle root \(\xi\), both \(\xi,\beta\) are short with
\(\xi^\vee+\beta^\vee=2(\xi+\beta)^\vee\), so
\(h_\xi=h_\beta\in\mathfrak d\) (as
\((1-w)(\xi+\beta)^\vee=\beta^\vee\)). Distinct nonopposite middle
roots in one component are perpendicular since
\(\pair{\xi'}{(\xi+\beta)^\vee}=(\xi',\xi)/(\xi,\xi)\in\Z\cap(-1,1)\).
Hence the middle spaces commute modulo \(\mathfrak d\)
by \eqref{eq:string}. For different partners the sets supporting
\(E_{\pm\beta},v_\beta^\pm\) are mutually perpendicular, by uniqueness
of the partner and orthogonality to \(K\). Within one block, shifts
of the same sign are long with nonnegative mutual inner products,
so their sums are not roots. Thus for \(v=\sum v_\xi E_\xi\in V_\beta\)
we have \((v^\pm)^{[2]}=0\), while
\begin{equation}\label{eq:shift}
 [v^+,v^-]=Q_\beta(v)h_\beta,\qquad
 Q_\beta(v)=\sum_{\{\xi,-\xi\}} v_\xi v_{-\xi}.
\end{equation}
Equal indices would require a root \(2\xi\). For \(\xi'\ne\pm\xi\)
the long roots \(\xi+\beta,\xi'-\beta\) have Cartan integer \(-1\),
and their difference is too long for a root. Thus both orders
of \(\xi,\xi'\) give \(E_{\xi+\xi'}\) and cancel. Opposite indices give
\(h_{\xi+\beta}+h_{-\xi+\beta}=h_\beta\). If \(h_\beta=0\), replace
\(Q_\beta\) by zero without changing the bracket.

\emph{Cancelling the toral error.}
Write the \(\mathfrak e_w\)-variable as \(m+\sum v_\beta\) with \(m\)
a linear lift from \(\mathfrak h/\mathfrak d\) and
\(v_\beta\in V_\beta\). Since \((\sum v_\beta)^{[2]}\in\mathfrak d\),
\[
       \dQ m=m^{[2]}-\operatorname{pr}_{\mathfrak d}(m^{[2]}),\qquad
       \dQ v_\beta^\pm=[m,v_\beta^\pm]
\]
with projection along the lift. Polarization gives
\(\dQ(m^{[2]})=[m,\dQ m]=0\) since \(\dQ\) kills coordinate
squares and \(\mathfrak d\) is central. Applying \(\dQ\) to
\eqref{eq:shift} gives \((\dQ Q_\beta)h_\beta=[m,Q_\beta h_\beta]=0\),
so \(\dQ Q_\beta=0\) in either case.

For \(v=v_\beta\) put
\[
  B_\beta=c(E_{-\beta}+t E_\beta)+v^-+t v^+,\qquad
  B_\beta^{[2]}=t(c^2+Q_\beta(v))h_\beta .
\]
Indeed the two mixed brackets of opposite signs each give \(ctv\)
and cancel. Those of like signs vanish. Use \eqref{eq:shift}
and \((v^\pm)^{[2]}=0\). Distinct blocks commute by perpendicularity.
Since \(c^2+Q_\beta(v)\) is a unit near \((1,0)\), we can prescribe
coefficients separately even for dependent columns \(h_\beta\)
of \(A^\top\).

For the \(l-a\) end variables in Lemma~\ref{lem:ranks} take
\(c-(1,\ldots,1)\) in a complement of \(\im C^\top\) and
\(b\in\ker A^\top\), with \(\dQ c=\dQ b=0\). Lift
\(\operatorname{pr}_{\mathfrak d}(m^{[2]})\) to \(u\) by a linear
section of \(A^\top\) over \(\mathfrak d\subseteq\im A^\top\).
Use \(c_\beta\) and
\(t_\beta=(b_\beta+u_\beta)/(c_\beta^2+Q_\beta(v_\beta))\)
in each block. The derivation extends since \(1/f=f/f^2\).
It kills the projected error, hence \(u\) by linearity, and
therefore \(t_\beta\). Thus \(\dQ B_\beta=[m,B_\beta]\) since
\(m\) commutes with \(E_{\pm\beta}\). For \(s=m+\sum B_\beta\)
we obtain, using \(A^\top b=0\),
\[
       s^{[2]}=m^{[2]}+[m,s-m]+A^\top(b+u)=\dQ s .
\]
Since \(u\) is quadratic, the linear terms are exactly the lift of
\(m\), the bottoms \(v_\beta^-\), and the two end spaces represented
by \(c-1,b\). This proves \eqref{eq:quadratic}.

Take a basis of \(\mathfrak d\) from \((1-w)Y\) modulo two,
so \(h^{[2]}=h\) for each basis vector. These central idempotents
in \(u(\Lie M)\) kill \(k\), so the quotient retains the direct factor
computing its self-extensions. Thus pullback
gives \(H(\mathfrak e_w)\simeq H_M\). Each \(\kzero\) adds a polynomial
variable by K\"unneth. For \(w\ne1\), \(M\) has smaller semisimple rank.
Thus \eqref{eq:induction} and \eqref{eq:longcount} make \(H(\cfr)\) a
domain of dimension \(D_M+l-a=D-p-a\). Apply Proposition~\ref{prop:local}.
\end{proof}

\emph{For \(G=G_2\)}, write \(\alpha,\beta\) for the short and long simple
roots. The reflection in \(\theta=3\alpha+2\beta\) fixes \(\alpha\).
There are no triples, and \(h_\theta=h_\alpha\ne0\) spans
\(\tfr_+=\mathfrak d\). Thus \(\cfr\) consists of two lines with
zero bracket and square. The slice
\[
 s=E_{-\theta}+xE_\alpha+yE_{-\alpha}+xyE_\theta
\]
has \(s^{[2]}=xy(h_\alpha+h_\theta)=0=\dQ s\). The two parameters
join six orbit directions to give dimension eight. We return to this
distinction in Section~\ref{sec:matching}.

The next proposition recovers irreducibility of \(\NN\)
\cite[\S3.3, p.~286]{Nakano}, \cite[\S4.3, p.~82]{UGA}.
\begin{proposition}[Reduction to root vectors]\label{prop:offzero}
We have \(\NN=\overline{B\cdot X}\) and \(\dim H=D\). The nilradical
has finite length, so evaluation on \(G\cdot X\) is injective in high
degrees.
\end{proposition}
\begin{proof}
At each root vector \(H\) is locally a \(D\)-dimensional domain by
Lemma~\ref{lem:long} for its reflection. Only one component of
\(\NN\) passes through it by Lemma~\ref{lem:evaluation}. Contracting
the other cascade terms by \(\theta^\vee-\eta\) puts each factor's
\(E_{-\theta}\) in \(Z=\overline{B\cdot X}\). Since \(\dim Z=D\)
by Lemma~\ref{lem:borel}, \(Z\) is that component. It is \(G\)-stable
by connectedness and contains all long root vectors. A positive short
root vector commutes with \(E_\theta\), so their plane lies in \(\NN\),
hence in \(Z\) by uniqueness at \(E_\theta\). Conjugacy gives the rest.

Since toral squaring is injective, \(0\ne z\in\NN\) has nonempty
root support. Choose \(\nu\in Y\) with a unique positive maximum
\(m\) there. This gives a root vector \(\lim_{t\to0}t^m\Ad(\nu(t)^{-1})z\).
Every component and the nilradical support are stable under \(T\)
and dilation. Thus every component meets \(Z\) at a root vector and
equals \(Z\) by uniqueness there. Only the vertex can support the
nilradical, proving the claims by Lemma~\ref{lem:evaluation}.
\end{proof}
\section{The comparison on the open orbits}\label{sec:puncture}

We have \(x'(0)=X\) and \(x(1)\in G\cdot n\) by rank-one conjugacy.
To use \(G/J_X\) on both sides we want reduced stabilizer \(J_X\)
at \(t=1\). In \(G_2\) with short \(\alpha\), long \(\beta\) and cascade
\(3\alpha+2\beta,\alpha\), \(J_{x(1)}\) fails to fix \(X\).
The factor \(x_{-3\alpha-\beta}(t^2)\) repairs this. Squaring is
additive with zero derivative, and \eqref{eq:scaling} requires
\(\pair{\gamma}{\eta}=-4\) for \(x_\gamma(t^2)\).

\subsection{Correcting the cascade curve}
Lemma~\ref{lem:sections} gives connected \(J_n,J_X\). For
\(R=\{\alpha\in\Phi:w_0\alpha=-\alpha\}\), the roots of \(Z_G(T_0)\),
put \(R_{-4}=\{\alpha\in R:\pair{\alpha}{\eta}=-4\}\),
\(X_4=\sum_{\alpha\in R_{-4}} E_\alpha\) and
\begin{equation}\label{eq:corrected}
 \tilde x(t)=x(t)\prod_{\alpha\in R_{-4}}x_\alpha(t^2),
                       \qquad y_*=\tilde x(1).
\end{equation}

\begin{proposition}\label{prop:fixed-vector}
The map \(\tilde x:\bG_a\to G\) is a homomorphism with velocity
\(X\) and the scaling law \eqref{eq:scaling}. We have
\(y_*\in G\cdot n\) and \(J_{y_*}=J_X\).
\end{proposition}
\begin{proof}
Given the homomorphism and scaling law, it suffices to test
\(J_{y_*}\subseteq J_X\) on points by reducedness. Then
\(\dim G\cdot y_*\ge\dim G\cdot X=D=\dim\II\) forces
\(y_*\in G\cdot n\) and \(J_{y_*}=J_X\) by connectedness of \(J_X\).

\emph{A quadratic test.}
For a symplectic involution \(y\) in characteristic two,
\(v\mapsto(yv,v)\) is additive (compare \cite[before (7.2) and at
(7.7)]{AS} over finite fields). We adapt this to find a \(J_y\)-fixed vector.

First take \(G\) simple simply connected and simply laced.
The invariant form with roots of squared length two can degenerate
on \(\g\) modulo two. Instead pair the simply connected and adjoint
Chevalley lattices. Opposite root vectors pair to one and simple
coroots are dual to fundamental coweights, giving a perfect pairing
over \(\Z\). For conjugation by \(G_{\rm ad}\) set
\begin{equation}\label{eq:fixed-vector}
 c_y=\dd_1\bigl(g\mapsto(g\cdot y)y^{-1}\bigr):
       \Lie G_{\rm ad}\to\g,\qquad q_y(v)=(c_y v,v).
\end{equation}
For the universal \(y\) the transpose of \(c_y\) is \(c_{y^{-1}}\).
Over \(\Q\) this is the transpose rule for \(1-\Ad(y)\).
Flatness of the split group over \(\Z\) makes this identity and
invariance of the pairing integral. Now reduce modulo two and
take \(y=y^{-1}\). Self-adjointness gives zero polarization, so
\(q_y(v)=(Z_y,v)^2\) for a unique \(Z_y\in\g\) by perfection.
Hence \(Z_{gyg^{-1}}=\Ad(g)Z_y\) on points, so \(J_y\) fixes \(Z_y\).

\emph{Computing the vector.}
For a root \(\gamma\) put \(m_\beta=\pair{\gamma}{\beta^\vee}\).
Orthogonal projection gives \(\sum m_\beta^2\le4\), with equality
exactly on \(R\). Since \(|\pair{\gamma}{\eta}|\le\sum|m_\beta|\le
\sum m_\beta^2\), weight \(-4\) means four entries \(-1\) and
the rest zero. Then \(\gamma=-\tfrac12\sum_{\beta\in S}\beta\)
for \(S=\{\beta:m_\beta=-1\}\). These root groups commute with
each other and the negative cascade since mixed terms would have
weight \(\le-6\). This gives additivity and scaling.

For \(y=x(1),y_*\) the form \(q_y\) vanishes on the toral algebra
since \(y\in U^-\). As \(c_y E_\gamma=E_\gamma-\Ad(y)E_\gamma\),
\(q_y(E_\gamma)\) is the \(E_{-\gamma}\) coefficient of
\(\Ad(y)E_\gamma\). A term of degree \(i\) in a root parameter shifts
weight by \(i\) times its root, so we need
\[
 2\gamma=\sum_{\beta\in\kk}i_\beta\beta
          -\sum_{\alpha\in R_{-4}}j_\alpha\alpha,\qquad
                 i_\beta,j_\alpha\in\Z_{\ge0}.
\]
Thus \(\gamma\in R\) and the coefficients \(m_\beta\) of \(2\gamma\)
in the cascade basis are nonnegative. If one is two, \(\gamma\in\kk\)
and only the rank-one term contributes, with coefficient one.

Otherwise four \(m_\beta\) are one. The cascade alone gives one term.
After each subtraction the next pairing remains one by orthogonality,
so each step has unit coefficient by \eqref{eq:string}. A correction
uses half a unit on four indices, necessarily these four.
Only \(-\gamma\) can intervene, with exponent two and no cascade
factors. This rank-one term for \(y_*\) cancels the first contribution.
Thus
\begin{equation}\label{eq:fixed-curve}
 q_{x(1)}(v)=(X+X_4,v)^2,\qquad q_{y_*}(v)=(X,v)^2 .
\end{equation}

\emph{Folding.}
Realize the simply connected groups of types \(B_n,C_n,F_4,G_2\)
as pinned fixed groups in simply connected groups of types
\(D_{n+1},A_{2n-1},E_6,D_4\), respectively (triality for \(D_4\)).
The permuted fundamental weights give free coinvariants and no
\(A_{2n}\) is folded. Thus the fixed groups are connected and
smooth even at two \cite[Thm.~5.1(2)--(3) and Ex.~5.4]{ALRR}.
Root groups are diagonal products over orbits of mutually orthogonal
roots \cite[\S\S4.1, 4.3.1, Prop.~5.5, Rem.~5.6 and
Prop.~6.1]{ALRR}.
The new simple coroots are the orbit sums, a basis of the invariant
cocharacters, giving simple connectedness.

Highest roots in an orbit of components restrict to the same highest
root since restriction preserves order. Pairing with the coroot sum
tests perpendicularity to each, as a root lies in just one component.
Thus perpendicular systems correspond by orbits. Recursion gives the
folded cascade and identifies the two \(\eta\)'s. Hence an orbit
restricts to a root of weight \(-4\) precisely when its members have
weight \(-4\). All such roots lie in \(R\) upstairs by the bound above
and downstairs since \(w_0=-1\). The inclusion and its injective differential carry both
curves and \(X,X_4\) to their ambient counterparts. Hence \(J_{y_*}\)
fixes \(X\) and \(J_{x(1)}\) fixes \(X+X_4\).

\emph{Central descent.}
Pass from the simply connected derived cover times the central
torus to \(G\). A point centralizing either involution lifts to one
centralizing its involutory lift, since the commutator is a central
point of square one, hence trivial. The differential carries the
indicated vectors to their namesakes.
\end{proof}

\emph{The correction in \(G_2\).}
In \(D_4\) the cascade consists of \(e_1+e_2\) and the three outer
simple roots \(e_1-e_2,e_3\pm e_4\). Thus \(\eta=2(e_1+e_3)\)
and the only correction root is \(-e_1-e_3\). Under triality the
outer roots restrict to \(\alpha\), the middle root to \(\beta\).
This gives \(\theta,\alpha\) and the correction \(-3\alpha-\beta\)
above.

To see the failure before correction, put \(u=x_\theta(1)x_\alpha(1)\).
Then \(u^{-1}x(1)u=n\) by rank one, and \(n\) centralizes \(n_\beta\)
since \(w_0=-1\). But \(\Ad(u^{-1})X\) has root support
\(\{\pm\theta,\pm\alpha\}\), which \(s_\beta\) moves. Thus
\(un_\beta u^{-1}\) centralizes \(x(1)\) and moves \(X\).

\subsection{The two evaluations and their leading terms}
For \(X\) put
\[
 S=R_X^2,\qquad
 \mathrm{ev}_X:H\longrightarrow S,\qquad
        [p]\longmapsto\bigl(g\mapsto p(\Ad(g)X)\bigr),
\]
landing in \(S\) by Lemmas~\ref{lem:bar} and~\ref{lem:sections}.
As \(\eta\) normalizes \(J_X\) by \eqref{eq:scaling}, grade \(S\)
by half the right weight,
\begin{equation}\label{eq:sectioneval}
 b\in S_q\quad\Longleftrightarrow\quad
               b(g\eta(s)^{-1})=s^{2q}b(g),
\end{equation}
making \(\mathrm{ev}_X\) graded. By \(J_{y_*}=J_X\) and
Proposition~\ref{prop:tate} we have
\begin{equation}\label{eq:tate-orbit}
                      e_{y_*}:\TT_G\isoto S .
\end{equation}
Thus \(S^{(-1)}\) has the filtration of Theorem~\ref{thm:weights}.
Multiplicity one makes each highest line of \(S\) homogeneous.
For its generator \(b\in S_q\) of weight \(2\lambda\) with \(b(1)=1\),
\(s^{2q}=b(\eta(s)^{-1})=s^{2d(\lambda)}\).
Thus the whole factor has degree \(d(\lambda)\) by Lemma~\ref{lem:hull},
so \(S_{<0}=0,\ S_0=k\).

\begin{proposition}\label{prop:upper}
The map \(\mathrm{ev}_X:H\to S\) has finite-dimensional kernel
and cokernel.
\end{proposition}
\begin{proof}
In the diagram
\[
             \gr_F\TT_G\xrightarrow{\ \iota\ } S
                        \xleftarrow{\ \mathrm{ev}_X\ } H ,
\]
let \(\iota\) send \([a]\in(\gr_F\TT_G)_q\)
(\(a\in k[G]^\sigma\cap\m_1^q\)) to
\begin{equation}\label{eq:velocity}
        [t^q]\,a(g\tilde x(t)g^{-1})=(\operatorname{in}_q a)(\Ad(g)X).
\end{equation}
Transfers vanish here, so \(\iota\) is well defined with image in
\(\mathrm{ev}_X(H)\) by Lemma~\ref{lem:inversion-d}. Where \(\mathrm{ev}_X\)
is injective, vanishing for all \(g\) forces a boundary symbol.
Cancelling it proves injectivity of \(\iota\) in that degree, hence
in high degrees by Proposition~\ref{prop:offzero}.

If \(a\) represents \(b=\sum_j b_j\in S\) under \eqref{eq:tate-orbit},
then \(\tilde x(s^2)=\eta(s)^{-1}y_*\eta(s)\) gives
\(a(g\tilde x(t)g^{-1})=\sum_j t^j b_j(g)\). Thus
\(F^q\subseteq S_{\ge q}\), giving separation and
\begin{equation}\label{eq:count}
 \dim(\gr_F\TT_G)_{<q}=\dim(\TT_G/F^q)\ \ge\ \dim S_{<q},
\end{equation}
finite by restriction to jets at \(1\). By rank-nullity,
\(\dim(\operatorname{coker}\iota)_{<q}\le\dim\ker\iota<\infty\)
uniformly in \(q\), giving finite cokernel for both arrows.
\end{proof}

One weight bound gives uniqueness of the splitting and of integration.

\begin{lemma}\label{lem:rigid}
The only possible \(\eta\)-weights in \(\g^{J_X}\) are \(0,-2\).
The weight-zero part is central, and \(\Ad(\eta(s)^{-1})v=s^2v\)
for every \(v\in\NN^{J_X}\).
\end{lemma}
\begin{proof}
For \(0\ne v\in\g^{J_X}\) of weight \(-q\),
\(\ell\mapsto(g\mapsto\ell(\Ad(g)v)^2)\) maps \(\g^*\) equivariantly
to \(S_q^{(-1)}\). A highest weight \(\lambda\) in the image is zero
or a dominant root, with \(q=d(\lambda)\) by multiplicity one.
For the highest root \(d=2\). For a dominant short root put
\(m_\beta=\pair{\lambda}{\beta^\vee}\ge0\). Lemma~\ref{lem:cascade}
gives \(4=\sum_{\beta\in\kk}m_\beta\pair{\beta}{\lambda^\vee}\).
The highest root contributes at least two with \(m_\beta=1\).
Thus \(0<d(\lambda)\le3\), even by \eqref{eq:parity}.

In weight zero these functions lie in \(S_0=k\), so \(v\) is
\(G\)-fixed, hence in \(\g^T=\tfr\). Since \(\eta\) normalizes \(J_X\), the weight-zero
part of \(v\in\NN^{J_X}\) is \(\lim_{s\to0}\Ad(\eta(s)^{-1})v\).
It is toral and square-zero, hence zero.
\end{proof}

Since \(J_{x(1)}\) fixes \(X+X_4\), it equals \(J_X\) exactly
when \(R_{-4}=\varnothing\) by Lemma~\ref{lem:rigid}.
In types \(A,C\) (including \(B_2=C_2\)) the standard coordinates
of \(\eta\) are \(0,\pm1\), so every root has value at most two.
In every other simple type \(R\) contains a long \(A_2\) (adjacent
opposition-fixed long nodes or the long roots of \(G_2\)), hence
a long \(\gamma\) outside \(\pm\kk\). By the reflection
product and maximal length,
\[
   4=\sum_{\beta\in\kk}\pair{\gamma}{\beta^\vee}
              \pair{\beta}{\gamma^\vee}
     =\sum_{\beta\in\kk}|\pair{\gamma}{\beta^\vee}|.
\]
Cascade reflections can make every pairing nonpositive, giving a
root of weight \(-4\). Thus the quadratic correction is needed
precisely where the complex cascade orbit fails to be spherical
\cite[Prop.~9.2]{Panyushev}.

\section{The vertex and the symbol map}\label{sec:vertex}

In positive semisimple rank the canonical shift of \(S\) forces the
kernel and cokernel in Proposition~\ref{prop:upper} to vanish,
completing the induction for \eqref{eq:induction}.

\subsection{The anticanonical weight}
Here \(J=\varnothing\) suffices. For orbit closures allow any
opposition-stable set \(J\) of simple roots and put
\[
 \Lambda_J=\{\lambda\in\Lambda:\pair{\lambda}{\alpha^\vee}=0
                           \text{ for }\alpha\in J\},\qquad
 \delta_J=2\rho-2\rho_J ,
\]
where \(2\rho_J\) sums the \(N_J\) positive roots on \(J\).
If \(r_J\) counts opposition orbits outside \(J\), set
\(D(J)=N-N_J+r_J\), so \(D(\varnothing)=D=d(2\rho)\).

\begin{proposition}\label{prop:cartan}
Let \(R\) be a domain with a rational \(G\)-action and a good
filtration, with \(R^U\simeq k[\Lambda_J']\) as weight-graded algebras,
where \(\Lambda_J'=\Lambda_J\cap\Lambda'\) for any finite-index
sublattice \(\Lambda'\subseteq\Z\Lambda_J\) containing \(\delta_J\).
Then \(R\) is finitely generated, normal, Gorenstein and strongly
\(F\)-regular, of dimension \(D(J)\). Under a \(G\)-stable grading
placing each \(\lambda\)-highest line in degree \(\ell(\lambda)\)
(\(\ell=d\) or \(h\)),
\[
                 \omega_R\simeq R(-\ell(\delta_J))
\]
with invariant generator.
\end{proposition}
\begin{proof}
\emph{The height Rees ring.}
We compute the canonical module on \(\gr_W R\) and lift a generator.
Set \(E=\bigoplus_{m\ge0}W_mR\,z^m\), with fibers \(C=\gr_W R\)
and \(R\) at \(0,1\). Indeed exact division by \(z-1\) uses partial
sums of coefficients and so stays in \(E\).
Each \(W_mR\) has a good filtration by Lemma~\ref{lem:hull}, hence
so does \(E\). A highest line first occurs at its height, giving
\(R^U[z]\simeq E^U\) via \(x^\lambda\mapsto x^\lambda z^{h(\lambda)}\),
\(z\mapsto z\).

On the simply connected derived cover one simple coroot pairing
per opposition orbit outside \(J\) gives \(\mathbb N^{r_J}\).
Self-dual weights kill the central torus, so
\(\Lambda_J'=\Xi\cap\mathbb N^{r_J}\) for a lattice \(\Xi\) of finite
index. Reduce exponents modulo that index for finite generation.
Projection onto monomials with exponents in \(\Xi\) retracts the
polynomial ring as a module. Thus \(R^U,E^U\) are strongly \(F\)-regular.
This and good filtration give finite generation and \(F\)-rationality
of \(R,E\), hence normality and Cohen--Macaulayness \cite[Cor.~3.9 and
Lemma~2.4(iii)--(v)]{Hashimoto}. Both fibers have dimension \(\dim E-1\).

\emph{The shift on the graded fiber.}
By Lemma~\ref{lem:hull}, \(C\) is the multisection ring
\begin{equation}\label{eq:reciprocity}
    C=\bigoplus_{\lambda\in\Z\Lambda_J'}
           \HH^0(G/P_J^-,\mathcal L_\lambda)
      =\bigoplus_{\lambda\in\Lambda_J'}\nabla(\lambda),
\end{equation}
where \(\mathcal L_\lambda\) has fiber character \(\lambda\) on
\(P_J^-\) (pullback to \(G/B^-\) preserves sections).
Degrees on simple root curves embed \(\Z\Lambda'_J\) in
\(\operatorname{Pic}(G/P_J^-)\). This lattice contains \(\delta_J\),
anticanonical by the tangent determinant and ample by positivity
off \(J\) \cite[Exercise~3.1.E(1)]{BK}. Thus \(\dim C=D(J)\).
Ratios of sections of a very ample multiple give the flag function
field and a lattice basis adds \(r_J\) independent variables.
The flag variety is smooth projective with only constant functions
and \(C=E/(z)\) is Noetherian. By Hashimoto--Kurano \cite[Thm.~1.2]{HK},
\((\omega_C)_\lambda=\HH^0(G/P_J^-,\mathcal L_{\lambda-\delta_J})\)
with section multiplication (direct if \(C=k\)). By \eqref{eq:hull}
each summand has its highest line's degree.
The generator has bidegree \((h(\delta_J),\ell(\delta_J))\)
(omit \(\ell\) when ungraded).

\emph{Lifting the generator.}
Compute canonical modules by graded \(\Ext\) over a \(G\)-stable
polynomial presentation \cite[Prop.~3.6.12(b) and
Cor.~3.6.14]{BH}. Only the codimension term survives by
Cohen--Macaulayness. Apply this to \(E(-1,0)\xrightarrow{z}E\)
with cokernel \(C\), then to \(z-1\) of internal degree zero, forgetting height,
to obtain
\[
       \omega_E/z\omega_E\simeq\omega_C(-1,0),\qquad
       \omega_E/(z-1)\omega_E\simeq\omega_R .
\]
Lift the first generator in bidegree
\((h(\delta_J)+1,\ell(\delta_J))\). It generates by graded Nakayama
in \(z\)-degree, freely since \(\omega_E\) has rank one over the
domain \(E\). Its line is \(G\)-stable as \(E_0=k\).
The derived group has no characters and the central torus acts
trivially on each layer, hence on \(E\) and \(\omega_E\).
Thus the generator is fixed. Specialize at \(1\) for \(\omega_R\)
and apply \cite[Lemma~2.4(viii)]{Hashimoto} for strong \(F\)-regularity.
\end{proof}

\subsection{Evaluation and splitting}
\begin{proposition}\label{prop:vertex}
Evaluation \(\mathrm{ev}_X:H\to S\) is an isomorphism.
\end{proposition}
\begin{proof}
Taking \cech{} cohomology first excludes positive total degrees.
Taking \(\dQ\)-cohomology first detects both defects in
Proposition~\ref{prop:upper}.

Use the augmented \cech{} complex on the squares of a basis
\(u_1,\ldots,u_b\) of \(\g^*\), with \(Q\) in column \(0\).
As \(\dQ\) kills squares, it extends vertically, raising internal
degree \(q\). Bounded columns \(0\le p\le b\) give convergence in total
degree \(p+q\) even for unbounded \(q\) \cite[Tag~0132]{Stacks}.
Horizontally tensor \(k[u_i]\to k[u_i,u_i^{-1}]\). Only column \(b\)
survives, with negative exponents, so \(q\le-b\) and
\(\HH^n(\Tot)=0\) for \(n>0\).

Vertically we get the augmented \cech{} complex of \(H\) by flatness
of localization over \(Q^2\). The squares generate an ideal of
radical \(\m\) by Lemma~\ref{lem:evaluation}, so
\begin{equation}\label{eq:vertical}
 E_2^{p,q}=\HH^p_{\m}(H)_q,\qquad
 d_j:E_j^{p,q}\longrightarrow E_j^{p+j,q+1-j}.
\end{equation}

Compare \cite[Thm.~2.1 and Cors.~2.2--2.3]{Greenlees},
\cite[Prop.~5.17 and Rem.~5.18]{BHV} and, for stable local
duality at primes in \(\operatorname{Proj}\), \cite[Thm.~1.2]{BIKP}.

The finite cokernel makes \(S\) finite over \(H\), so
\(\sqrt{\m S}=S_+\). Proposition~\ref{prop:cartan} for \(S^{(-1)}\),
\(J=\varnothing\), gives Cohen--Macaulayness, dimension \(D\ge2\)
and \(\omega_S\simeq S(-D)\) as \(d(2\rho)=D\).
Only \(\HH^D_{\m}(S)\) survives, with
\(\HH^D_{\m}(S)_q^*\simeq S_{-q-D}\) by graded local duality
\cite[Thm.~3.6.19]{BH}. Factor \(\mathrm{ev}_X\) through its image.
The two exact sequences and finite length of the defects give
\begin{equation}\label{eq:defects}
 0\to \HH^0_{\m}(H)\to H\xrightarrow{\ \mathrm{ev}_X\ }S
   \to \HH^1_{\m}(H)\to0
\end{equation}
and \(\HH^p_{\m}(H)\simeq\HH^p_{\m}(S)\) for \(p\ge2\).
No \(d_j\) for \(j\ge2\) enters columns \(0,1\). Nonzero outgoing
differentials raise total degree and can only reach column \(D\),
supported in total degrees \(\le0\). Thus in positive total degree
the kernel (\(q>0\)) and cokernel (\(q\ge0\)) survive to the limit
and vanish. Constants inject.
\end{proof}

Since \(S\) is a \(D\)-dimensional domain, this closes
\eqref{eq:induction}. In \(G_2\), \(D=8\) and
\(\eta=2(\alpha^\vee+\beta^\vee)\). In degree two the only targets
for kernel and cokernel are \((8,-5),(8,-4)\), both zero.
Thus both fundamental weights contribute, giving \(\dim H^2=7+14=21\).

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:weights}]
For tori both rings are \(k\). Otherwise \eqref{eq:tate-orbit} and
Proposition~\ref{prop:vertex} identify them with \(S=R_X^{G_1}\)
by Lemma~\ref{lem:sections}. Now \eqref{eq:infinitesimal} follows
by density and \(\Dist(G_1)=u(\g)\).

Now \(\iota\) is injective in every degree by boundary cancellation.
For \(b\in F^r\setminus F^{r+1}\), \eqref{eq:velocity} detects order \(r\)
on some conjugate of \(\tilde x\), hence in \(k[\II]\).
Thus \(F^q=\TT_G\cap\nfr_\II^q\) for the ideal \(\nfr_\II\) of \(1\).
The symbol map is \(\mathrm{ev}_X^{-1}\iota\). By \eqref{eq:tate-orbit} set
\begin{equation}\label{eq:splitting}
 \varphi:H_G\isoto\TT_G,\qquad
            e_{y_*}(\varphi[p])(g)=p(\Ad(g)X).
\end{equation}
For a degree-\(q\) cycle \(p\), scaling gives
\(\varphi[p](g\tilde x(t)g^{-1})=t^q p(\Ad(g)X)\).
By \eqref{eq:velocity} any lower \(F\)-order would appear on some such curve.
Thus \(\varphi[p]\in F^q\) with symbol \([p]\), proving surjectivity
on symbols and splitting \(F\).

\emph{Equivariant maps preserve degree.}
For a Levi \(L\) and an \(L\)-equivariant algebra map \(f:H_G\to H_L\),
evaluation at \(X_L\) after \(f\) gives a point of
\(\Spec H_G\), hence a unique \(v\in\NN\) by Lemma~\ref{lem:evaluation}.
Equivariance gives
\[
       f([p])(\Ad(g)X_L)=p(\Ad(g)v)\qquad(g\in L).
\]
Thus the reduced stabilizer \(J_{X_L}\) in \(L\) fixes \(v\).
It contains \((Z(L)_{\red})^\circ\), with centralizer \(L\) in \(G\),
so \(v\in\NN_L\). By Lemma~\ref{lem:rigid} for \(L\),
\(\eta_L(s)^{-1}\) scales \(X_L,v\) by \(s^2\). Replacing \(g\)
by \(g\eta_L(s)^{-1}\) and comparing powers of \(s\) on the dense
orbit shows \(f\) is graded. As \(L\cdot v\subseteq\NN_L\), \(f\)
kills the restriction kernel.

Conversely take \(v\) in the weight \(-2\) space of
\((\Lie L)^{J_{X_L}}\). Its restricted square vanishes since this
fixed space has no weight \(-4\). Thus \(g\mapsto p(\Ad(g)v)\)
lies in \(R_{X_L}^{L_1}=R_{X_L}^2=H_L\) by Lemma~\ref{lem:sections}
and evaluation for \(L\), giving such a map.

By the lowest nonzero symbol, order under \(\varphi\) equals the
least degree present. Thus \(\varphi^{-1}\) is filtered. For another
splitting \(\varphi'\), \(\varphi^{-1}\varphi'\) is graded by the case
\(L=G\) and induces the identity on symbols, hence is the identity.
Likewise \(\varphi_L^{-1}\circ\mathrm{res}\circ\varphi_G\) is graded
and agrees with restriction on symbols, hence equals restriction.
Compatible pinnings in \eqref{eq:splitting} give compatibility with
central isogenies.

\emph{Weights and restriction.}
Proposition~\ref{prop:tate} and \eqref{eq:sectioneval} give the
weights and degrees, Proposition~\ref{prop:cartan} the ring and
duality assertions. To lift a highest line of \(\TT_L^{(-1)}\)
of weight \(\lambda\) for \(L\supseteq T\), choose the ambient Borel
to make \(\lambda\) dominant while retaining \(\Phi^+(L)\)
(perturb by a small multiple of \(\rho_L\), then into a chamber).
Now \(w_0(L)\lambda=-\lambda\) is antidominant in \(W\cdot\lambda\),
so \(\lambda\in\Lambda\). Since \(n_L\) takes the highest vector
of the ambient Weyl module to its lowest line,
\(a_\lambda(n_L)\ne0\), whereas transfers vanish there.
Thus \(a_\lambda\) lifts the desired line by multiplicity one.
The compatible splittings give this lift in cohomology too. Multiplicity one
makes both lines homogeneous, so graded restriction gives
\(d_L(\lambda)=d_G(\lambda)\) in this chamber.
The untwisted source has a good \(L\)-filtration by Donkin--Mathieu
\cite[Cor.~4.2.15]{BK}. Lemma~\ref{lem:hull}(2) now gives surjectivity
with good kernel, hence also the unique factorization of \(f\).
\end{proof}
\subsection{Central descent}\label{sec:central}
Compare \(\SL_p\to\PGL_p\) at \(p>2\) in \cite[\S6.4(1)]{AJ}
and \(k[G]\)-coefficients in \cite[opening reduction in the proof
of Thm.~3.1 and corrigendum (2)]{Tange}.

\begin{proposition}\label{prop:centralimages}
For a central isogeny \(\pi:\widetilde G\to G\) with kernel \(C\),
pullback identifies
\begin{equation}\label{eq:images}
        H_G=(H_{\widetilde G})^{C^{(1)}},\qquad
        \TT_G=(\TT_{\widetilde G})^{C^{(1)}}
\end{equation}
for the actions factored through \(\widetilde G^{(1)}\), and
\begin{equation}\label{eq:induced-order}
        F^q\TT_G=\TT_G\cap F^q\TT_{\widetilde G}.
\end{equation}
\end{proposition}
\begin{proof}
Compatible root parameters lift \(X,y_*\), so both maps of
reduced loci are dominant. Thus pullback is injective by
\eqref{eq:infinitesimal}, also on symbols by \eqref{eq:main},
giving \eqref{eq:induced-order}. After untwisting the images are
\(C\)-fixed since \(\ker\pi^{(1)}=C^{(1)}\). In Theorem~\ref{thm:weights},
invariants of diagonalizable \(C\) are exact and retain precisely
the summands whose highest weights descend, each having one central
character. The flag varieties agree, so dimensions match on every \(W_m\),
finite by Lemma~\ref{lem:cascade}. This proves equality.
\end{proof}

\begin{example}[Rank one]\label{ex:sl2}
For \(\SL_2\), \(\tilde x(t)=1+tX\), so \eqref{eq:splitting} sends
\(u,v\) to \(b,c\) (the twisted natural module). Both \(\PGL_2,\GL_2\)
select \(k[u^2,uv,v^2]\) by \eqref{eq:images} (via
\(\SL_2\times\bG_m\) for \(\GL_2\)). The class pulling back to \(b^2\)
has order two in \(k[\II_{\PGL_2}]\) yet lies outside the square
of the augmentation ideal of \(\TT_{\PGL_2}\).

The reduced Lie cones for \(\SL_2,\GL_2\) are \(h^2=uv\).
For \(\PGL_2\) (diagonal \((w,0)\) modulo scalars) the cone is the
plane \(w=0\), so \(uv\) is a square only on the first two.
By Cayley--Hamilton a matrix with scalar square has equal diagonals
\(a\) on points (compare \(\mathrm{diag}(1+\epsilon,1)\) over
\(k[\epsilon]/(\epsilon^2)\)). Thus
\(\II_{\PGL_2}=\bP^2\setminus\{a^2=bc\}\)
has \(\operatorname{Pic}=\Z/2\Z\), unlike the plane
\cite[v1, Ex.~1.2]{Cotner22}, \cite[Ex.~1.4]{Cotner}.
No map from all of \(\mathbb A^2\) is \'etale
at a point over \([0:1:1]\). Indeed it has polynomial coordinates
since \(\operatorname{Pic}(\mathbb A^2)=0\), with \(a^2+bc\) a
constant unit. Thus \(\dd(c/b)\) pulls back to zero.
For \(\PGL_p\) in characteristic \(p\) see \cite[Rem.~2.19]{BDP} on
the failure of joint regularity for exponentials and \(t\)-power maps.
For Taylor's obstruction to an equivariant isomorphism see
\cite[Cor.~7.0.3, Rem.~7.0.4 and \S8]{SobajeGen}.
\end{example}

For \((\SL_2\times\SL_2)/\mu_2^{\mathrm{diag}}\) one retains even
\emph{total} degree in four variables. Separate adjoint quotients miss
the four mixed quadrics.

\begin{corollary}[Other ground fields]\label{cor:field}
For connected reductive groups over any field of characteristic two,
Theorem~\ref{thm:main} and the factorization of equivariant maps
through Levi restriction hold. A Levi here is a \(k\)-subgroup
becoming a Levi subgroup over \(\bar k\).
\end{corollary}
\begin{proof}
Equivariance is for group schemes. Take a finite Galois splitting field \(K/k\).
Separability makes both reductions commute with extension to \(K\).
There \(G\) and the equations come from a split \(\F_2\)-model
\cite[23.28, 23.55--23.56]{Milne} whose reduced loci
are geometrically reduced by perfection. Thus reduction commutes
here with extension to \(\bar k\). So do \(G_1\), both complexes and cohomology (read
\eqref{eq:differential} polynomially). Flatness preserves invariants
as kernels of coaction differences, ideal powers, finite intersections and images.
Hence the comparisons, intrinsic order, Levi surjectivity and
Frobenius factorizations descend. Separation follows by injection.

The evaluations in \eqref{eq:splitting} into \(K[G_K]\) are injective
with equal images as over \(\bar k\). Uniqueness over \(\bar k\) makes
their comparison Galois invariant, so it descends. For factorization
check grading and vanishing on the restriction kernel over \(\bar k\).

Finite generation descends via generator coefficients, integrality by
injection and Gorensteinness by flat descent \cite[Tag~0BJL]{Stacks}.
For either ring \(R\), \(\bar R=R\otimes_k\bar k\) is \(F\)-finite
and strongly \(F\)-regular. For \(0\ne c\in R\) some \(\bar R\)-linear
\(F_*^e\bar R\to\bar R\) (\(e>0\)) sends \(F_*^ec\) to \(1\).
Restrict to \(F_*^eR\) and compose with \(\mathrm{id}_R\otimes\epsilon\)
for a \(k\)-linear retraction \(\epsilon:\bar k\to k\). This gives
very strong, hence strong, \(F\)-regularity and normality
\cite[(2.3) and Lemma~2.4(i),(ii),(iv)]{Hashimoto}.
\end{proof}
\subsection{Strictness and the flat family}\label{sec:family}

Over any field of characteristic two form the extended Rees rings
for order at \(1\) on cochains and in Tate cohomology,
\begin{equation}\label{eq:intrinsic-rees}
 \mathscr P=\sum_{q\in\Z}\m_1^q t^{-q},\qquad
 \RR=\sum_{q\in\Z}F^q\TT_G\,t^{-q}
     =\left(\sum_{q\in\Z}\nfr_\II^q t^{-q}\right)^{G_1}.
\end{equation}
The last equality follows from Theorem~\ref{thm:main}.
On \(\mathscr P\), \(\Delta=t^{-1}\partial\) has degree one for
\(\deg t=-1\) by Lemma~\ref{lem:inversion-d}. Since
\[
     \Delta^2=0,\qquad \Delta(ab)=a\Delta b+b\Delta a+t\Delta a\,\Delta b ,
\]
homology is an algebra after any base change. Moreover
\(a\mapsto a+u\Delta a\) gives an action of the subgroup \(u^2=tu\)
of \(\bG_a\) over \(k[t]\), the Tate--Oort group with \((a,c)=(t,0)\)
\cite[p.~1]{TO}. Inversion on \(G\) thus deforms to the
\(\alpha_2\)-action generated by \(\dQ\) on \(\g\).

\begin{theorem}\label{thm:relative}
Inverting \(t\) embeds \(\HH(\mathscr P,\Delta)\) in
\(\TT_G[t,t^{-1}]\) with image \(\RR\). Thus
\begin{equation}\label{eq:strict}
           \partial A\cap\m_1^{q+1}=\partial(\m_1^q)\qquad(q\ge0).
\end{equation}
Homology commutes with arbitrary base change and is constant via
the equivariant \(k[t]\)-algebra isomorphism
\begin{equation}\label{eq:constant}
      H_G[t]\isoto\RR,\qquad
                a\longmapsto\varphi(a)t^{-q}\quad(a\in H_G^q).
\end{equation}
The total ring and all fibers are finitely generated normal
Gorenstein domains and strongly \(F\)-regular.
\end{theorem}
\begin{proof}
Reduction modulo \(t\) gives \((Q,\dQ)\), surjectively on homology by
\eqref{eq:main}, so \(t\)-multiplication on homology injects by the
exact sequence. In degree \(j\), inverting \(t\) thus identifies
\((A^\sigma\cap\m_1^j)/\partial(\m_1^{j-1})\) with \(F^j\TT_G\),
proving \eqref{eq:strict}. The splitting gives \eqref{eq:constant}, so
homology is free and \(\im\Delta\subseteq A[t,t^{-1}]\) is
\(k[t]\)-torsion-free (hence flat), preserving homology under base
change. Ring properties follow from Theorem~\ref{thm:main} and the
proofs of Proposition~\ref{prop:cartan} and Corollary~\ref{cor:field}.
\end{proof}

\section{Restriction and orbit closures}\label{sec:orbits}

Return to \(k=\bar k\). For \(V=\II\) or \(\NN\) and nonempty reduced
closed invariant \(Z\subseteq V\), put \(A_Z=k[Z]^\g,\ M_Z=A_Z^{(-1)}\).
Let \(\Lambda(Z)\) index the highest lines of \(M_V\) surviving on \(Z\).
A \(G_1\)-invariant on \(Z\) lifts to \(V\) after squaring. To lift it directly
we give the kernel a good filtration using one Frobenius splitting
for all \(Z\), an additive \(\Sigma\) with \(\Sigma(a^2b)=a\Sigma(b)\),
\(\Sigma(1)=1\). Compatibility means preserving the defining ideal.

\subsection{Simultaneous splitting}
By \eqref{eq:splitting} and Proposition~\ref{prop:tate},
\(M_V=R_n=k[G/J_n]\). Over \(G\) the cover
\(G/J_n\to G/C_n\subseteq\II\) becomes a product with \(C_n/J_n\),
hence is finite. Thus \(G/J_n\) is quasi-affine, an open orbit in
\(\mathcal X=\Spec M_V\). By Lemma~\ref{lem:borel}, \(B\cap J_n\subseteq T\).
It kills the highest weights generating \(\Gamma\) by evaluation at
\(1\), so \(B\cap J_n=T_0\) as schemes.

\begin{lemma}\label{lem:canonical}
One \(B\)-canonical Frobenius splitting on \(G/J_n\) extends
to every normal equivariant embedding, preserving the ideals of
all closed \(G\)-stable subsets and all \(B\)-stable prime divisors.
\end{lemma}
\begin{proof}
Compare Tange \cite[Lemma~1.3 and Thm.~2.2]{TangeSph}. First take
\(G\) semisimple simply connected. Let \(\omega\) be the invariant
volume on \(\mathcal X\) of cup degree \(D\) (Theorem~\ref{thm:weights}).
A highest function \(f_+\) of weight \(\rho\) generates the Steinberg
module \(\Delta(\rho)=\nabla(\rho)\). Put \(f_-=nf_+\) and use
\(f_+f_-/\omega\) to define
\begin{equation}\label{eq:cartier}
             \Sigma(a)\omega=\operatorname{Cartier}(a f_+ f_- \omega)
\end{equation}
on the smooth locus \cite[Lemma~1.3.6--Thm.~1.3.8]{BK}.
It is \(B\)-canonical \cite[Def.~4.1.4]{BK} for
\((c*\Sigma)(a)=\Sigma(ca)\). Indeed \(T\) fixes the section, and
each simple positive root group fixes \(f_+\) and moves \(f_-\)
in a string of length one.

As \(2d(\rho)=D\) and Cartier halves degrees, \(\Sigma(1)\) is
constant by normality. On \(U\times T/T_0\) with coordinates
\(u_\alpha,t\), left invariance gives \(\omega\) proportional to
\(t^{-2\rho}\,\dd u\,\dd\log t\). Normalize \(f_+(ut)=t^{-\rho}\).
For a reduced word \(w_0=s_{i_1}\cdots s_{i_N}\) with prefixes
\(v_j\), take coordinates in the order \(\beta_j=v_{j-1}\alpha_{i_j}\).
In \(u^{-1}f_-\) the coefficient of \(\prod u_\alpha\) is
\(E_{\beta_N}\cdots E_{\beta_1}f_-\). Each step takes the extremal
line of weight \(-v_{j-1}\rho\) to that of weight \(-v_j\rho\).
Indeed conjugating back gives a simple raising operator on the
lowest line, nonzero since the coroot acts by \(-1\).
Thus the coefficient in \(f_-(ut)\) is proportional to
\(t^{-\rho}\) and nonzero (compare \cite[proof of Thm.~2.3.1]{BK}).
Cartier keeps odd exponents, sending \(u_\alpha^{2j+1}\) to \(u_\alpha^j\),
so only this term survives at \(u=0\). On logarithmic coordinates
it halves the exponent \(-4\rho\). Thus \(\Sigma(1)\ne0\). Rescale to split.

Wedge the vector fields from bases of \(\Lie U\) and a complement
to \(\Lie T_0\) in \(\tfr\). This \(U\)-fixed section of weight
\(2\rho\), nonzero on the open \(B\)-orbit, is proportional to
\(f_+^2/\omega\) since their ratio is \(B\)-invariant. It vanishes on each
\(B\)-stable prime divisor by tangency. If the divisor meets
\(G/J_n\), then \(\omega\) is a unit at its generic point, so
\(f_+\) vanishes along it and \(f_-\) is regular.
On a boundary divisor the valuation is \(G\)-invariant,
so \(f_-\) has the same order as \(f_+\). Thus \(f_+f_-/\omega\)
still vanishes on each such divisor. This extends \(\Sigma\) by
normality and gives compatibility, since a parameter dividing
both section and input comes out of Cartier as a factor.

On the normalized blowup of a proper invariant subvariety, a
component of its inverse image divisor dominates the center and
is invariant by connectedness. Push forward by normality and
\cite[Lemma~1.1.8(ii)]{BK} for compatibility with the center.

In general take a central isogeny \(\widetilde G\to G\) from a simply
connected semisimple group times a torus, with kernel \(C\).
The torus acts trivially. By \eqref{eq:images} the affine ring and
function field downstairs are \(C\)-invariants. The finite character
grading gives a finite map. Only the upstairs open orbit lies over
the open orbit, as the boundary has closed invariant image of smaller
dimension. Thus normalization in the larger field recovers this orbit
in any embedding. Normality of the product with \(\widetilde G\) lifts
the action. Integrality and normality recover the original sheaf
as invariants.

On invariant inputs project \(\Sigma\) to \(C\)-weight zero.
Projection fixes \(1\), is linear over invariants and commutes
with root groups, preserving splitting and canonicity. The reduced
preimages in question are compatibly split and stable under the
smooth upstairs Borel, so projection preserves their \(C\)-graded ideals.
\end{proof}

\subsection{Restriction}
Glue two copies of \(\mathcal X\) along the zero set of the restriction
kernel. The kernel becomes a \(G\)-module summand of the coordinate ring.

\begin{proposition}
Restriction\label{prop:restriction} \(M_V\to M_Z\) is surjective, strictly for \(W\), and its
kernel has a good filtration. On associated gradeds it projects
the section algebra onto the summands indexed by \(\Lambda(Z)\).
If \(Z\) is irreducible, \(\Lambda(Z)=\Lambda_J\) for some \(J\)
as in Proposition~\ref{prop:cartan}. In that case \(A_Z\) is normal,
Gorenstein and strongly \(F\)-regular, with
\(\dim Z=\dim A_Z=D(J)\).
\end{proposition}
\begin{proof}
The kernel \(I\) is radical and \(G\)-stable. Lemma~\ref{lem:canonical}
splits the reduced ring \(M_V\times_{M_Z}M_V\) coordinatewise and
\(B\)-canonically. Even before surjectivity, \((a,b)\mapsto(a,b-a)\)
identifies it with \(M_V\oplus I\) as a \(G\)-module and a finite
module over the diagonal.
Mathieu's good filtration theorem
\cite[Thm.~4.2.13, discussion before Cor.~4.2.15 and Exercise~4.2.E(2)]{BK}
applies to the trivial linearized bundle on this possibly reducible spectrum.
Apply Lemma~\ref{lem:hull}(2) to the projection onto \(I\).

For \(0\ne v\in(M_Z)^U_\lambda\), \(v^2\) lifts by squaring an
ordinary lift, hence as a highest vector by Lemma~\ref{lem:hull}(1).
Since \(2\lambda\in\Lambda\) implies \(\lambda\in\Lambda\), this
lift is a square in \(M_V^U\) by multiplicity one. Its root lifts
\(v\) by reducedness. Apply Lemma~\ref{lem:hull}(2).
On irreducible \(Z\) a product survives exactly when both factors
do. In the coordinates of Proposition~\ref{prop:cartan} a multiple
of any weight is a sum of allowed axis multiples, forcing
\(\Lambda(Z)=\Lambda_J\). Apply that proposition and
\(k[Z]^2\subseteq A_Z\subseteq k[Z]\).
\end{proof}

\begin{corollary}\label{cor:faces}
Inclusion of closed invariant subsets is equivalent to inclusion
of surviving sets. Irreducible ones are orbit closures, with
boundary of codimension at least two. Their reduced intersections
are orbit closures with the intersection face.
\end{corollary}
\begin{proof}
If \(\Lambda(Z_1)\subseteq\Lambda(Z_2)\), restriction from
\(Z_1\cup Z_2\) to \(Z_2\) is an isomorphism on invariants by
height, so coordinate squares force \(Z_1\subseteq Z_2\).
Thus there are finitely many orbit closures (hence orbits).
Strict face inclusion drops both \(r_J\) and \(N-N_J\), giving
codimension \(\ge2\). For \(I_i=\ker(M_V\to M_{Z_i})\), the sum
\(I_1+I_2\) is radical by Lemma~\ref{lem:canonical}. Its highest
vectors lift to \(I_1\oplus I_2\) since \(I_1\cap I_2\) has a
good filtration (union case). Thus precisely the common weights
survive on the intersection. For irreducible \(Z_i\) these form
a face, so the graded quotient is a domain.
\end{proof}

\subsection{The tangent correspondence}
Via the finite universal homeomorphisms to invariant spectra,
\eqref{eq:splitting} gives a homeomorphism
\(\psi:\II\to\NN\) of underlying spaces. It is \(G(k)\)-equivariant
on \(k\)-points, matching orbits, dimensions and reduced stabilizers.

\begin{proposition}\label{prop:tangent}
For every nonempty reduced closed invariant \(Z\subseteq\II\),
\(\psi(Z)\) is its reduced tangent cone \(Z_0\) at \(1\), with
the same surviving weights. The splitting induces
\(A_{Z_0}\isoto A_Z\). With \(\nfr_Z\) the ideal of \(1\) in \(k[Z]\)
and \(F\) the quotient filtration from \(\TT_G\),
\begin{equation}\label{eq:orbit-symbol}
      F^q A_Z=A_Z\cap\nfr_Z^q,\qquad
      \gr_F A_Z\isoto A_{Z_0}.
\end{equation}
Every nilpotent in \(\gr_{\nfr_Z}k[Z]\) has square zero.
For \(w^2=1\) and \(L=Z_G(T_+)\) (Section~\ref{sec:roots}),
\begin{equation}\label{eq:match}
                    \psi(n_w)\in (B\cap L)\cdot X_w .
\end{equation}
\end{proposition}
\begin{proof}
The splitting identifies restriction ideals and surviving sets.
Since \(\bG_m\) is connected and there are finitely many orbits
(Corollary~\ref{cor:faces}), each is dilation-stable. Thus the ideal of
\(\psi(Z)\) is homogeneous.
The splitting descends with associated graded \(A_{\psi(Z)}\)
by Proposition~\ref{prop:restriction}.

Contraction in \(U\) gives \(1\in Z\). We compare \(F\) to order
in \(k[Z]\), which can differ from order in \(A_Z\) itself.
Certainly \(F^q A_Z\subseteq\nfr_Z^q\). Each element of \(\nfr_Z^q\)
has square in \(F^{2q}A_Z\) (lift to \(a\in\m_1^q\) and take
\(a\sigma(a)\)). Squaring doubles \(F\)-order by reducedness of
\(\gr_F A_Z\), so the orders agree. Thus \(A_{\psi(Z)}\) embeds
in the tangent ring with all squares
in its image, so nilpotents square to zero. For homogeneous \(p\in Q\)
take \(a\) of symbol \(p\). The symbol of \(a\sigma(a)\) identifies
\(p^2\) in the tangent ring with \(p^2|_{\psi(Z)}\), giving
\(Z_0=\psi(Z)\).
Levi compatibility matches open \(B\cap L\)-orbits in \(L\),
proving \eqref{eq:match}.
\end{proof}

\subsection{Open representatives}
Put \(\Gamma_J=\Z\Lambda_J,\ T_J=\Ann_T\Gamma_J\) and let \(U_J\)
be generated by positive root groups on \(J\). Adding multiples
of \(\delta_J\) shows \(\Gamma_J\) is the saturated lattice
cut out from \(\Gamma\) by \(J\), so \(T_J\) is a subtorus.
For reduced Borel stabilizers on the group side compare
\cite[arXiv, Thms.~4.4 and~4.8, the latter 4.9 in print]{Cost16}.

\begin{proposition}\label{prop:representatives}
For a closure with face \(\Lambda_J\), \(w=w_0w_J\) fixes \(J\)
pointwise and \(P_w=\Gamma_J\), so \(T_+=T_J\).
The representative \(y=n_w\) or \(X_w\), respectively, has open
\(B\)-orbit with \(B\cap J_y=T_J U_J\) as schemes.
Moreover \(J_y\) is connected, \eqref{eq:orbit} holds, and
\(d_L=d\) on \(\Lambda_J\) for the moving Levi \(L=Z_G(T_J)\).
\end{proposition}
\begin{proof}
Take a maximal-length cell \(BwB\) meeting the group class.
Inversion gives \(w=w^{-1}\). For a simple \(\alpha\) with
\(w\alpha>0,\ w\alpha\ne\alpha\), conjugation by \(s_\alpha\)
would give a cell of length two greater by the Bruhat product rule.
Thus each nonfixed simple root maps to a negative root with support
meeting the complement of the fixed simple roots \(J'\).
By linearity every positive root outside their subsystem goes to
a negative root outside it. Hence \(ww_{J'}=w_0\), with \(J'\)
opposition-stable and \(P_w=\Gamma_{J'}\).

Up to \(B\)-conjugacy the point is \(n_w b\) with
\(b\in B\cap{}^wB=TU_{J'}\) by squaring. Its torus part \(t\) has
\(w(t)=t^{-1}\) and cancels via \(\sqrt t\). Since \(n_w\) centralizes
rank-one groups on \(J'\) (perpendicular root groups commute at two),
conjugating by a lift of \(w_{J'}\) moves the remainder to
\(u^-\in U_{J'}^-\). If \(u^-\in BvB\), then \(v\in W_{J'}\)
and \(n_wu^-\in BwvB\) with \(\ell(wv)=\ell(w)+\ell(v)\).
Maximality forces \(v=1\), so \(u^-=1\). The cell meets the class
in one \(B\)-orbit, open by Bruhat closure.

For \(\lambda\in\Lambda\), \(a_\lambda(n_w)\ne0\) exactly when
\(w\lambda=w_0\lambda\), equivalently \(\lambda\in\Lambda_{J'}\).
Thus \(J'=J\). We have \(B\cap C_{n_w}=T^w U_J\). Square roots of
orbit pullbacks embed \(M_Z\subseteq R_{n_w}\) by Lemma~\ref{lem:sections}.
Evaluation at \(1\) forces \(B\cap J_{n_w}\) to kill \(\Gamma_J\)
as schemes, while smooth \(T_J U_J\) centralizes \(n_w\).
This gives the stated Borel stabilizer, also for \(X_w\) by
\eqref{eq:match} since \(B\cap L\) normalizes \(T_J U_J\).
Lemma~\ref{lem:sections} gives connectedness, and \(M_Z\subseteq R_y\)
attains \eqref{eq:orbitbound} for \(T'=T_J\) by
Proposition~\ref{prop:restriction}, proving \eqref{eq:orbit}.
For \(\lambda\in\Lambda_J\), the restriction argument in the proof of
Theorems~\ref{thm:main} and~\ref{thm:weights} gives
\(d_L(\lambda)=d(\lambda)\) in the chosen chamber.
\end{proof}

\begin{theorem}[Orbit embeddings]
For every \(y\in\II\) or \(\NN\),\label{thm:embeddings}
Lemma~\ref{lem:canonical} holds also for \(G/J_y\).
In every normal equivariant embedding the orbit closures are
normal. If the embedding is projective it is globally \(F\)-regular.
\end{theorem}
\begin{proof}
By \eqref{eq:orbit}, \(O=G/J_y\) is open in
\(\Spec M_Z\subseteq\mathcal X\). For a \(B\)-stable prime divisor
of \(O\) lift a \(B\)-eigenvector in its closure ideal to a highest
function on \(\mathcal X\) by Lie--Kolchin and
Proposition~\ref{prop:restriction}. Its reduced zero set is compatibly
split, hence so is the divisor by restriction and passage to components
\cite[Prop.~1.2.1]{BK}.

By Sumihiro \cite[Thms.~1--2]{BrionAct}, work on invariant
quasi-projective opens and normalize their projective closures
\cite[proof of the corollary to Prop.~2.1]{TangeEmbedding}.
Thus take a normal projective embedding \(Y\subseteq\bP(E)\)
in a \(G\)-module. Extensions agree on \(O\), hence on overlaps.
Take a normal equivariant projective completion
\(\overline{\mathcal X}\) of \(\mathcal X\) and let \(\overline O\)
be the closure of \(O\) there. To resolve \(\overline O\dashrightarrow Y\)
by blowing up the ambient completion, intersect
\(\OO_{\overline O}\otimes E\) with the rational line from
\(O\to Y\subseteq\bP(E)\). Coordinates of local sections generate
a \(G\)-invariant ideal \(\mathcal J\) on \(\overline O\), trivial
on \(O\). Blow up its preimage on \(\overline{\mathcal X}\) and
normalize. This changes nothing near \(O\) or \(G/J_n\), since
the center misses both and the completion is normal. On the integral strict
transform of \(\overline O\) the transformed ideal is locally
principal and nonzero. Where one coordinate generates it, divide
the other coordinates of that section by it. The ratios agree on \(O\), so glue to
a birational morphism \(\pi\) to \(Y\), proper by projectivity.

Lemma~\ref{lem:canonical} compatibly splits the strict transform
and the reduced preimages of invariant closed subsets. Push forward
using \(\pi_*\OO=\OO_Y\) by normality. Compatibility for divisors
meeting \(O\) holds by density, and every boundary divisor is
invariant. Thus the embedding is spherical by
Proposition~\ref{prop:representatives} and \(B\)-canonically split
compatibly with every orbit closure. These are precisely the
hypotheses of Tange's normality criterion
\cite[corollary to Prop.~2.1]{TangeEmbedding}.

By global generation of the twisted boundary ideal and Lie--Kolchin
choose a nonzero \(B\)-eigensection of \(\OO_Y(m)\) (\(m\gg0\))
vanishing off the open \(B\)-orbit. Along each prime component
of its divisor the splitting section vanishes by compatibility
(a unit in the Cartier formula would send some multiple of a local
parameter to \(1\)). Iterating \(e\) times multiplies these orders
by \(2^e-1\), eventually dominating all multiplicities. Thus \(Y\)
is stably split along this ample divisor by normality. Its complement
is smooth affine, so apply Smith's criterion \cite[Thm.~3.10]{Smith},
\cite[Thm.~3.1]{BT}.
\end{proof}

\subsection{The orbit cover}
For the open label \(w=w_0w_J\) of \(Z\) take \(y=n_w\) or \(X_w\).
Then \(M_Z=R_y\) by \eqref{eq:orbit}. Write \(d_Z=\dim Z\) and
\(f_y=d_Z-\rk D_y\). By Lemma~\ref{lem:ranks},
\begin{equation}\label{eq:defect}
 f_y=r_J-a(w)=\log_2[\Gamma_J:(1-w)P],
\end{equation}
since \(p(w)=N-N_J\) and \(2\Gamma_J\subseteq(1-w)P\subseteq\Gamma_J=P_w\).
Write \(f\) for \(f_y\) when \(J=\varnothing\).

\begin{proposition}
The cover \(G/J_y\to G/C_y\) of the orbit\label{prop:degrees} has degree \(2^{f_y}\)
and locally every square upstairs descends. With \(B_y^L=B\cap L\cap C_y\),
\begin{align}
 B\cap C_y&=B_y^L U_J,\qquad B_y^L/T_J\isoto C_y/J_y ,
                                                \label{eq:all-borel}\\
 C_y/J_y&\simeq
        \Spec k[z_1,\ldots,z_{f_y}]/(z_1^2,\ldots,z_{f_y}^2)
                     \quad\text{as pointed schemes}.\label{eq:fiber}
\end{align}
The field degrees in \eqref{eq:orbit} are
\[
 [\Frac R_y:k(Z)]=[\Frac A_Z:k(Z)^2]=2^{f_y},\qquad
 [k(Z):\Frac A_Z]=2^{d_Z-f_y}.
\]
\end{proposition}
\begin{proof}
Over \(G\) the cover becomes a product with \(C_y/J_y\)
\cite[7.12, proof of 7.15 and 7.16--7.18]{Milne}, so is finite flat
and radicial. By \eqref{eq:orbit}, \(R_y^2\subseteq k[Z]\), so
\(\Spec R_y\to Z\) is radicial too. Over \(D_Z(a)\subseteq G/C_y\)
the preimage is affine with ring \((R_y)_a\) by localization on
\(G/J_y\). Hence squares descend.

The fiber has tangent dimension \(d_Z-\rk D_y=f_y\), since
\(G\to G/J_y\) is smooth. Its maximal ideal thus has \(f_y\)
generators. Each squares to zero by descent of squares, bounding
the length by \(2^{f_y}\). By
Proposition~\ref{prop:representatives} and disjoint root coordinates,
\(B_y^L\cap J_y=T_J\), so \(B_y^L/T_J\) embeds by a finite
monomorphism. By Lemma~\ref{lem:borel} in \(L\) it is
\[
     \mu_2^{f_y}\quad\text{for }n_w,\qquad
     \mu_2^{r_J-\rk C}\times\alpha_2^{r_J-\rk A}
                        \quad\text{for }X_w
\]
with ranks modulo two as in Lemma~\ref{lem:ranks}. This attains
the bound, proving \eqref{eq:fiber} and by fppf lifting
\eqref{eq:all-borel}. Square to get the field formulas
since \([k(Z):k(Z)^2]=2^{d_Z}\) by perfection.
Compare \cite[Thm.~5.2(5)]{Skryabin}.
\end{proof}

The open \(B/(T_J U_J)\subseteq G/J_y\) is the product of
\(T/T_J\) and an affine space, so \(\Frac R_y,\Frac A_Z\) are rational.
Since \(T_J U_J\) is smooth, \(B\to G/J_y\) has surjective differential
at \(1\). Thus the \(B\)- and \(G\)-orbit maps at \(y\) have the same
differential rank.

\begin{corollary}\label{cor:squares}
\(A_Z\) is the integral closure of \(k[Z]^2\) in \(\Frac A_Z\),
equaling \(k[Z]^2\) exactly when \(C_y\) is smooth and \(Z\) normal.
Also \(k[Z]\) is strongly \(F\)-regular exactly when \(F\)-pure.
\end{corollary}
\begin{proof}
Use finiteness and normality. Equality requires precisely normality
of \(k[Z]^2\) and equality of the fields, the latter equivalent
to \(C_y=J_y\) by Proposition~\ref{prop:degrees}.
For sufficiency compare \cite[Lemma~1.1]{Tange}. Strong
\(F\)-regularity implies \(F\)-purity, here equivalent to Frobenius
splitting by finiteness. A splitting makes \(k[Z]^2\) a module
summand of \(A_Z\), so apply \cite[Lemma~2.4(iii)]{Hashimoto}.
\end{proof}

\subsection{Central translations}
A central translation \(z\) preserving the class of \(y\in\II\)
satisfies \(z^2=(zy)^2=1\) over every test algebra. We compute the
scheme stabilizer in \(Z(G)[2]\)
\cite[Question~1.2, cf.\ Lemmas~4.1, 4.15 and the proof of Lemma~5.5]{Cotner}.
Cotner computes stabilizers in \(Z(G)^\circ\) for regular elements of
simply connected semisimple \(G\), and in \(Z(\SL_n)\) for all
unipotents of \(\SL_n\) \cite[Thm.~1.3 and Prop.~4.24]{Cotner}.

\begin{corollary}
Let \(\pi:G\to G'\) be a central isogeny\label{cor:translations} with kernel \(C\).
Let \(Z\) be a reduced orbit closure in \(\II\) or \(\NN\) with open
label \(w\). Put \(C_-=C\cap(1-w)T\).
Then the map to the reduced image, using \(\dd\pi\) on Lie algebras, factors
as a torsor under translations by
\begin{equation}\label{eq:translations}
       C_-\quad\text{on the group side},\qquad
       (\Lie C_-)_1\quad\text{on the Lie side},
\end{equation}
followed by a finite birational morphism. The subscript \(1\)
denotes the Frobenius kernel of the additive group. For \(C=Z(G)[2]\)
these are the full central translation stabilizers of the reduced
orbits. In all cases the map on normalizations is a torsor under
the same group. The birational step is an isomorphism exactly when
\begin{equation}\label{eq:central-tangent}
           T_o Z\cap\Lie C=\Lie C_-,\qquad o=1\text{ or }0.
\end{equation}
The image is normal exactly when \(Z\) is normal and
\eqref{eq:central-tangent} holds. For \(G\) semisimple simply
connected and \(Z=\II,\NN\), \(C_-=C[2]\) and the map is a torsor.
\end{corollary}
\begin{proof}
We find the translations on the open orbit, divide them out
and test at the vertex. Group lifts differ by \(C[2]\).
On the Lie side the equations determine squares of the missing
coordinates in a toral basis of \(\Lie C\). Thus projection is finite
and injective on geometric points, so open Borel orbits correspond.

The scheme fiber over the image of \(y=n_w,X_w\) lies in the open
Borel orbit. Thus fppf locally a lift is \(b\cdot y\) for \(b\in B\).
Then \(\pi(b)\) stabilizes the image of \(y\). With compatible pinnings
apply \eqref{eq:all-borel} downstairs. Discard a right \(U_J\)-factor,
which lifts and fixes \(y\), leaving \(b\in B\cap L\).
For \(n_w\) this leaves \(b\in T\), giving exactly \(C_-\)
since \(1-w\) maps \(T\) fppf onto \((1-w)T\). For \(X_w\), Lemma~\ref{lem:borel}
with toral error gives
\[
          \Ad(b)X_w-X_w=\sum_{\beta\in K}c_\beta h_\beta\in\Lie C,
                  \qquad c_\beta^2=0 .
\]
The span of the \(h_\beta\) lies in \(\tfr_-\) and contains
\(\Lie C_-=\Lie C\cap\tfr_-\). Indeed \(\Lie C_-\) is defined over
\(\F_2\) by character equations, so each binary vector there lifts to
\(v\in Y^-\) pairing evenly with every root. Thus
\(2v=(1-w)v=\sum_{\beta\in K}\pair{\beta}{v}\beta^\vee\).
Divide by two and reduce modulo two. A linear lift to the coefficients
\(c_\beta\) preserves square-zero coordinates over any test algebra,
so \(b=\prod_{\beta\in K}x_\beta(c_\beta)\) realizes the second fiber.

By centrality the translations preserve the orbit, hence \(Z\)
by schematic density. Conversely a central translation stabilizing
the orbit satisfies the square equation (with
\(\mathfrak z(\g)=\Lie Z(G)\) since \(\alpha\in2P\) forces
\(h_\alpha\ne0\) by \(\pair{\alpha}{\alpha^\vee}=2\)).
Write \(H\) for the group in \eqref{eq:translations}.
Dividing by \(C_-\) (or squaring coordinates along \(\Lie C_-\)),
\(Z\) descends along the ambient torsor to \(Z_q=Z/H\).
The map \(Z_q\to Z'\) to the reduced image is finite since \(k[Z_q]\)
is a submodule of the finite \(k[Z']\)-module \(k[Z]\).
Flatness of the torsor and the fiber calculation give length one
over the image of \(y\). Nakayama and equivariance give an isomorphism
on the open orbit, hence birationality.

At \(o\) the full fiber lies in \(C[2]\) or \((\Lie C)_1\) by
the square equations. It equals the translation subgroup precisely
under \eqref{eq:central-tangent} by the tangent length bound of
Proposition~\ref{prop:degrees}. Then the remaining fiber has length
one, so Nakayama gives an isomorphism at \(o\), hence everywhere by
conjugation and contraction. Normality downstairs forces this
isomorphism. Along the torsor normality descends by faithful flatness
and ascends by flatness for \(S_2\) and the open orbit for \(R_1\)
(Corollary~\ref{cor:faces}). Pull back \(Z\to Z_q\) along
\(Z_q^\nu\to Z_q\), where \(Z_q^\nu=(Z')^\nu\) by finite birationality.
The total space is normal by the same argument and finite birational
over \(Z\), hence is \(Z^\nu\).

On the simply connected cover the annihilator of \((1-w_0)T\)
is generated by differences of opposite fundamental weights,
negatives of each other on the center. Hence \(C[2]\subseteq(1-w_0)T\).
Since \(w_0\) inverts this torus, \(C_-=C[2]\) and \(\Lie C_-=\Lie C\),
giving \eqref{eq:central-tangent} and a torsor.
\end{proof}
\section{Matching the orbits}\label{sec:matching}

Which involutions \(w\) label open \(B\)-orbits? Second-order jets detect
what the differential misses. We then restrict the charts to closures.

\subsection{The local products}
Recall \(L,M,M',N'\) from Section~\ref{sec:roots}. The involution
\(w\) negates the roots of \(L\) and fixes those of \(M,M'\).
For an open label \(w=w_0w_J\), we have
\(T_+=((T^w)_{\red})^\circ=T_J\) by Proposition~\ref{prop:representatives}.

\begin{corollary}
For \(w^2=1\) the following are \'etale local models\label{cor:models}
at the indicated points. Use a neighborhood of the marked point
in the product of each entry with \((\mathbb A^{p(w)+r(w)},0)\).
\begin{equation}\label{eq:models}
\begin{array}{c|cc}
  &\text{variety}&\text{invariant spectrum}\\ \hline
 n_w & (\II_{M'},1)&(\Spec\TT_M,1)\\
 X_w & (\NN_{M'},0)&(\Spec H_M,0)
\end{array}
\end{equation}
The varieties have equal tangent dimensions and common reduced
tangent cone \(\mathbb A^{p(w)+r(w)}\times\NN_{M'}\). For \(\NN\)
the tangent cone is already reduced.
\end{corollary}
\begin{proof}
In \(N'=MT_-\), \(C=M\cap T_-=C[2]\) since \(n_w\) centralizes
\(M\) and inverts \(T_-\). The differential of \(M\to M'\) has
kernel \(\tfr_+\cap\tfr_-=\mathfrak d\) and image \(\mathfrak e_w\)
containing all root spaces and coroot directions. The quotient
is toral, a torus Lie algebra modulo a subspace defined over
\(\F_2\). Thus every square-zero point lies in the image, giving
\(\NN(\mathfrak e_w)=\NN_{M'}\) by reduction.
Proposition~\ref{prop:local} and Lemma~\ref{lem:long} give the Lie row,
with \(p(w)+a(w)\) directions from \eqref{eq:localgraded} and
\(r(w)-a(w)\) from \eqref{eq:long}.

Let \(u,v\) independently run through the same ordered product
of one root group per exchanged pair. For \(m\in N'\) the map
\((u,m,v)\mapsto u m n_w v^{-1}\) is \'etale at \(1\). The outer
factors give complementary root lines modulo \(\Lie N'\).
Inversion swaps \(u,v\) and sends \(bt\) to \(b^{-1}t\) on \(N'\)
(\(b\in M,\ t\in T_-\)). On points the fixed triples are given by
\(u=v,\ \bar m^2=1\) in \(M'\) since \(C(k)=1\).
Over the big cell \(N'\to M'\) is a product with \(T_-\) by splitting
the torus projection and lifting root groups. This gives the reduced
fixed locus locally, with \(T_-\) open in \(\mathbb A^{r(w)}\).
Apply Section~\ref{sec:local} and, for tangent cones,
Proposition~\ref{prop:tangent} in \(M'\). Transport the Lie spectrum
chart by \eqref{eq:splitting} for \(G,M\), conjugating \(X_w\) to
\(\psi(n_w)\) by \eqref{eq:match}. Only the map to \(\II\) may
require shrinking, as in \(\PGL_2\) (Example~\ref{ex:sl2}).

For tangent dimensions it suffices to show
\begin{equation}\label{eq:span}
       T_1\II=T_0\NN=\langle E_\alpha,h_\alpha:\alpha\in\Phi\rangle .
\end{equation}
Both contain this span by root groups and conjugation.
Pass to \(G_{\rm der}\) since both loci project trivially to the
quotient torus. The span is the differential image from the simply
connected cover, an ideal with toral quotient, hence contains \(\NN\).
For \(\II\), lift \(1+\epsilon v\) by Corollary~\ref{cor:translations}
after \(\epsilon\mapsto t^2\) in \(k[t]/t^4\) (a \(C[2]\)-torsor over
dual numbers adjoins square roots of units). In matrices the lift
starts \(1+t v_1+t^2 v_2\bmod t^3\). Then \(v_1\) is in the toral
kernel with \(v_1^{[2]}=0\) by the involution equation. Thus \(v_1=0\)
and \(v_2\) is tangent upstairs, mapping to \(v\).
\end{proof}

\subsection{A dimension formula}
For \(w^2=1\) put
\[
 \Omega(w)=\{\xi\in\Phi:\xi=\gamma+w\gamma,\
       [E_\gamma,E_{w\gamma}]\ne0\text{ for some }\gamma\in\Phi\},
\]
counting both \(\pm\xi\). In \(G_2\) the orbit differential has rank
\(6\) for both a long reflection and \(w_0\). Second-order jets
separate their dimensions.

Matching adjoint blocks give equal differential ranks for the
exceptional pairs and modules in \cite[\S4.3, p.~82]{UGA}.
For matrix \(\mathrm{Sp},\mathrm{SO}\) with matching natural blocks
of size at most two see \cite[\S1.4 and Thm.~4.4]{Hesselink}.
Compare Korhonen on adjoint blocks in types \(A,C\)
\cite[Cor.~1.6(i)]{KorhonenA},
\cite[Thms.~1.3--1.4 and Cors.~1.6--1.7]{Korhonen}.

\begin{proposition}\label{prop:pairs}
The orbits of \(n_w\) and \(X_w\) have the same dimension
\begin{equation}\label{eq:dimensions}
        \dim G\cdot n_w=\dim G\cdot X_w=p(w)+r(w)+|\Omega(w)|.
\end{equation}
Their orbit maps have common differential rank \(p(w)+a(w)\).
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:ranks} and \eqref{eq:match} it suffices to compute
\(f_y=\dim(\Lie C_y/\Lie J_y)\) at \(y=n_w\). Even for a nonopen label,
conjugacy to the open representative (Proposition~\ref{prop:representatives})
gives \eqref{eq:fiber}. Thus \(v\in\Lie C_y\) lies
in \(\Lie J_y\) exactly when it lifts to \(C_y\) modulo \(s^3\).
Indeed \(J_y\) is smooth. Conversely the coordinates of a lift in
\(C_y/J_y\) have square zero, hence are multiples of \(s^2\).

Lift \(v\) arbitrarily to \(g\in G(k[s]/s^3)\) at \(1\). Write
\[
       gyg^{-1}y^{-1}=1+s^2 e,\qquad o(v)=e\bmod\im D_y .
\]
Changing the lift by \(1+s^2u\) changes \(e\) by \(D_yu\).
Thus \(o\) is well defined and vanishes precisely on \(\Lie J_y\).
Multiplication adds errors since the lifts reduce to \(1\).
Rescaling \(s\) gives \(o(cv)=c^2o(v)\), so \(\dim\im o=f_y\)
by perfection. Equivariance sends \(T_+\)-weight \(\chi\) to
\(2\chi\). Test weight zero in \(L\) since \(\g^{T_+}=\Lie L\) and
torus invariants are exact. As \(w=w_0(L)\), it contributes
\(r(w)-a(w)\) by \eqref{eq:defect} there.

Other weights of \(\Lie C_y\) are spanned by fixed root vectors
(which lift) and \(v=D_y E_\gamma=E_\gamma+E_{w\gamma}\) for exchanged
roots outside \(L\). On \(\im D_y\) the lifting obstruction is
\begin{equation}\label{eq:obstruction}
                v\longmapsto v^{[2]}\bmod\im D_y :
\end{equation}
for \(v=D_yu\), lift \(u\) to \(h\) and \(v\) to \(g=hyh^{-1}y^{-1}\).
Since \(ygy^{-1}=g^{-1}\), we have \(gyg^{-1}y^{-1}=g^2=1+s^2v^{[2]}\).
The indicated pairs square to the brackets defining \(\Omega(w)\).
The distinct fixed root lines are independent modulo \(\im D_y\),
which contains only toral directions and sums on exchanged pairs.
Thus \(f_y=r(w)-a(w)+|\Omega(w)|\).
\end{proof}

\begin{corollary}\label{cor:pairs}
For opposition-stable \(J\), put \(w=w_0w_J\). The face \(\Lambda_J\)
occurs on either side exactly when
\begin{equation}\label{eq:pairs}
            w\text{ fixes }J\text{ pointwise},\qquad
                         \Omega(w)=\varnothing .
\end{equation}
It then occurs on both sides. More generally, under the first condition
alone the face of \(n_w\) and \(X_w\) is \(\Lambda_{J\setminus\Omega(w)}\).
\end{corollary}
\begin{proof}
Proposition~\ref{prop:representatives} requires the first condition.
It gives \(w^2=1,\ P_w=\Gamma_J\), fixed roots \(\Phi_J\) and
\(p(w)=N-N_J\). Thus occurrence forces \(\Omega(w)=\varnothing\)
by \eqref{eq:dimensions}.

Every \(\lambda\in\Lambda_J\) survives at \(n_w\) since
\(w\lambda=w_0\lambda\) gives \(a_\lambda(n_w)\ne0\). For positive
\(\xi\in\Omega(w)\), write \(-\xi=\gamma+w\gamma\) with nonzero
bracket. We may assume the pair spans a closed \(A_2\).
Indeed the roots have equal length and a perpendicular sum gives
zero bracket. In \(G_2\) two short roots at \(120^\circ\) also
give zero since their difference is a root. At \(60^\circ\)
replace \(\gamma\) by \(2\gamma-w\gamma\), giving a long pair
with the same sum. Then \(\xi,\xi^\vee\) are sums of exchanged
pairs, so their Cartan integers with any fixed root are even and must
vanish outside \(\pm\xi\). Hence \(\xi\) is an isolated node of \(J\).
It is opposition-fixed since \(w_J\xi=-\xi\) and \(w\xi=\xi\).
Conjugating \(n_w\) by \(x_\gamma(1)x_{w\gamma}(1)\) gives
\(x_{-\xi}(1)n_w\in Bs_\xi wB\). As \(s_\xi w=w_0w_{J\setminus\{\xi\}}\),
the face contains each \(\Lambda_{J\setminus\{\xi\}}\), hence
\(\Lambda_{J\setminus\Omega(w)}\). Each deletion raises \(D(J)\)
by two, giving equality by \eqref{eq:dimensions}. Apply
Proposition~\ref{prop:tangent}.
\end{proof}

The chamber choice in \eqref{eq:longcount} covers every involution.
In \(C_3\) take \(J=\{\alpha_2\}\), so \(K=\{2e_1,e_2+e_3\}\).
Then \(\gamma=e_1+e_2\) and \(w\gamma=-e_1-e_3\) give \(\xi=\alpha_2\).
The face is missing. Both orbits are dense of dimension \(8+2+2=12\).

The open labels \(w\) dominate their Weyl conjugates in Bruhat
order. Indeed conjugate \(n_w\) by lifts in the normalizer and use
density of the \(B\)-orbit. For the description by unique maxima see
\cite[Cor.~2.11 and \S 3]{CLT},
\cite[proof of Prop.~2.12, Rem.~2.14 and Thm.~2.15]{CC}.
In \(G_2\) the short reflection fixing the long node is uniquely
longest in its class (labeling a semisimple class in
\cite[Table~12]{Cost16}) but fails \eqref{eq:pairs}.
It exchanges \(\theta=3\alpha+2\beta\) and \(-3\alpha-\beta\),
with sum \(\beta\) and nonzero bracket. For the long reflection
in \(\theta\) the pair \(2\alpha+\beta,-\alpha-\beta\) sums to
\(\alpha\) but has bracket coefficient two.

Here are the nonidentity cases up to Weyl conjugacy, choosing reflections
that fix simple roots.
\[
\begin{array}{@{}llccccccc@{}}
\toprule
G&w&p(w)&r(w)&a(w)&|\Omega(w)|&\dim&\rk D_y&\text{face generators}\\
\midrule
\mathrm{Sp}_4&\text{long}&3&1&0&0&4&3&\omega_1\\
 &\text{short}&3&1&1&0&4&4&\omega_2\\
 &w_0&4&2&0&0&6&4&\omega_1,\omega_2\\
\midrule
G_2&\text{long}&5&1&1&0&6&6&\omega_2\\
 &\text{short}&5&1&1&2&8&6&\omega_1,\omega_2\\
 &w_0&6&2&0&0&8&6&\omega_1,\omega_2\\
\bottomrule
\end{array}
\]
Thus the two four-dimensional orbits in \(\mathrm{Sp}_4\) have
different differential ranks. In \(G_2\) the short reflection and
\(w_0\) give the same dense orbit.

For square-zero matrices, cancelling common free \(k[t]/(t^2)\)-summands
preserves singularity type and degeneration intervals
\cite[\S3, Thm.~2(b)]{Bongartz}. Codimensions agree since replacing
size and rank \((m,s)\) by \((m-2r,s-r)\) lowers orbit dimension
\(2s(m-s)\) by \(2r(m-r)\) throughout the interval.

\begin{corollary}[Local models for inclusions]\label{cor:interval}
Let \(I\subseteq J\) label orbit closures, with \(I\) labeling
the larger one. At the open representative for \(w=w_0w_J\)
the models \eqref{eq:models} restrict near the marked points to the
larger closure and its invariant spectrum. Use the closure for
\(u=w_Jw_I\) in \(M'\) in the first column and the invariant spectrum
of the closure for \(u\) in \(M\) in the second, keeping the affine factor.
\end{corollary}
\begin{proof}
Put \(w'=wu=w_0w_I\). On \(\Phi_J\) we have \(w_J=w_0\) and \(u=w'\).
Thus \(I\) is opposition-stable there and \(u\) fixes it pointwise.
Root strings in this subsystem are unchanged, so any obstruction
for \(u\) lies in \(\Omega(w')=\varnothing\). Hence \(u\) is an open
label by \eqref{eq:pairs}.

For either larger closure \(Z=\overline{G\cdot y}\) the normalization
ring lies in the normal ring \(R_y\), with \(R_y^2\subseteq k[Z]\)
by \eqref{eq:orbit}. Thus normalization is a universal homeomorphism.
Hence \(Z\) is geometrically unibranch with integral \'etale germs.
The moving spaces of \(w,u\) are orthogonal and
\(p(w')-p(w)=N_J-N_I\) counts exchanged pairs of \(u\) in \(\Phi_J\).
By \eqref{eq:dimensions} the product has full dimension, so
inclusion suffices near the mark.

It suffices to reach \(L'=Z_G((1+w')T)\) or \(\Lie L'\) up to
conjugacy. Indeed \(\II_{L'},\NN_{L'}\) lie in the desired closures
by density at \(n_{w'},X_{w'}\). Every root negated by \(w\) or \(u\)
is negated by \(w'\).
Write \(m=bt\in MT_-\) on points, with bars for images in \(M'\).
For \(s\in T_-\) with \(s^2=t\), \(s^{-1}(btn_w)s=bn_w\).
If \(\bar m\in M'\cdot\bar n_u\), then \(b\in M\cdot n_u\) by
Corollary~\ref{cor:translations}. As \(M\) centralizes \(n_w\),
we reach \(n_un_w\in L'\).

On the zero scheme \eqref{eq:gauge} reduces to conjugation of the
slice in Lemma~\ref{lem:long}. Clearing denominators preserves
inclusion since the Lie closure is a cone. For a middle root \(\xi\),
\(u\xi\) has the same partner \(\beta\) since \(u\in W_J\) fixes
\(K\) pointwise. Thus \(u\xi=\pm\xi\), for otherwise
\(u\xi\perp\xi\) by Lemma~\ref{lem:long}, and the long roots
\(\xi+\beta,u\xi-\beta\) exchanged by \(w'\) have negative inner
product, contradicting \(\Omega(w')=\varnothing\) by \eqref{eq:string}.

On the open Borel orbit for \(u\) in \(M'\) write the input as
\(\Ad(gb_-b_+)X_u\bmod\mathfrak d\), lifting the factors to \(M\)
on points. Here \(g\) collects the torus and singleton groups,
and \(b_\pm\) the positive middle root groups
with \(u\xi=\pm\xi\). Perpendicular root groups commute (after
\eqref{eq:string}), so \(b_+\) fixes \(X_u\). As \(b_-\in L'\),
\(y_1=\Ad(b_-)X_u\in\Lie M\cap\Lie L'\).

By Lemma~\ref{lem:long}, \(g\) preserves \(\mathfrak h\), fixes
\(E_{\pm\beta}\) and commutes with the shifts. Conjugating by
\(g^{-1}\) restores the \(\mathfrak h\)-part of \(y_1\) modulo
\(\mathfrak d\subseteq\Lie L'\). For all \(t_\beta\) the other roots
are \(\pm\beta\) or shifts of roots of \(y_1\) by \(\pm\beta\),
all negated by \(w'\). This gives inclusion on a dense set.

In the Lie row evaluation squares the \(p(w)+a(w)\) coordinates
of \eqref{eq:localgraded} and leaves the \(r(w)-a(w)\) others
unchanged since \(\kzero\) has zero differential.
Transversely \(\NN_M\to\NN_{M'}=\NN(\mathfrak e_w)\to\Spec H_M\)
is evaluation for \(M\) by Lemma~\ref{lem:long}. The first map
preserves representatives and is bijective on points since a lift
has square in \(\mathfrak d\), where squaring is bijective.
Thus Lemma~\ref{lem:evaluation} gives the same products topologically,
hence as schemes by reducedness of \'etale pullbacks. Transport by
the splitting on paired closures gives the group spectrum chart.
Where the maps are defined on full products, density gives the
same inclusion there.
\end{proof}

\subsection{Smooth loci}
Recall that \(w\) fixes \(\Psi\) and has negative eigenlattices \(Y^-,P_w\).

\begin{corollary}
At \(n_w,X_w\) and their images\label{cor:smooth} the criteria for smoothness are
\begin{equation}\label{eq:smooth}
 \begin{array}{ll}
       \II,\NN & \alpha^\vee\in 2Y+Y^- \quad(\alpha\in\Psi),\\
       \Spec\TT_G,\Spec H_G & \alpha\in 2P+P_w \quad(\alpha\in\Psi).
 \end{array}
\end{equation}
\end{corollary}
\begin{proof}
By \eqref{eq:models} it suffices to work at \(1,0\) for a general
group, since \(Y/Y^-\) is the cocharacter lattice for \(M'\) and
\(P/P_w\) the character lattice for \(M\).

Smoothness of either variety makes the reduced tangent cone \(\NN\)
linear. It contains \(E_\alpha+E_{-\alpha}\), so \(h_\alpha=0\) for
every \(\alpha\). Smoothness of either invariant spectrum at the vertex
makes \(H_G\) polynomial on \(D\) homogeneous generators by lifting
a cotangent basis and comparing dimensions. Their degrees sum to \(D\)
by Theorem~\ref{thm:weights}, so all equal one. If \(\alpha\notin2P\),
every linear cycle vanishes on \(kE_\alpha=[\tfr,E_\alpha]\) by
polarization, yet coordinate squares separate points there.

Conversely, if all roots or all coroots can be halved, the simple
nodes are isolated (adjacent nodes have an odd Cartan integer), so the
resulting dual pairs split off factors \(\SL_2\) or \(\PGL_2\),
leaving a torus. Apply Example~\ref{ex:sl2} and take products.
\end{proof}

\subsection{Tangent cones and multiplicities}
For paired orbit closures \(Z\subseteq\II,\ Z_0\subseteq\NN\) compare
the extended Rees rings at \(1\),
\[
  \mathscr C=\sum_{q\in\Z}\nfr_Z^q\,t^{-q},\qquad
  \RR_Z=\sum_{q\in\Z} F^q A_Z\,t^{-q}\simeq A_{Z_0}[t].
\]
Take full rings for \(q\le0\). Use \eqref{eq:constant} and
Proposition~\ref{prop:tangent} for the isomorphism.

\begin{corollary}\label{cor:normalcone}
The tangent cone to \(Z\) at \(1\) is reduced over the normal locus
of \(Z_0\), in particular generically. If \(Z_0\) is normal,
or normal and Gorenstein, so is \(Z\).
\end{corollary}
\begin{proof}
Since \(\mathscr C^2\subseteq\RR_Z\), \(\mathscr C\) is finite
and torsion-free over \(\RR_Z\), hence free over the discrete valuation
ring \((\RR_Z)_{(t)}\) after localization. Thus \(\mathscr C/(t)\)
over \(A_{Z_0}\) has the same generic rank as \(k[Z]\) over \(A_Z\).
By Proposition~\ref{prop:degrees} and equality of orbit differential
ranks, its reduction \(k[Z_0]\) has this rank, proving generic reducedness.

Normalize \(\mathscr C\). Nothing changes at the generic point of
\(t=0\), where \(t\) is a uniformizer. The new special fiber has
no embedded primes by \(S_2\), and each component dominates \(Z_0\)
by finiteness and dimension. Thus it is integral and finite birational
over \(Z_0\). Over the normal locus it equals \(Z_0\), so Nakayama
applied to \(\widetilde{\mathscr C}/\mathscr C\) makes normalization
an isomorphism there (cf.\ Hironaka's lemma).

For normal \(Z_0\) the total space is thus normal along \(t=0\),
and Gorenstein there if \(Z_0\) is, since \(t\) is regular \cite[Tag~0BJJ]{Stacks}. The normal locus is open
by finite normalization, the Gorenstein locus by existence of a
dualizing complex \cite[Tags~035S and~0BFQ]{Stacks}. Thus these
properties persist along the constant section through \(1\) for
some \(t\ne0\), where the family is a product. They hold at \(1\)
in \(Z\), hence everywhere since every orbit closure contains \(1\).
\end{proof}

\begin{corollary}
Corresponding \(k\)-points of paired closures have equal tangent dimensions
and Hilbert--Samuel multiplicities.\label{cor:tangents}
At \(1,0\) both tangent spaces equal the linear span in \(\g\) of
the closure in \(\NN\).
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:interval} work at \(1,0\). Formal variables
add their number to tangent dimension and preserve multiplicity.
Multiplicities agree by Corollary~\ref{cor:normalcone} since the
tangent cones have the same top-dimensional cycle. It remains to
exclude tangent directions invisible on the reduction.

Pass to \(G_{\rm der}\). On its simply connected cover the closures
are products. The Lie closure spans \(W=\bigoplus W_i\) by simple
factors. A long root vector generates its entire factor by Weyl
conjugation, a string to a short neighbor and opposite brackets.

For covering kernel \(C\), factor through \(\pi:G_{\rm der}^{\scov}\to G_{\rm der}^{\scov}/C_0\)
with \(C_0\subseteq C[2]\) defined over \(\F_2\) by
\(\Lie C_0=W\cap\Lie C\). Indeed \(T\) separates the cascade
summands, and conjugating root lines gives toral terms only from
opposite roots, so \(W\cap\tfr\) is spanned by coroot vectors.
By \eqref{eq:span}, a tangent vector of the group closure after
\(\pi\) belongs to \(\dd\pi(\Lie G_{\rm der}^{\scov})\).
Lift it to \((v_i)_i\). Projecting to the \(i\)-th factor
modulo the image \(C_{0,i}\) of \(C_0\) takes \(v_i\) into the
tangent space of the projected group closure. We claim \(v_i\in W_i\).
Indeed
\(\Lie C_{0,i}=\operatorname{pr}_i(\Lie C_0)\subseteq W_i\),
since the projection between products of \(\mu_2\)'s and its
differential have the same binary matrix. Thus it suffices to
bound the projected tangent space by the image of \(W_i\).
Only \(0\ne W_i\ne\g_i\) needs checking. By the long root
observation, all cascade roots of this factor in \(X_w\) are short.

In \(G_2\) a short root generates long ones by \eqref{eq:string}.
In type \(C\), \(x\mapsto1+x\) pairs the closures by
Proposition~\ref{prop:tangent} since the tangent cone of the translate
is the original cone. If \(C_{0,i}\ne1\), then \(1\in W_i\), so the
projective image lies in \(\bP W_i\) with \(T_{[1]}\bP W_i=W_i/k1\).

In \(B_n,F_4\) two orthogonal short roots sum to a long root.
This is impossible for two cascade roots in the Levi, since
their sum would contradict maximality of the earlier one in
the recursion. Thus there is just one. The highest short root
vector is \(U\)-fixed by \eqref{eq:string} and root lengths, so
\(W_i\) is a quotient of its Weyl module. The \(2n\) or \(24\)
short root lines and the one or two simple short coroots already
give the Weyl dimension \(2n+1\) or \(26\), forcing isomorphism.
Thus its dual gives all degree-one sections on the flag variety
via the highest line, and section multiplication \cite[Thm.~3.1.2(c)]{BK}
gives the full section ring of the cone. It is normal as the ring
of functions on the total space of the dual line bundle.
If \(C_{0,i}\ne1\) we are in \(B_n\) since \(F_4\) has trivial
center. Then the projected cone fills its linear span,
since its dimension is \(2n\) by \eqref{eq:dimensions} and projection
kills \(\Lie C_{0,i}\subset W_i\). In either case
Corollary~\ref{cor:normalcone} makes the group tangent cone
reduced, giving the desired bound.

After \(\pi\) both tangent spaces equal the span \(\dd\pi(W)\)
of the reduced cone. For the remaining isogeny with kernel \(C'=C/C_0\),
translations give \(\Lie C'_-\subseteq\dd\pi(W)\cap\Lie C'=0\) since
a lift in \(W\) lies in \(W\cap\Lie C=\Lie C_0\). Thus \(C'_-=1\),
being diagonalizable and killed by two. Apply Corollary~\ref{cor:translations}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orbit}]
For splitting, restriction and orbit rings use Lemma~\ref{lem:canonical}
and Propositions~\ref{prop:restriction} and~\ref{prop:representatives}.
Order follows from \(\psi\) and Proposition~\ref{prop:tangent}, ranks
from Proposition~\ref{prop:pairs}. At \(g\cdot n_w\) for an open
label write \(\psi(n_w)=b\cdot X_w\) by \eqref{eq:match}.
Translate the charts in Corollary~\ref{cor:interval} by \(g\) and
\(gb\), respectively. At the marked \(k\)-points \'etale maps
identify completions with those of the models. Affine factors adjoin
polynomial variables to tangent rings. Use Proposition~\ref{prop:tangent}
in \(M'\) for reduced cones and Corollary~\ref{cor:tangents} for
dimensions and multiplicities.
\end{proof}

\emph{Keeping both filtrations.}
Untwisting gives \(\RR_Z^{(-1)}\simeq M_{Z_0}[t]\).
\begin{proposition}\label{prop:double}
The height Rees ring
\[
  \mathscr B_Z=\bigoplus_{m\ge0} W_m\RR_Z^{(-1)}z^m
   \simeq\left(\bigoplus_{m\ge0} W_m M_{Z_0}\,z^m\right)[t]
\]
is free over \(k[z,t]\), specializing at \(z=0\) to
\(\bigoplus_{\lambda\in\Lambda(Z)}\nabla(\lambda)t^{-d(\lambda)}k[t]\)
with section multiplication. Both \(\RR_Z,\mathscr B_Z\) and all
their fibers have the ring properties of Theorem~\ref{thm:relative}.
\end{proposition}
\begin{proof}
Choose a homogeneous basis of \(M_{Z_0}\) adapted to height.
For each element \(b\) of degree \(q\) first occurring at height
\(m\), take \(\varphi^{(-1)}(b)t^{-q}z^m\). These form a free
basis by \eqref{eq:constant}, with \(t^{-q}\) recording the shift.
For the ring properties apply Proposition~\ref{prop:restriction}
and the proof of Proposition~\ref{prop:cartan}. Indeed both the
height Rees ring \(E\) and \(C=E/(z)\) there have free canonical
module and are \(F\)-rational by the same highest weight argument.
Use residue-field descent as in Corollary~\ref{cor:field}.
\end{proof}

Thus in each height quotient of \(M_Z\), \(F^q\) retains precisely
the summands with \(d(\lambda)\ge q\). In \(\SL_4\) the weight
\(a\omega_1+b\omega_2+a\omega_3\) has \(h=6a+4b,\ d=2a+2b\).
At height twelve \(F^5\) retains \((0,3,0)\) of degree six and
kills \((2,0,2)\) of degree four.

\section{Ordinary functions and integration}\label{sec:ordinary}

The splitting determines points. Regularity requires ordinary functions.

\subsection{The normalization}
For the open label \(w=w_0w_J\) of \(Z\) take \(y=n_w\) or \(X_w\).
Normalization preserves the smooth orbit and boundary codimension
\(\ge2\) (Corollary~\ref{cor:faces}). Thus \(k[Z]\) has normalization
\(S_y=k[G/C_y]\), between \(R_y^2=A_Z\) and \(R_y=k[G/J_y]\).
Write \(B_y^L/T_J=\mu_2^{b_y}\times\alpha_2^{a_y}\), \(a_y+b_y=f_y\),
as in \eqref{eq:all-borel}. On both sides \(a(w)=\rk_{\F_2}(CA)\).
The additive count \(a_y\) is zero for \(n_w\) and \(r_J-\rk_{\F_2}A\)
for \(X_w\). Positive \(a_y\) obstructs a good filtration. On the dense
Lie orbits of \(\mathrm{Sp}_4,G_2\), \(f_y=2\) but \(a_y=0,1\)
respectively since the cascade coroot ranks modulo two are \(2,1\).

\emph{Character test.}
Characters of \(J_y\) are determined on \(T_J\). By connectedness,
test on a maximal torus containing \(T_J\), necessarily in \(L\).
By \eqref{eq:match} it suffices to treat \(J_{n_w}\cap L\).
A dense subgroup is generated by \(T_J\) and the rank-one
unipotents \(\left(\begin{smallmatrix}1+t&t\\t&1+t\end{smallmatrix}\right)\)
for positive roots of \(L\). Indeed \(n_w\) interchanges opposite
root groups and centralizes these elements. Their positive root
entries give independent tangents modulo \(\Lie T_J\). In \(L\)
the reduced centralizer is connected by Lemma~\ref{lem:sections},
of dimension \(|\Phi^+(L)|+\dim T_J\) by Lemma~\ref{lem:borel}
and Proposition~\ref{prop:tate}.

\begin{proposition}\label{prop:dual}
The ring \(S_y\) has a good filtration exactly when \(a_y=0\).
Then \(S_y\) is a \(G\)-equivariant \(S_y\)-module summand of \(R_y\),
strongly \(F\)-regular, with highest weights \(P^+\cap(1-w)P\) each once.
If \(a_y>0\), no \(G\)-stable ring between \(k[Z]\) and \(S_y\)
has a good filtration.
On the Lie side in all cases, with ordinary polynomial grading,
\begin{equation}\label{eq:canonical-orbit}
           \omega_{S_y}\simeq S_y\bigl(-d(\delta_J)/2-a_y\bigr).
\end{equation}
Thus \(S_y\) is Gorenstein whenever Cohen--Macaulay.
\end{proposition}
\begin{proof}
\emph{Duality on the orbit cover.}
For \(p:G/J_y\to G/C_y\) put \(\mathcal A=p_*\OO_{G/J_y}\).
Its \(\OO_{G/C_y}\)-dual is invertible over \(\mathcal A\) by the perfect
pairing of complementary monomials in \eqref{eq:fiber} over \(G\).
The resulting line on \(G/J_y\) has trivial \(J_y\)-character by
the test above since \(T_J\) acts trivially on \(C_y/J_y\simeq B_y^L/T_J\).
Choose an invariant generator \(\tau\).

On the fiber, \(\mu_2^{b_y}\)-invariance selects the trivial character.
For \(m\) missing an additive coordinate \(z_i\), translating
\(z_i m\) by \(z_i\mapsto z_i+\epsilon\), \(\epsilon^2=0\),
forces \(\tau(m)=0\). Thus up to scalar \(\tau\) extracts the top
additive monomial's coefficient in the trivial component.
For \(a_y=0\) set \(\tau(1)=1\). This retracts sections, descending
good filtration by \eqref{eq:hull} and strong \(F\)-regularity by
\cite[Lemma~2.4(iii)]{Hashimoto}.

\emph{Field degree and lattice index.}
For \(\lambda\in\Lambda_J\) the normalized highest function in \(R_y\)
restricts to \(b\mapsto\lambda(b)^{-1}\) on \(B\). By \eqref{eq:all-borel}
it descends on the open \(B\)-orbit exactly when \(\lambda\) kills
\(B_y^L\). It then lies in \(S_y\) since its square lies in \(k[Z]\).
By Lemma~\ref{lem:borel} the allowed lattice is \((1-w)P\) for \(n_w\)
and \(\Z K\supseteq(1-w)P\) for \(X_w\). Its index in \(\Gamma_J\)
is \(2^{b_y}\), so for \(a_y=0\) it equals \((1-w)P\) by \eqref{eq:defect}.

Suppose a \(G\)-stable ring \(k[Z]\subseteq R\subseteq S_y\) has a
good filtration. For some fixed \(c\) and all large \(m\) we have
\[
 2^{f_y}\dim W_{m-c}R\ \le\ \dim W_mR_y\
                   \le\ 2^{b_y}\dim W_{m+c}R .
\]
For the lower bound multiply by \(2^{f_y}\) elements of \(R_y\)
independent over \(\Frac R=k(Z)\) (Proposition~\ref{prop:degrees}).
For the upper bound shift each coset into the allowed lattice by
a fixed dominant weight (add multiples of \(2\delta_J\)).
Shift again by the weight of a highest vector in the conductor
\((R:S_y)\), nonzero by finite birationality. The new weights occur
in \(R\), distinctly within each coset. Multiplication by a nonzero
section of the total added weight embeds each old section space
in the new one. Thus \(\dim W_{m+2c}R_y\ge2^{a_y}\dim W_mR_y\),
forcing \(a_y=0\) by polynomial growth.

\emph{Canonical form.}
For \(y=X_w\) write \(B_y^L=D_0\times A_1\), with
\(D_0=\Ann_T(\Z K)\) and \(A_1\) the Frobenius kernel of an
\(a_y\)-plane in \(\bG_a^K\). Order \(B\) by root groups outside
\(\Phi_J\cup K\), then \(T\), the \(K\)-groups and \(U_J\).
Since \(D_0\) centralizes the \(K\)-groups, \eqref{eq:all-borel} gives
\[
             B\cdot y\simeq\mathbb A^{N-N_J-r_J}\times
                         T/D_0\times(\bG_a^K/A_1).
\]
On the first factor \(T\)-conjugation has determinant
\(\chi=\delta_J-\sum_{\beta\in K}\beta\), trivial on \(D_0\)
since \(\delta_J=(1-w)\rho\in\Z K\) even if \(\rho\notin P\).
As \(A_1\) has no characters, the character test and
\eqref{eq:all-borel} give a \(G\)-invariant volume \(\omega\).
Scaling by \(s^2\) followed by left translation by \(\eta_L(s)\)
fixes \(y\) and conjugates \(B\). Its Jacobian
\(s^{d_L(\chi)}s^{2(r_J-a_y)+4a_y}=s^{d(\delta_J)+2a_y}\)
(squaring \(a_y\) additive coordinates) gives the scaling weight
of \(\omega\), proving \eqref{eq:canonical-orbit} by extension across
codimension two. On the normal integral variety the dualizing sheaf
is torsion free of rank one and \(S_2\), hence reflexive
\cite[Tags~0AWK, 0AY6 and~0EBJ]{Stacks}.
\end{proof}

\begin{corollary}\label{cor:ordinary}
Every orbit closure \(Z\subseteq\II\) has Gorenstein, strongly
\(F\)-regular normalization with a good filtration of highest
weights \(P^+\cap(1-w)P\), each once. The ideal of \(Z\) in \(k[\II]\)
has a good filtration exactly when \((1-w)P\subseteq(1-w_0)P\).
Then the closure is normal. In particular \(\II\) is normal.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:dual} with \(a_y=0\). For semisimple simply
connected \(G\), \(\delta_J=(1-w)\rho\) gives Gorensteinness by
Proposition~\ref{prop:cartan}. For \(\II\) on this cover the allowed weights are
\(\lambda+\lambda^*\) (\(\lambda\in P^+\)). For \(m=h(\lambda)\),
restriction sends \(P_m A\to W_{2m}k[\II]\), and on the
\(\lambda\)-summand of \eqref{eq:pw} composition with \eqref{eq:hull}
in height \(2m\) is the surjection
\[
        \nabla(\lambda^*)\otimes\nabla(\lambda)
                   \longrightarrow\nabla(\lambda^*+\lambda)
\]
\cite[Thm.~3.1.2(c)]{BK} (fixed on top lines by \(a_\lambda(n)=1\)),
so \(k[\II]\) equals its normalization and \(\II\) is normal.
In general normality of \(\II\) descends from the simply connected
derived cover by Corollary~\ref{cor:translations}. Along the torsor
on normalizations Gorensteinness of \(Z^\nu\) descends by
\cite[Tag~0BJL]{Stacks}.

If \((1-w)P\subseteq(1-w_0)P\), every highest weight of \(Z^\nu\)
occurs on \(\II\) and survives (its untwisted square has the same
weight in \(\Lambda_J\)), giving surjectivity with good kernel by
Lemma~\ref{lem:hull}(2). Conversely, for a good kernel multiply highest
vectors of \(Z^\nu\) by one from the conductor. Products and
multiplier lift (Lemma~\ref{lem:hull}), placing their weights in
\((1-w_0)P\), and adding multiples of \(2\delta_J\) generates
\((1-w)P\).
\end{proof}

\begin{corollary}[Picard groups]
Let \(\widetilde G\to G_{\rm der}\) be the simply connected cover\label{cor:picard}
with kernel \(C\) and torus \(\widetilde T\) over \(T\cap G_{\rm der}\).
For corresponding orbit closures \(Z\subseteq\II,\ Z_0\subseteq\NN\)
with open label \(w\), writing \(\nu\) for normalization,
\[
 \operatorname{Pic}(Z^\nu)\simeq X^*(C\cap(1-w)\widetilde T),\qquad
 \operatorname{Pic}(Z_0^\nu)=0 .
\]
The canonical class of \(Z^\nu\) corresponds to \(\rho\)
restricted to this subgroup. In particular, by
Corollary~\ref{cor:translations} at \(w_0\),
\(\operatorname{Pic}(\II)\simeq X^*(C[2])\).

Now let \(G\) be connected reductive over \emph{any} field \(k\) of
characteristic \(p>0\), with covering kernel \(C\) as above.
For the full reduced unipotent variety,
\(\operatorname{Pic}(\mathcal U_G)\simeq
\operatorname{Hom}_{k\text{-}\mathrm{gp}}(C^\circ,\bG_m)\).
For split \(G\), Cotner stated this equality
\cite[v1, Lemma~6.17 using Lemma~6.13]{Cotner22}.
His later paper proves the character injection and notes a gap
in the general torsor argument
\cite[Lemma~5.12 and Rems.~2.12, 5.15]{Cotner}.
Equivariant descent gives equality even for nonsplit \(G\).
\end{corollary}
\begin{proof}
We read the characters from descent along two central torsors.

\emph{Linearization and descent.}
First take \(G\) split (\(k=\bar k\) for involution and Lie closures).
For normal irreducible \(V\) with a rational point and
\(H=\mathbb A^1\) or \(\widetilde G\), the two axes determine a
line bundle on \(H\times V\). Indeed localizing on the factorial
big cell of \(H\) over \(k(V)\) leaves only divisors from the factors.
For a Cartier divisor the \(H\)-part is Cartier by smoothness of \(H\),
hence the \(V\)-part by flat descent. Dilation contracts \(Z_0^\nu\)
since squares of normalized functions are regular by \eqref{eq:orbit},
giving nonnegative degrees and only constants in degree zero.
Thus \(\operatorname{Pic}(Z_0^\nu)=0\) by the axes argument
(compare \cite[Lemma~5.13]{Cotner}).

On the group side use a \(\widetilde G\)-equivariant torsor
\(Y\to V\) under a finite central \(K_0\) acting by translations.
In both applications \(Y,V\) are geometrically normal and irreducible
with a conjugation-fixed point over \(1\) and a dense geometric
\(\widetilde G\)-orbit. Thus \(k[Y]^{\widetilde G}=k\). Units on
\(\widetilde G^m\times Y,\widetilde G^m\times V\) are constant,
as over \(\bar k\) they pull back along the orbit maps to units
on the semisimple group \(\widetilde G^{m+1}\).

For line bundles on either variety, action and projection pullbacks
agree on the axes through the fixed point, hence are isomorphic.
Constant units force uniqueness after normalization at \(1\in\widetilde G\)
and trivialize the cocycle defect, giving a unique linearization.

If \(\operatorname{Pic}Y=0\), any trivialization of a pullback from
\(V\) is equivariant. Translations commute with conjugation, so
the descent cocycle lies in \((k[K_0]\otimes k[Y])^{\widetilde G}=k[K_0]\)
even for nonreduced \(K_0\) (trivial action on \(k[K_0]\)).
Thus descent data are exactly characters of \(K_0\)
\cite[cf.\ Lemma~2.11, equation~(3), and Rem.~2.12]{Cotner}.

\emph{Involutions.}
Use Corollary~\ref{cor:translations} on normalizations with
\(V=Z^\nu,\ K_0=C\cap(1-w)\widetilde T\). Suppress tildes upstairs.
To show \(\operatorname{Pic}Y=0\) it suffices by normality and
codimension two to kill the fiber character of \(C_{n_w}\).
By \eqref{eq:all-borel} and the character test it suffices to check
\(T^w\), generated by \(T_J\) and copies of \(\mu_2\).

For each such \(K_0'\) we claim \(n_w\in Z_G(K_0')^\circ\),
clear for \(T_J\). For \(K_0'=v(\mu_2)\), \(w\) fixes \(v\in X_*(T)\)
modulo two, so \((v-wv)/2\) belongs to the coroot lattice by simple
connectedness. Translate \(w\) by this vector to get an affine
Weyl element fixing \(v/2\). Join an incident alcove to its image
in a small ball meeting only walls through \(v/2\).
By simple transitivity on alcoves the crossed wall reflections
multiply to our element. Each wall root pairs evenly with \(v\),
so kills \(K_0'\). Thus the reflection lifts lie in \(Z_G(K_0')^\circ\)
and their product differs from \(n_w\) by a torus element.

Since \(K_0'\) is diagonalizable, \(H=Z_G(K_0')^\circ\) is reductive
\cite[Rem.~3.1.5]{Conrad}. In a Borel of \(H\) a cocharacter
contracts the unipotent \(n_w\) to \(1\). By finiteness and
\eqref{eq:orbit}, \(\overline{H\cdot n_w}\) in \(Y\) contains the unique
point over \(1\). The orbit is \(K_0'\)-fixed, hence so is its closure
by schematic density over \(k[K_0']\). By diagonalizability the fiber
weight is constant on this connected family and trivial over \(1\)
since \(\widetilde G\) has no characters.

For the canonical line write \(z=(1-w)t\in K_0\) fppf locally.
Conjugation by \(t\) sends \(n_w\) to \(zn_w\), fixing its image
downstairs. On the open Borel orbit downstairs the torus quotient
contributes determinant one and the roots in \(\Phi^+\setminus\Phi_J^+\)
contribute \(t^{\delta_J}\) to the tangent determinant.
Thus \(t\) acts on the canonical fiber by
\(t^{-\delta_J}=z^{-\rho}=z^\rho\), the descent character in the
equivariant trivialization upstairs.

\emph{Full unipotent varieties.}
Use \(Y=\mathcal U_{\widetilde G},\ V=\mathcal U_G,\ K_0=C^\circ\).
For split \(G\) take a split \(\F_p\)-model \(G_0\)
\cite[23.55--23.56]{Milne}. Then
\(\mathcal U_{G_0}=\mathcal U_{(G_0)_{\rm der}}\) pulls back to
\(\mathcal U_G\) \cite[v2, \S4.2, paragraph before Lemma~4.4
and Lemma~4.4(1)]{Cotner22}.
We check normality and the torsor \(Y\to V\) over \(\bar{\F}_p\)
(cf.\ \cite[Cor.~4.2 and proof of Cor.~4.9(2)]{Cotner}).

Upstairs, fixing the fundamental characters at their values at \(1\)
cuts out \(Y\) scheme-theoretically, a complete intersection smooth
in codimension one \cite[6.10, Thms.~6.11 and~8.1]{SteinbergReg},
hence normal.
Translation by \(K_0\) preserves the equations. A nontrivial
\(K_0\)-character on a fundamental representation has order dividing
its dimension since the determinant is trivial. Thus \(p\) divides
the dimension, making the equation homogeneous for \(K_0\).

By faithful flatness \(Y\) descends to the reduced unipotent variety
of \(\widetilde G/K_0\). Under the remaining \'etale isogeny onto
\(G_{\rm der}\) the preimage of \(V\) is reduced and, by Jordan
decomposition, a disjoint union of kernel translates of this variety
\cite[v2, Lemma~4.4(2)]{Cotner22}. Each maps to \(V\) with degree one,
hence isomorphically.
This proves the torsor assertion, and normality descends.

On the simply connected cover Springer's resolution
\cite[Thm.~1.1 and \S6]{SteinbergDesing} gives the proper
birational map \(\widetilde G\times^{\widetilde B}\widetilde U\to Y\).
Descend to \(\F_p\) and extend scalars to \(k\).
Pullback on Picard groups is injective by normality. Upstairs all
classes come from the flag variety by trivializing over the big cell.
The identity section maps to a point in \(Y\), so the image is zero.

In general, reduction commutes with passage to a finite Galois
splitting field, and the torsor descends by faithful flatness.
For a line bundle on \(V\), trivialize its pullback to the split \(Y\)
using a nonzero \(k\)-vector over \(1\). By uniqueness the trivialization
and character descend, giving exactly
\(\operatorname{Hom}_{k\text{-}\mathrm{gp}}(C^\circ,\bG_m)\).
\end{proof}

\subsection{An obstruction to contraction}
When the Picard group vanishes we test contraction by pulling back
cycles over an imperfect extension.

\begin{lemma}\label{lem:chow}
Let \(H=G_2,\mathrm{Spin}_7\) or \(\mathrm{Spin}_8\).
Over some extension \(F/k\) there is a smooth threefold \(\mathcal D\)
and a morphism \(\mathcal D\to\II_{H_F}\) for which the composite
\(\mathcal D\to H_F\) induces a nonzero pullback
\(\mathrm{CH}^3(H_F)\to\mathrm{CH}^3(\mathcal D)\).
\end{lemma}
\begin{proof}
We first arrange that the origin survives in \(\mathrm{CH}_0(\mathcal D)\).
Take \(F=k(a,b)\), \(K=F(\sqrt a,\sqrt b)\), and let
\(\ell:K\to F\) extract the coefficient of \(1\) in the basis
\(1,\sqrt a,\sqrt b,\sqrt{ab}\). In the four-space \(K\) put
\(\mathcal D=\{s:s^2=\ell(s)\}\).
Over \(\bar F\) the square root of \(s^2\) is linear and independent
of \(\ell\), so \(\mathcal D\) is smooth and geometrically \(\mathbb A^3\).
At infinity \(s^2=0\) has no point of odd degree since odd-degree
extensions are separable and \(K\) stays a field. Thus degree modulo
two descends from the projective closure by localization
\cite[\S 1.4 and Prop.~1.8]{Fulton}, giving \([0]\ne0\).

To realize \([0]\) as a pullback, use the octonions
\(\operatorname{Cay}(K;0,\ell)=K\oplus Kj\) with norm
\(n(u+vj)=u^2+\ell(uv)\) and trace \(\ell(v)\)
\cite[4.3--4.6]{GP}. They split since \(n(j)=0\)
\cite[Prop.~5.2(a)]{GP}.
By \cite[Prop.~4.5 and proof of Prop.~5.2(b)]{GP},
substituting \(j'\) for \(j\) gives an automorphism fixing \(K\)
if \(j'\) has trace one, norm zero and polar pairing \(\ell\) with
\(K\). For \(j'=j+s\) only the norm changes, by \(s^2+\ell(s)\).
Thus on \(\mathcal D\)
\[
             g_s:u+vj\longmapsto u+vs+vj
\]
is an automorphism squaring to the identity. Apply the criterion
at the generic point (geometric integrality keeps \(K\) a field
there), then use polynomiality (compare \cite[\S5, (5.1) and
Prop.~5.9]{HS}).

Thus \(g_s\in G_2\) \cite[Thm.~B.14]{ConradZ},
\cite[journal, Thm.~2.2.1]{AHW}. For \(V\) take the trace-zero
space (dimension \(7\), polar radical the unit line), or all octonions
for \(\mathrm{Spin}_8\). The action lifts to Spin (compare
\cite[journal, p.~713, before Prop.~2.3.8]{AHW}).
On the split model over \(k\) the reduced identity component of the
pulled-back cover maps by central isogeny to the simply connected
\(G_2\), hence isomorphically.

For \(0\ne v\in\ker\ell\) the orbit map at \([vj]\) sends \(H_F\)
to the smooth quadric of singular lines in \(V\). There
\(\bP(V\cap Kj)\) has codimension three (dimensions \(5,2\) or \(6,3\)).
All three varieties are smooth, so pull the class back through \(H_F\)
to \(\mathcal D\).
The composite \(s\mapsto[vs+vj]\) meets the subspace only at \(0\).
Differentiating \(n\) at \(vj\) identifies the normal space via the
\(K\)-coordinate with \(\{u\in K:\ell(vu)=0\}\). The normal differential
\(w\mapsto vw\) from \(T_0\mathcal D=\ker\ell\) is an isomorphism
since \(v^2\in F^\times\). Thus the pullback is \([0]\) with multiplicity
one \cite[Thm.~6.2(c), Cor.~8.1.2 and Prop.~8.2(c)]{Fulton}.
\end{proof}

\subsection{Integrating a line}
\begin{proof}[Proof of Theorem~\ref{thm:exponential} and its refinements]
For (1)--(5) we test \(a_{X_w}=0\), i.e.\ no \(\alpha_2\)-factors
in \(B^L_{X_w}/T_J\) (notation before Proposition~\ref{prop:dual}).
For (6) Picard groups detect the moving Levi's covering kernel
and Chow groups exclude the remaining types.

On \(k\)-points set \(E=\psi^{-1}\). Regularity after Frobenius follows from
\begin{equation}\label{eq:frob-line}
                  a(E(x))^2=\varphi^{-1}(a^2)(x)\quad(a\in k[\II])
\end{equation}
and its reverse. By Proposition~\ref{prop:representatives} and Levi
compatibility it suffices to integrate each Levi's cascade line.
Now \(E(X)=y_*\) by \eqref{eq:splitting} and Proposition~\ref{prop:fixed-vector},
so \(E_X(t)=\tilde x(t)\) by scaling and \(E(0)=1\).
For \(x\ne0\), injectivity on points and nonzero derivative give an
embedding \(E_x:\bG_a\to J_{E(x)}=J_x\), central by equivariance.
Any competing \(E'\) preserves Levis (torus fixed points). The curve
\(E'_X(t)E_X(t)^{-1}\) is \(J_X\)-fixed with zero derivative. If
it first differs from \(1\) by \(t^jv\bmod t^{j+1}\), then
\(j\ge2\) and \(0\ne v\in\g^{J_X}\). Conjugation by
\(\eta(s)^{-1}\) replaces \(t\) by \(s^2t\), giving weight \(-2j\),
contrary to Lemma~\ref{lem:rigid}.

For simply connected semisimple \(G\) of simply laced type, work
factor by factor. On the dense orbit of \(y_*\),
\(q_y(v)=(E^{-1}(y),v)^2\) by \eqref{eq:fixed-curve} and equivariance.
The left side is regular in \(y\) by construction, the right by the
reverse of \eqref{eq:frob-line}. Thus \eqref{eq:fixed-curve} gives
\(E^{-1}(x(1))=X+X_4\). By uniqueness \(E\) commutes with automorphisms,
so restricts to the pinned fixed groups of Proposition~\ref{prop:fixed-vector}.
It still integrates lines there, so uniqueness gives the same inverse
test. Compatibility with central isogenies follows from Theorem~\ref{thm:main}
since squares separate points. Scaling by \(\eta(s)^{-1}\) for
\(t=s^2\ne0\) and using \(E(0)=1\) gives in every type
\[
                       E^{-1}(x(t))=tX+t^2X_4 .
\]

\emph{The lattice criterion.}
Suppose \(\kk^\vee\) is independent in \(Y/2Y\).
For a long root \(\gamma\) negated by \(w_0\) the reflection product
gives \(2\gamma^\vee\in\Z\kk^\vee\). Independence makes each coefficient
even, so \(\gamma^\vee\in\Z\kk^\vee\). By orthogonality and minimal
coroot length, \(\gamma\in\pm\kk\). Thus no two such roots span
an \(A_2\), excluding types outside \(A,C\) as in
Section~\ref{sec:puncture}. A non\'etale
kernel of \(G_{\rm der}^{\scov}\to G_{\rm der}\) contains a central
\(\mu_2\). Its nontrivial projections occur only in \(\SL_{2m}\)
and \(\mathrm{Sp}_{2n}\), each given by that factor's cascade coroot
sum on \(\mu_2\). Adding these sums gives zero in \(Y/2Y\), contrary
to independence. This proves (4). Conversely, under (4) pass to
the simply connected derived cover (Corollary~\ref{cor:translations}).
On each \(\SL_m\) or \(\mathrm{Sp}_{2n}\) factor, \(x\mapsto1+x\)
is an equivariant isomorphism (in the symplectic case
\((1+x)^\dagger=1+x=(1+x)^{-1}\)). It equals \(E\) by uniqueness,
giving (2).

\emph{Equivariant maps.}
Fix an open label \(w=w_0w_J\) with moving Levi \(L=Z_G(T_J)\).
A dominant equivariant rational map is regular on the open \(G\)-orbit
by stability of its domain and matches open \(B\)-orbits by dominance.
Thus (1) gives inclusion of Borel stabilizer Lie algebras up to
\(B\)-conjugacy. For the point test in (3) take \(x=X_w\) by equivariance.
Intersect \(\ker\ad X_w\subseteq\Lie C_{E(X_w)}\) with \(\Lie B\)
and use \eqref{eq:match} to get the same inclusion.

By \eqref{eq:all-borel}--\eqref{eq:fiber} both dimensions are
\(\dim T_J+\dim U_J+f_y\), so inclusion is equality.
But \(B\) preserves \(\Lie U\), where the intersections have
dimensions \(\dim U_J\) and \(\dim U_J+a_{X_w}\) on the group and
Lie sides respectively. Hence \(a_{X_w}=0\). A good filtration
as in (5) gives the same conclusion by Proposition~\ref{prop:dual}.
Vanishing of \(a_{X_w}\) means \(\kk_L^\vee\) is independent
in \(Y/2Y\), giving (4) for \(L\).
Conversely, under (4) for \(L\), \(E\) is an isomorphism on the
loci for \(L\), identifying scheme stabilizers there at \(X_w,E(X_w)\).
The reduced stabilizers in \(G\) already coincide. Since
\(C_y=B_y^L J_y\) fppf locally by \eqref{eq:all-borel} (transport
by \(B\cap L\) in \eqref{eq:match}), the full stabilizers coincide.
This gives the single-point test and identifies the orbits, hence
also the normalizations of their closures by codimension two
(Corollary~\ref{cor:faces}), giving good filtration by
Corollary~\ref{cor:ordinary}.

At \(w=w_0\) the cascades of \(L,G\) agree in \(Y\).
Thus each of (1), (3), (5) forces independence for \(G\), hence
(4) and (2). In turn (2) gives (1), (3) by equality of scheme
stabilizers at \(tx,E(tx)\), and (5) by Corollary~\ref{cor:ordinary}.
This proves equivalence with independence for every \(G\), so (4)
is the same for \(L\) and \(G\) at \(w=w_0\).

\emph{Forgetting equivariance.}
An isomorphism \(Z^\nu\times\mathbb A^m\simeq Z_0^\nu\times\mathbb A^m\)
gives an \(\mathbb A^1\)-contraction of \(Z^\nu\). Transport dilation
on the normalized cone and affine space, restrict to the zero section
and project. By the axes argument of Corollary~\ref{cor:picard},
contraction forces \(\operatorname{Pic}(Z^\nu)=0\).
In that notation the coroot lattice of \(L\) is saturated in
\(X_*(\widetilde T)\) (use a simple system adapted to \(L\)) and
spans the \((-1)\)-eigenspace of \(w\) over \(\Q\).
Thus \(C\cap(1-w)\widetilde T\) is the covering kernel of
\(L_{\rm der}\), trivial by the Picard formula.

In a component of \(L\) outside \(A,C\) take the last three nodes of \(B_n\),
the two long nodes and their short neighbor in \(F_4\), the branch
and its neighbors in \(D,E\), or all of \(G_2\). This gives a
diagram \(B_3,D_4\) or \(G_2\). Since \(L_{\rm der}\) is simply
connected, the corresponding Levi \(M_1\) of \(L\), also a Levi of
\(G\), has derived group \(H\) as in Lemma~\ref{lem:chow}.
Restriction to the open parabolic cell surjects on Chow groups by
localization \cite[Prop.~1.8]{Fulton}. The cell retracts to
its Levi \(M_1\), which retracts as a variety to \(H\) by splitting \(T\to M_1/H\)
(its kernel \(T\cap H\) is a torus). Thus restriction
\(\mathrm{CH}^3(G)\to\mathrm{CH}^3(H)\) is onto, also over \(F\). Since
\(\II_H\subseteq\II_L\subseteq Z\) and \(\II_L\) meets the open
orbit at \(n_w\), the second inclusion lifts to \(Z^\nu\).
Indeed the graph closure of the lift on this open set is finite
birational over the normal \(\II_L\), hence isomorphic to it.

Thus the composite \(\mathcal D\to H_F\to G_F\) from
Lemma~\ref{lem:chow} factors through \(Z^\nu_F\). A contraction
would give a homotopy \(\mathbb A^1_F\times\mathcal D\to G_F\) to a
constant, killing pullback by homotopy invariance on \(\mathcal D\)
\cite[Thm.~3.3(a) and Prop.~8.1.1(a)]{Fulton}.
This contradicts the lemma and surjectivity. Hence (4) holds for
\(L\) (and \(G\) at \(w=w_0\)). Normalization commutes with polynomial
extension, so (6) implies (4).

Over any ground field (6) persists over \(\bar k\)
by Corollary~\ref{cor:field}, giving (4) for the absolute types.
Conversely, work over a finite Galois splitting field. Under (4)
the maps on both loci from the simply connected derived cover
are isomorphisms, as can be checked over \(\bar k\) by
Corollary~\ref{cor:translations}. The resulting matrix isomorphism
and its Galois conjugates agree on geometric points by uniqueness
of integration, hence as morphisms by geometric reducedness.
Thus the isomorphism descends.
\end{proof}

Return to algebraically closed \(k\).

\begin{corollary}[When all invariants are squares]
Each of\label{cor:square-index} \(H_G=k[\NN]^2\), \(\TT_G=k[\II]^2\) and \(f=0\) holds
precisely when every closed subgroup scheme of \(G\) has smooth
centralizer.
\end{corollary}
\begin{proof}
By Corollaries~\ref{cor:squares} and~\ref{cor:ordinary} the first
three conditions agree. Indeed \(f=0\) forces independence modulo
two of both cascade roots and coroots by Lemma~\ref{lem:ranks},
so \(\NN\simeq\II\) by the proof of Theorem~\ref{thm:exponential}.

By Herpel \cite[Thm.~1.1 and Lemma~2.12]{Herpel} the last
condition means two is \emph{pretty good}, that is, only type
\(A\) occurs and both simple roots and simple coroots are
independent modulo two in their respective lattices.
Smoothness of the centralizer of \(\langle n\rangle\) gives
\(C_n=J_n\), hence \(f=0\) by Proposition~\ref{prop:degrees}.
Conversely \(f=0\) allows only \(A,C\) as above, and excludes
\(C_n,\ n>1\), since two long cascade roots differ by twice a root.
In type \(A\) any dependence among simple roots modulo two lies
in the Cartan kernel, spanned by sums of odd-numbered nodes
in odd-rank components, each agreeing modulo two with that
component's cascade sum. The same holds for coroots.
\end{proof}

Thus \(H_{\GL_m}^{(-1)}\) is the coordinate ring of square-zero
matrices in doubled degrees. Among simple groups equality holds
only in type \(A_{2j}\). By restriction every orbit then has smooth
stabilizer and normal closure (Corollary~\ref{cor:squares}).
\section{Degrees, cocycles and products}\label{sec:degrees}

\subsection{Degree formulas}
The character series \(P_G(t)\) in \eqref{eq:character} satisfies
\(P_G(t^{-1})=t^D P_G(t)\) as a rational function. Indeed graded
\(T\)-equivariant duality over a polynomial ring (use the determinant
character of the variables in its canonical module) inverts \(t\)
and the weights and contributes \((-1)^D\)
\cite[Prop.~3.6.12(b), Cor.~3.6.14, cf.\ Thm.~4.4.5(a)]{BH}.
Each character is self-dual by the Weyl formula, and
\(D=2\pair{\rho}{\eta}\) is even since \(\eta\) is a sum of coroots.
Apply the shift in Theorem~\ref{thm:weights}.

\emph{Poincar\'e series.}
For an orbit closure \(Z\subseteq\NN\) of face \(\Lambda_J\) and
dimension \(m=D(J)\), put
\[
  \Hilb A_Z=\sum_{\lambda\in\Lambda_J}\dim\nabla(\lambda)t^{d(\lambda)}
    =\frac{h_Z(t)}{(1-t^2)^m}.
\]
Take a Noether normalization of \(Z\) by \(m\) general linear forms.
Their squares are parameters for \(A_Z\) by \eqref{eq:orbit}
(none for a point). By
Propositions~\ref{prop:cartan} and~\ref{prop:restriction} they form
a regular sequence and the canonical shift is \(-d(\delta_J)\).
Thus \(h_Z(t)\) is the Hilbert series of an Artinian Gorenstein
quotient of socle degree \(2m-d(\delta_J)\), hence nonnegative
and palindromic by perfect pairing of complementary degrees.

For \(y\) in the open orbit, \(h_Z(1)=2^{f_y}\deg Z\) in the
embedding \(Z\subseteq\g\). Over the polynomial ring on the squares,
a homogeneous quotient basis lifts to a basis of \(A_Z\) by graded
Nakayama and equality of Hilbert series. Linear normalization and
Frobenius give \(k[Z]^2\) rank \(\deg Z\) over that ring. Apply
Proposition~\ref{prop:degrees}.

For \(Z=\NN\) the socle degree is \(D\). Graded local duality
\cite[Thm.~3.6.19]{BH} gives Castelnuovo--Mumford regularity
\(\max\{p+q:\HH^p_\m(H_G)_q\ne0\}=0\).
For finite groups compare Benson--Carlson duality in the
Cohen--Macaulay case \cite[Thm.~1.1]{BC} and Symonds's theorem
\cite[Thm.~0.1 and Cor.~0.2]{Symonds}.
For example, with \(s=t^2\),
\[
 h_\NN(t)=
 \begin{cases}
   1+4s+s^2 & (G=\SL_3),\\
   1+13s+28s^2+13s^3+s^4 & (G=\SL_4,\ G_2).
 \end{cases}
\]
Indeed \eqref{eq:character} and Weyl's formula give only even degrees,
with \(\dim H_G^2=8\) in the first case and
\(\dim H_G^2=21,\ \dim H_G^4=168\) in the second.

\emph{Reading the degrees.}
Extend the fundamental weights \(\omega_i\) of the simply connected
derived cover trivially across the central torus. Sum degrees within
opposition orbits and retain combinations descending to \(P\).

The cascade in \(A_{m-1}\) is \(e_i-e_{m+1-i}\) for \(i\le m/2\),
giving \(d(\omega_i)=\min(i,m-i)\). In \(C_n\) the roots \(2e_i\)
give \(d(\omega_i)=i\). In \(B_n,D_n\) take each pair
\(e_{2j-1}\pm e_{2j}\), contributing \(2e_{2j-1}\) to \(\eta\).
For odd \(n\) in \(B_n\) add \(e_n\), contributing \(2e_n\). Thus
\[
\begin{array}{ccl}
\toprule
 & d(\omega_i)\ \text{at nonspin nodes} & \text{spin degrees}\\
\midrule
 B_n & 2\lceil i/2\rceil\ (i<n) & d(\omega_n)=\lceil n/2\rceil\\
 D_n & 2\lceil i/2\rceil\ (i\le n-2) &
      d(\omega_{n-1})=d(\omega_n)=\lfloor n/2\rfloor\\
\bottomrule
\end{array}
\]
Opposition reverses the \(A\) diagram and exchanges the two spin
nodes in odd type \(D\). Otherwise it fixes each classical node.

Sum these strings of simple \emph{coroot} coefficients in Bourbaki
order to get the last column. In \(E_8\) append a zero to each
\(E_7\) string.
\begin{equation}\label{eq:exceptional}
\begin{array}{@{}cll@{}}
\toprule
 & \text{cascade coroots} & (d(\omega_i))_i\\
\midrule
 E_6 & 122321,\ 101111,\ 001110,\ 000100 & (2,2,4,6,4,2)\\
 E_7 & \begin{array}{@{}l@{}}
         2234321,\ 0112221,\ 0112100,\\
         0100000,\ 0010000,\ 0000100,\ 0000001
       \end{array} & (2,5,6,8,7,4,3)\\
 E_8 & 23465432,\ \text{then }E_7 & (4,8,10,14,12,8,6,2)\\
 F_4 & 2321,\ 0111,\ 0110,\ 0100 & (2,6,4,2)\\
 G_2 & 12,\ 10 & (2,2)\\
\bottomrule
\end{array}
\end{equation}
Perpendicular components in \(E_6\) are successively \(A_5,A_3,A_1\).
In \(F_4,G_2\) the cascade roots in simple-root coordinates are
\(2342,0122,0120,0100\) and \(32,10\). Only \(E_6\) has nontrivial
opposition here, exchanging \(1,6\) and \(3,5\).

For simple simply connected groups the first odd degree, if any,
is the least odd generator degree. It is \(1\) in \(C_n\)
(including \(A_1,B_2\)), \(3\) in \(E_7\), and \(2j+1\) in
\(A_{4j+1},B_{4j+1},B_{4j+2},D_{4j+2}\) (\(j\ge1\)).
All remaining types have only even cohomology.

\begin{corollary}\label{cor:parity}
The restriction \(\zeta:\mu_2\to Z(G)\) of \(2\rho^\vee\) acts
on \(\HH^q(G_1,k)^{(-1)}\) by \(q\bmod 2\). Odd cohomology vanishes
exactly when \(h\) is even on \(\Gamma\), as for adjoint \(G\).

For \(\lambda\in\Lambda\), the corresponding irreducible
representation of the complex group with the same root datum has
a symmetric invariant form in even degree \(d(\lambda)\) and an
alternating one in odd degree. Thus every odd cohomology group
has even dimension.
\end{corollary}
\begin{proof}
For \(\lambda\in\Lambda\) the irreducible complex representation
is self-dual. Its Frobenius--Schur indicator is
\(\lambda((2\rho^\vee)(-1))=(-1)^{d(\lambda)}\) by
\cite[Lemmas~5.1--5.2]{Adams} and \eqref{eq:parity}.
Apply the Weyl dimension formula and \eqref{eq:character}.

Back in characteristic two, all roots pair evenly with \(2\rho^\vee\),
giving centrality. By \eqref{eq:parity} every factor in degree \(q\)
has the stated character. Character decomposition is exact even for
\(\mu_2\), and \(\Lambda\) generates \(\Gamma\).
\end{proof}

\begin{corollary}[Generators and relations]
On any Lie orbit closure \(Z\),\label{cor:generators} \(A_Z\) is generated in degrees
\(d(\lambda)\) for indecomposables \(\lambda\in\Lambda(Z)\).
If the monoid is free, \(\operatorname{Tor}^{A_Z}_i(k,k)\)
is supported in sums of \(i\) such degrees, allowing repetitions.
In particular \(H_G\) with degrees halved is Koszul for
\(\SL_3,\SL_4,\mathrm{Spin}_7,\mathrm{Spin}_8,G_2\).
\end{corollary}
\begin{proof}
On the full flag variety of \(G_{\rm der}^{\scov}\) the multisection
ring for the indecomposables is Koszul in total multiplicity
\cite[Exercise~3.5.E(1)(c), pp.~105, 107]{BK}, as credited there
to \cite{InamdarMehta,Inamdar}. Thus it is generated in multiplicity
one. Identify repeated section spaces to obtain \(\gr_W M_Z\)
(Proposition~\ref{prop:restriction}) and lift generators by height.

For a free monoid, distinct multidegrees give distinct weights.
Filter the reduced bar complex of \(M_Z\) by total height, finitely
in each internal degree. On the associated graded, homology in position
\(i\) has multiplicity degree \(i\). Subquotients and twisting back
add no internal degrees. In the listed cases all indecomposables
have degree two.
\end{proof}

In \(E_8\) the monomials at nodes \(3,5\) have degrees \(10,12\)
in \cite[journal, Fig.~1, p.~962]{BBDF}, as in \eqref{eq:exceptional}.
The diagram in their Theorem~1 (p.~960) gives \(8,11\).
The \(128\)-dimensional complex model orbit \cite[Thm.~1.1]{AHV}
has fundamental degrees half those in \eqref{eq:exceptional} after
renumbering \cite[\S6, Table~2, second \(E_8\) row]{PanModel}.

\subsection{Matrix ranks and central quotients}
\begin{example}[Rank strata in \(\SL_m\)]\label{ex:sl3}
Use the standard matrix pinning and identify rank-\(\le s\) closures
by \(z\mapsto1+z\) (\(s\le m/2\)). For \(i\le m/2\),
\(a_{\omega_i}(1+z)\) is the lower-left \(i\)-minor of \(z\), zero
for \(i>s\) and \(1\) at \(z=\sum_{j\le s}E_{m+1-j,j}\) otherwise.
For \(i<m/2\) multiplying by \(\sigma a_{\omega_i}\) squares it on involutions.
Thus precisely the opposition orbits meeting \(\{1,\ldots,s\}\)
survive by \eqref{eq:orbit-symbol}.

On either closure \(Z\), \eqref{eq:images} for
\(\SL_m\times\bG_m\to\GL_m\), Corollary~\ref{cor:square-index}
and exactness on central characters give
\(M_Z^{\mu_m}=(k[Z]^2)^{(-1)}\). For \(2s<m\) this is all of \(M_Z\)
since \(\omega_i+\omega_{m-i}\) kills the center. Thus stabilizers
are smooth and closures normal by Corollary~\ref{cor:squares}.
For nilpotent matrix orbit closures see Donkin
\cite[Thm.~2.2a(i)]{DonkinNormal} for normality and Mehta--van der
Kallen \cite[Thms.~4.3 and~4.6]{MVK} for simultaneous Frobenius
splitting and normality.
For \(\SL_3\) we get the single factor \(\nabla(a\omega_1+a\omega_2)\)
of dimension \((a+1)^3\) in degree \(2a\).

For \(m=2s\), put \(b_I=\det z_{I,I^c}\) for \(|I|=s\). Then
\begin{equation}\label{eq:middle}
 H_{\SL_{2s}}=k[\NN]^2[b_I],\qquad b_I b_J=(\det z_{I,J^c})^2 .
\end{equation}
Indeed the only extra monoid generator is \(\omega_s\), whose section
space is spanned by the Weyl translates of the highest line (giving
the \(b_I\) before untwisting). Lift as in Corollary~\ref{cor:generators}.
At rank \(s\), writing \(z=AB\) through \(k^s\) (\(\im A=\ker B\))
makes maximal \(A\)-minors proportional to complementary
\(B\)-minors, giving \eqref{eq:middle} by density.

For \(0<2s<m\), passing to \(\SL_m/\mu_d\) (\(d\mid m\)) preserves
smooth stabilizers but makes both closures nonnormal precisely for even
\(d\). Indeed \(w\) swaps the outer \(s\) pairs, so \((1-w)T\) has a
constant entry \(1\) and projection is an isomorphism on open orbits,
whereas at the vertex rank-one square-zero matrices span
\(\mathfrak{sl}_m\), so \eqref{eq:central-tangent} applies. The full loci are always normal
by the two torsors.
\end{example}

\begin{example}[A nonsplit filtration]
For \(\SL_m\),\label{ex:nonsplit} \(m\ge4\), squaring embeds \(k[\NN]_2\) in
\(\HH^4(G_1,k)^{(-1)}\). Write \(i=m-1,\ j=m\).
The nonzero highest vector of weight
\(\lambda=\omega_2+\omega_{m-2}\) given by the minor
\[
        z_{i1}z_{j2}+z_{i2}z_{j1}=E_{21}\cdot(z_{i1}z_{j1})
\]
comes by lowering from weight \(\lambda+\alpha_1\). A splitting
would put it in \(\nabla(\lambda)\) by uniqueness of the highest
line, yet projection there kills the higher weight and hence the minor.
\end{example}

\begin{example}[The same ring in different types]\label{ex:change-type}
For \(G\) simple of type \(G_2\), the isomorphism
\(\g\simeq\mathfrak{psl}_4=\mathfrak{sl}_4/kI\)
\cite[p.~1121, after 2.6]{Steinberg61},
\cite[\S4, opening credit to Elduque--Kochetov, Thm.~15 and
Rem.~16]{CE}
is restricted since \(\g\) is centerless and
\(\ad(z^{[2]})=(\ad z)^2\). Thus \(H_G\isoto H_{\SL_4}\) by
the central toral line argument of Section~\ref{sec:roots}.
By \eqref{eq:defect} the fraction field has degree \(4\) over coordinate
squares for \(G_2\), \(2\) for \(\SL_4\).

Since \(\mathfrak{pgl}_4/\mathfrak{psl}_4\) is toral,
\(\NN_G\simeq\NN_{\PGL_4}\). Hence \(\NN_{\SL_4}\to\NN_G\) is an
\(\alpha_2\)-torsor, free on \(1,z_{11}\) since translation adds
the parameter to \(z_{11}\).
\end{example}

\subsection{Cocycles for the highest lines}
For \(\lambda\in\Lambda\) no transfer is needed since \(p_\lambda(X)=1\).
Put \(Q_B=k[V_-]\subset Q,\ \Lambda_\kk=P^+\cap\Z\kk\).
Test cycles in \(Q\) as \(Q_B\) need not be a subcomplex.
In characteristic zero compare \cite[\S\S2.8--2.9, 4.12]{Joseph},
\cite[arXiv, (2.10)]{KostantLW}.

\begin{proposition}
Weight by weight, evaluation at \(X\)\label{prop:highest} identifies
\(Q_B^U\simeq k[\Lambda_\kk]\). The line of weight \(\chi\)
has degree \(d(\chi)/2\), and
\begin{equation}\label{eq:highest}
       \bigoplus_{\chi\in2P}(Q_B^U)_\chi
           = Q_B^U\cap\ker\dQ\ \isoto\ H_G^U,
        \qquad p_\lambda\longmapsto[p_\lambda]\quad(\lambda\in\Lambda).
\end{equation}
\end{proposition}
\begin{proof}
A nonzero highest polynomial in \(Q_B\subseteq Q\) of weight \(\chi\) restricts
to a monomial on \(L_\kk\) by density and independence of \(\kk\).
Thus \(\chi\in\Lambda_\kk\) by dominance, and its degree is
\(d(\chi)/2\) since \(d(\beta)=2\).
Conversely \(\chi=\sum m_\beta\beta\in\Lambda_\kk\) has
\(\chi=\chi^*\), \(2m_\beta=\pair{\chi}{\beta^\vee}\ge0\).
By Lemma~\ref{lem:coefficient}, \(p_\chi\) pulls back on
\(U\times L_\kk\) to a monomial with exponents \(2m_\beta\).
By dominance and separability in \eqref{eq:transverse} the K\"ahler
differential \(\dd_{V_-/k}p_\chi\) vanishes. Hence \(\sqrt{p_\chi}\)
spans the line by perfection. Normalization at \(X\) gives multiplicativity.

By Lemma~\ref{lem:cascade}, \(\Lambda_\kk\cap2P=2\Lambda\).
For \(\lambda\in\Lambda\), \(\sigma a_\lambda=a_\lambda\) makes
\(p_\lambda\) a cycle. Each highest line of cycles in \(Q_B\) survives
by evaluation at \(X\). By Theorem~\ref{thm:weights} and
surjectivity of Frobenius on \(U\), \(H_G^U\) has just the weights
\(2\lambda\), once each, giving \eqref{eq:highest}.
\end{proof}

\begin{example}[Minuscule weights]
Use Chevalley data\label{ex:spin} over \(\F_2\) with \(c_\beta\) the
coordinate of \(E_{-\beta}\). For dominant minuscule \(\lambda\)
(\(\pair{\lambda}{\beta^\vee}\le1\) for \(\beta>0\)),
\begin{equation}\label{eq:partitions}
 p_\lambda=\sum_{\substack{S\subseteq\Phi^+,\ |S|=d(\lambda)\\
                 \sum_{\beta\in S}\beta=\lambda-w_0\lambda}}
                                  \prod_{\beta\in S}c_\beta .
\end{equation}
Work on \(U^-\) one simple factor at a time, since the
coefficients factor on the simply connected cover. Put \(\nu=\lambda-w_0\lambda\),
\(q=d(\lambda)\) and scale long roots to squared length \(2\). By
Lemma~\ref{lem:cascade}, \(\nu\) sums \(q\) orthogonal cascade roots
(at most one short), so
\[
     2(q-1)<(\nu,\nu)=2(\lambda,\nu),\qquad
     2(\lambda,\beta)\le(\beta,\beta)\le2\quad(\beta>0).
\]
Thus any expression for \(\nu\) needs \(\ge q\) roots. At equality
each \(\pair{\lambda}{\beta^\vee}=1\), no two summands sum to a
root, so their inner products are nonnegative, and squared lengths sum
to \((\nu,\nu)\), forcing pairwise (hence strong) orthogonality. Thus
\(\prod_{\beta\in S}s_\beta\) sends \(\lambda\mapsto w_0\lambda\),
giving \(a_\lambda(\prod_{\beta\in S}x_{-\beta}(t))=t^q\) over \(\F_2\)
and picking out the monomial.

For \(\SL_{2m}\) at \(\omega_m\) this gives the lower-left
\(m\)-minor (for \(m=3\) see \cite[\S6.20]{AJ}). For simply connected
\(B_n\) and even \(D_n\) at \(\omega_n\) we get the Pfaffian of the
alternating matrix with entries \(c_{e_i+e_j}\) for \(i<j\),
appending the column \((c_{e_i})\) and matching row for odd \(B_n\).
For self-dual \(\lambda\), as in these examples, \(p_\lambda\) is a cycle
by \eqref{eq:highest}. It survives on \((B^-)_1\) since \(p_\lambda(X)=1\)
and boundaries on \(\Lie B^-\) vanish at \(X\).
\end{example}

For each \(a\in\Phi\) let \(c_a\) denote the \(E_{-a}\)-coordinate.

\begin{proposition}[Restriction in low degrees]
For a parabolic \(P^-\supseteq B^-\),\label{prop:parabolic} restriction
\(\HH^q(G_1,k)\to\HH^q((P^-)_1,k)\) is onto for \(q\le2\).
Put \(S=\{a\in\Phi:E_{-a}\in\Lie P^-\}\supseteq\Phi^+\).
In degree two at weight \(2\lambda\ne0\), \(\lambda\in P=X^*(T)\),
a basis is given by the classes of
\[
    c_\lambda^2\quad(\lambda\in S),\qquad
    \sum_{\substack{\{a,b\}\subseteq S,\ a\ne b\\a+b=2\lambda}}
         c_a c_b\quad(2\lambda\notin\Phi).
\]
Use each expression under the indicated condition and omit an empty sum.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:bar} to \(\Lie P^-\). For \(z\in\tfr\),
the homotopy \(\dQ\iota_z+\iota_z\dQ\) of Lemma~\ref{lem:inversion-d}
applies unchanged, eliminating weights outside \(2P\).
Weight zero reduces to Levi restriction in Theorem~\ref{thm:main}.
Indeed a central cocharacter of the Levi strictly positive on the
radical coordinates leaves only Levi cochains in weight zero.

For distinct roots with \(a+b=2\lambda\ne0\), both Cartan integers
are even, so \(a\perp b\). Thus \(c_{2\lambda}\), when defined,
is closed even on \(\g\) by \eqref{eq:string} and toral parity.
This proves surjectivity in degree one and excludes boundaries
at this weight in degree two. In torus coordinates \(h_i\) dual
to a cocharacter basis, only \(\dQ(h_i c_{2\lambda})\) contributes
\(h_i^2 c_{2\lambda}\), excluding these products from cycles.
Squares lift directly.

Consider a mixed term \(c_a c_b\). If \(2\lambda\) is a root,
so is \(b-a\) by reflection. After interchange it is positive,
hence in \(S\). Then \(c_a^2 c_{b-a}\) occurs in \(\dQ(c_a c_b)\)
with coefficient one by \eqref{eq:string} since \(b-2a\) pairs to
\(-4\) with \(a^\vee\). A second source would require \(c_{2a}\),
impossible in a reduced root system. This excludes the term.

Otherwise \(b-a\) is no root either, by reflection. Conjugate
\(\lambda\) to \(\lambda^+\), carrying \(a,b\) to positive roots
since their coroots pair to one. Their reflections together negate
\(\lambda^+\), so it is self-dual. The commuting rank-one calculation
of Lemma~\ref{lem:coefficient} gives a nonzero multiple of \(t^2\)
for \(a_{\lambda^+}\). As \(2\lambda^+\) is neither zero nor a root,
constant and linear terms are excluded. Thus \(d(\lambda^+)=2\).
Translate the cycle \(p_{\lambda^+}\) back by a Weyl representative
and restrict. Evaluation at \(E_{-a}+E_{-b}\) detects a nonzero
\(c_a c_b\) coefficient.

Finally all mixed coefficients in a cycle agree. Given different
pairs \(a+b=c+d=2\lambda\), choose \(a\) of maximal length.
Both \(c,d\) pair to one with \(a^\vee\) since each pairing is at
most one and they sum to two. One, say \(c\), is as long as \(a\),
else each has at most half its squared length, contradicting
\(|c|^2+|d|^2=|a|^2+|b|^2\). Thus \(u=a-c=d-b\) is a root by
reflection, perpendicular to \(\lambda\). Exchange pairs if needed
to make \(u\) positive, hence in \(S\). For \(r=b,c\),
\((r,u)=-|u|^2/2\), so \(r-u\) cannot be a root. If it were,
\(\pair{\lambda}{(r-u)^\vee}=|r|^2/(|r|^2+2|u|^2)\) would lie
strictly between zero and one. By \eqref{eq:string}, \(c_b c_c c_u\)
occurs in \(\dQ(c_a c_b)\) and \(\dQ(c_c c_d)\) with coefficient one.
No third pair contributes since \(u\perp\lambda\).
Up to a scalar and a possible square, the translated cycle therefore
gives the stated sum.
\end{proof}

For \(B^-\) in simply connected \(C_n\), besides squares we get
exactly \(c_{2e_i}c_{2e_j}\) for \(i<j\), since a short root's parity
records its index pair. Thus \(2(e_i+e_j)\) occurs twice, recovering
\cite[\S6.19, p.~523]{AJ}. Compare selected \(T\)-weight multiplicities
with \cite[arXiv v2, Theorems~C.1.1 and C.1.4]{Wright}. For \(n\ge3\) these tables list a second copy only for \(j=n\).

In simply connected \(B_3,B_4,D_4\) twice each spin weight
(\(\omega_3\), \(\omega_4\), \(\omega_3,\omega_4\), respectively)
occurs once here, absent from both tables. In \(D_4\),
\(2\omega_4=\alpha_1+2\alpha_2+\alpha_3+2\alpha_4\) occurs in the
\(U_1\) formula \cite[Theorem~2.4.1(d)]{Wright} and both spin
multidegrees occur for ordinary nilradical relations
\cite[\(D_n\) row, p.~1095]{DzhIbr}. Unlike C.1.1, C.1.4 lists \(2\omega_1\).

For the highest short root \(\lambda\) of \(F_4,G_2\)
(Bourbaki's \(\omega_4,\omega_1\)), C.1.4 gives one copy of \(2\lambda\).
No extra \(F_4\) factor untwists to a fundamental weight in either node
order. We get two since \(d(\lambda)=2\) and \(p_\lambda(X)=1\)
with \(\lambda\notin\kk\). In \(G_2\) (\(\alpha\) short, \(\beta\) long)
they are
\[
 c_{2\alpha+\beta}^2,\qquad
 c_{3\alpha+\beta}c_{\alpha+\beta}+c_{3\alpha+2\beta}c_\alpha ,
\]
in agreement with \cite[\S6.18(8)--(10) at \(i=1\)]{AJ}.

\begin{example}[The \(56\) cubics]\label{ex:eseven}
For simply connected \(E_7\) only \(\omega_7\) has degree \(3\)
by \eqref{eq:exceptional}, so \(\HH^3(G_1,k)^{(-1)}\simeq\nabla(\omega_7)\).
The Weyl character formula gives precisely the minuscule orbit,
each weight once (each nonhighest one has a simple pairing \(-1\)).
Its size is \(|W(E_7)|/|W(E_6)|=126\,|W(D_6)|/(72\,|W(A_5)|)=56\).
The cubic \eqref{eq:partitions} uses the \(63-36=27\) roots of seventh
coefficient \(1\). They form one \(W(E_6)\)-orbit. Each such
\(\beta=\sum c_i\alpha_i\ne\alpha_7\) lowers at one of the first
six nodes, else \(2=\sum c_i(\beta,\alpha_i)\le(\beta,\alpha_7)\le1\).
Fix the highest root \(\theta\) in a triple. In its perpendicular
\(D_6\), \(2\omega_7-\theta=2e_1\) has five decompositions
\((e_1+e_j)+(e_1-e_j)\), giving \(27\cdot5/3=45\) triples.

This polynomial and its Weyl translates, one per weight, are the
mod-\(2\) reductions of Atamanova and Luzgarev's \(56\) cubics
\(F_\delta^{\pi/2}\) on these triples \cite[authors' text, \S4]{AL}
(for \(\delta=\alpha_8\) the root indices sum to
\(2\alpha_8-\theta_{E_8}=-2\omega_7\)).
Their cohomology classes form a basis by the preceding weight calculation.
\end{example}
\section{Matrix presentations and the square equations}\label{sec:symplectic}

Let \(G=\mathrm{Sp}_{2n}\) (\(n\ge1\)), with form matrix \(J\)
in a symplectic basis \(e_1,f_1,\ldots,e_n,f_n\). For \(z\in\g\),
\(Z=zJ^{-1}\) is symmetric. Its principal minors are cycles since
non-involutory terms cancel in pairs and \(\dQ Z=ZJZ\) has zero diagonal.

\begin{proposition}\label{prop:symplectic}
The ring \(H_G\) has generators of degrees one and two, respectively,
\[
             v_i=Z_{ii},\qquad p_{ij}=Z_{ii}Z_{jj}+Z_{ij}^2
                    \quad(i<j).
\]
With \(p\) alternating and
\(\operatorname{Pf}(tJ+p)=\sum_{b=0}^n C_b t^{n-b}\), the defining
relations are
\begin{equation}\label{eq:sp}
           pJv=0,\qquad pJp=0,\qquad \operatorname{Pf}(tJ+p)=t^n .
\end{equation}
For infinitesimal invariants on the reduced rank-\(\le r\) locus
in \(\NN\) (\(0\le r\le n\)), set all larger principal minors
\(\det Z_{I,I}\) (polynomials in \(v,p\)) to zero.
For invariants on its reduced alternating locus add \(v=0\).

For symmetric \(Z\) the entries of \(ZJZ\) and the \((r+1)\)-minors
define a normal Gorenstein strongly \(F\)-regular scheme.
For \(r=n\) the minors are redundant.
\end{proposition}

\begin{proof}
Set \(S=\{1,\ldots,2n\}\),
\(R=\left(\begin{smallmatrix}p&v\\v^\top&0\end{smallmatrix}\right)\).
Obtain \(I'\) from \(I\subseteq S\) by appending a last index
\(*\) if \(|I|\) is odd. Then
\(c_I:=\operatorname{Pf}R_{I',I'}=\det Z_{I,I}\)
\cite[Thm.~2.3]{vGM}. Once the pairs contributing \(Z_{ij}^2\)
are fixed, the remaining diagonal factors occur with odd multiplicity,
the number of perfect matchings on the unused indices of \(I'\).

After untwisting reuse \(v,p\) for square roots on points by
\eqref{eq:orbit}. Thus \(v_i^2=Z_{ii},\ p_{ij}=Z_{ij}+v_iv_j\),
giving Kato's map \(Z=vv^\top+p\)
\cite[\S4, \(ml\) after (4.1)]{Kato}, \cite[(3.3)]{AHS}
(cf.\ \cite[\S5.1]{vGM}). We have \(\im Z=\langle v,\im p\rangle\)
since \(u^\top Z=0\) forces \((u^\top v)^2=u^\top Zu=0\).
Thus \(ZJZ=0\) says this span is isotropic, giving the two matrix
equations. The Pfaffian relation follows by squaring since \(Jp\)
is square-zero.

\emph{Contractions.}
We reduce to admissible tableaux, then separate their products
on matrices of rank at most \(r\). Modulo the two matrix equations,
\[
 \operatorname{Pf}
 \begin{pmatrix}
 R_{I',I'}&R_{I',S}\\ R_{S,I'}&tJ+p
 \end{pmatrix}=c_I\operatorname{Pf}(tJ+p).
\]
After inverting \(t\), block elimination by congruence of determinant
one leaves the top block unchanged, since
\((tJ+p)^{-1}=t^{-1}J+t^{-2}JpJ\) and \(R_{I',S}JR_{S,S\cup\{*\}}=0\)
(by \(pJp=0,\ pJv=0,\ v^\top Jv=0\)).
Comparing coefficients by the pairs from \(tJ\) gives
\begin{equation}\label{eq:contractions}
       \sum_{|A|=b} c_{I\sqcup P_A}=c_I C_b,\qquad
       P_A=\bigcup_{a\in A}\{2a-1,2a\},\quad A\subseteq\{1,\ldots,n\}.
\end{equation}
Omit overlaps, which repeat rows and columns. Impose \(C_b=0\)
for \(b>0\).

\emph{Straightening.}
Pfaffian straightening \cite[Thm.~6.5]{DCP},
\cite[Thm.~3.3(1)]{Koh} spans \(k[v,p]\) by products of \(c_I\)
for columns \(I\) of semistandard tableaux. Apply Koh to \(R\) with
an extra index \(\dagger\) after \(*\). Setting its row and column to
zero kills products using \(\dagger\). Appending \(*\) to odd columns
gives semistandard tableaux of even column lengths. Conversely starred
columns come last among columns of equal height, so deleting stars
preserves semistandardness.

Call a column \(I\) admissible if \(|I\cap\{1,\ldots,2a\}|\le a\) for all \(a\).
A violating prefix contains \(b\) full pairs and \(e<b\) empty ones.
Remove its full pairs and sum \(c_L\) over all ways to reinsert
\(b\) pairs avoiding the \(e\) empty ones. Each inclusion--exclusion
term fixes at most \(e\) pairs, so vanishes by \eqref{eq:contractions}.
Apart from \(I\), every resulting column gains a later pair. Thus
paired-letter content increases (last pair first). Row straightening
preserves it, giving termination (cf.\ \cite[Prop.~2.1]{TangeMono}).

\emph{Independence.}
Discard columns of height \(>r\), and odd columns for the alternating
locus. With \(Y=(gf_1,\ldots,gf_r)\) (\(g\in G\)), put \(Z=YDY^\top\)
for \(D=I_r\) (or all-ones plus \(I_r\) for the alternating locus).
By Cauchy--Binet the untwisted \(c_I\) becomes
\begin{equation}\label{eq:minors}
                   \sum_{|L|=|I|}\det Y_{I,L}
\end{equation}
since unequal index sets cancel in pairs and \(\det D_{L,L}=1\)
for the retained sizes, leaving the square of \eqref{eq:minors}
before untwisting. Order right torus
weights lexicographically by occurrences of \(f_1,f_2,\ldots\).
The leading minor uses the first \(|I|\) columns of \(Y\). The weight
of a leading product determines its shape \(\lambda\). Tange's integral
basis theorem \cite[Theorem~2.2(ii),(iii) and its corollary (i)]{TangeMono}
gives \(\dim\nabla(\lambda)\) independent flag products per shape
(take his \(i',i\) to be \(e_i,f_i\)).
For \(r=n\) with odd columns allowed, this exhausts cohomology by
\eqref{eq:character} since \(d(\lambda)\) counts boxes. On the other
loci restriction is onto by Proposition~\ref{prop:restriction},
and independence excludes further relations.

\emph{Ordinary minors.}
Pair successive columns \(I,H\) of semistandard tableaux on \(S\)
of even row lengths to form \(\det Z_{I,H}\). Their products span
the polynomial ring on symmetric matrices by the integral Gram matrix
straightening theorem \cite[Thm.~5.1 and Lemma~5.3]{DCP},
with tableaux transposed. Indeed \(Y\mapsto YY^\top\) for square \(Y\) is dominant
by symmetric elimination where the leading principal minors are
nonzero, followed by extraction of square roots.
Divided contractions in either column vanish modulo \(ZJZ=0\).
For \(|H|=|I|+2b\) (\(b>0\)), expanding
\(\sum_{|A|=b}\det Z_{I\sqcup P_A,H}\) along \(I\) gives complementary
sums \(\operatorname{Pf}((ZJZ)_{L,L})=0\) by multilinearity
(\(\operatorname{Pf}(M^\top JM)\) is alternating in the columns of
\(M=Z_{S,L}\), equals \(1\) on \(P_A\), and vanishes on non-paired
\(2b\)-tuples). Straightening leaves
admissible columns (height \(\le n\), or \(\le r\) via the
\((r+1)\)-minors). At \(Z=YY^\top\), Cauchy--Binet selects the first
\(|I|\) columns of \(Y\) twice at the leading weight, giving
independence. Thus the quotient injects into \(k[G]\) and cuts out the
reduced orbit closure. With the standard pinning \(a_{\omega_i}(1+z)\)
is the principal minor of \(Z\) on \(f_1,\ldots,f_i\), surviving
exactly for \(i\le r\). The omitted nodes form the tail \(i>r\), so
\(w\) negates the first \(r\) coordinates and fixes the rest.
Thus \((1-w)P\subseteq2P\) and Corollary~\ref{cor:ordinary} applies via \(z\mapsto1+z\).
\end{proof}

For \(n\ge2\) compare Koh's Pfaffian basis for a related scheme of
\(2n\)-by-\(2n\) alternating matrices in characteristic zero or
greater than \(n\) \cite[Thm.~1.1]{Koh}.

\begin{corollary}[Minimal relations]\label{cor:minimal}
In \eqref{eq:sp} one needs precisely the scalar equations
\(C_s=0\) for \(s\) a power of two with \(2s\le n+1\).
For \(n\ge3\), eliminate one variable by \(C_1=0\) and omit
one paired upper entry of \(pJp\). The remaining variables and
relations, using only upper entries, are minimal.
\end{corollary}
\begin{proof}
Modulo the matrix equations, summing \eqref{eq:contractions} for
\(I=P_A,\ |A|=i\) gives \(C_i C_j=\binom{i+j}i C_{i+j}\)
for \(i+j\le n\). Binary expansion reduces to powers of two.
If \(n<2s-1\), every \(s\)-set meets a fixed \((n-s+1)\)-set \(F\).
Inclusion-exclusion in \(C_s=\sum_{|B|=s}c_{P_B}\) gives
\(C_s=\sum_{\varnothing\ne A\subseteq F}c_{P_A}C_{s-|A|}\)
by \eqref{eq:contractions}, with \(0<s-|A|<s\).

For \(s=2^a,\ 2s-1\le n\), take \(v=0\) over \(k[x_i]/(x_i^2)\)
and \(p\) block diagonal with \(2s-1\) blocks
\(x_i\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
and zeros elsewhere. Both matrix equations hold. Summing coefficients
of square-free monomials of degree \(s\) gives \(\binom{2s-1}s=1\)
in \(k\) for \(C_s\), but \(\binom{s+j-1}j=0\) for monomial multiples
of \(C_j\) of degree \(s\) (\(0<j<s\)) since \((1+x)^{-s}=(1+x^s)^{-1}\).

For \(n\ge3\) write \(i'\) for the partner of \(i\). Modulo \(C_1\),
the \(s=2\) block test excludes \(C_2\) from any bidegree-\((0,2)\)
dependence with \(pJp\). The monomials \(p_{ia}v_{a'}\) and
\(p_{ia}p_{a'j}\) from distinct pairs \(i,a,j\) single out each vector
entry and nonpaired matrix entry, while \(p_{ia}p_{i'a'}\) occurs in
just two paired entries of \(pJp\). Thus their coefficients must agree.
The paired entries sum to \(C_1^2\). Minimality follows by bidegree in \(v,p\), since all
remaining equations have no linear terms.
\end{proof}

The same scalar rule holds for \(H_{\GL_n}^{(-1)}\), presented by
\(X^2=0,\ \det(tI+X)=t^n\) in degree-two variables. By
Corollary~\ref{cor:square-index} it suffices to give the ideal of the
reduced square-zero cone. For \(n\ge3\) Weyman \cite[Thm.~2]{Weyman}
gives these generators. For \(n=1\) the trace cuts out the origin.
For \(n=2\) work modulo the trace. Then
\(X=\left(\begin{smallmatrix}a&b\\c&a\end{smallmatrix}\right)\)
and Cayley--Hamilton gives \(X^2=(\det X)I\), with \(\det X=a^2+bc\)
irreducible since primitive and linear in \(c\).

For the scalar rule specialize \eqref{eq:sp} to \(v=0\),
\(p=\left(\begin{smallmatrix}0&X\\X^\top&0\end{smallmatrix}\right)\)
in the order \(e_1,\ldots,e_n,f_1,\ldots,f_n\). The block test
becomes diagonal. For \(n\ge3\) eliminate the trace and omit one
diagonal entry of \(X^2\). Use \(X_{ia}X_{aj},X_{ia}X_{ai}\) as
above and test the quadratic scalar at \(s=2\).

\begin{example}[The multiplication for \(\mathrm{Sp}_4\)]
For the Borel calculation\label{prop:spfour} and passage to \(G_1\) see
\cite[\S 6.18, pp.~522--523]{AJ}. Here \eqref{eq:sp} reduces to
\(p_{12}=p_{34}\) and
\begin{equation}\label{eq:spfour}
\begin{aligned}
 v_i p_{jl}+v_j p_{il}+v_l p_{ij}&=0\qquad(i<j<l),\\
 p_{12}p_{34}+p_{13}p_{24}+p_{14}p_{23}&=0 .
\end{aligned}
\end{equation}
With \(p_{34}\) eliminated this too is minimal by bidegree.
After untwisting, bidegree \((a,b)\) in \(v,p\) gives
\(\nabla(a\omega_1+b\omega_2)\) with multiplication of sections.
Indeed for \(Y=(gf_1,gf_2)\), \(Z=YY^\top\) gives the flag minors
\(v=g(f_1+f_2)\), \(p=v\wedge gf_2=gf_1\wedge gf_2\).
Under \(Z=vv^\top+p\) the axes \(p=0,\ v=0\) map onto the rank-one
and alternating closures, respectively. The images meet set-theoretically only at zero.
\end{example}

\subsection{Orthogonal rank loci}\label{subsec:bundles}
Let \(E=k^{2n}\) with form \(q=\sum x_{2i-1}x_{2i}\) and polar matrix
\(J\). For \(m=2n\) take \(V=E\). For \(m=2n+1\) take \(V=E\oplus ke\)
with form \(q(x)+a^2\) at \(x+ae\). Put \(i=m-2n\).

\begin{corollary}
For \(1\le r\le n\), with \(r\) even when \(i=0\),\label{cor:orthogonal}
the reduced rank-\(\le r\) locus \(Y_i\) in \(\NN_{\mathrm{SO}_m}\) is a
normal Gorenstein strongly \(F\)-regular orbit closure.
Its scheme-theoretic preimage in \(\NN_{\mathrm{Spin}_m}\)
under the differential of the central cover is a normal Gorenstein
orbit closure. The ordinary coordinate ring of
\(\NN_{\mathrm{SO}_m}\) has presentation \eqref{eq:sp}, now with
all variables in degree one and with \(v\) omitted for \(i=0\).
For \(n\ge3\) its minimal relation degrees above two are exactly
the powers of two \(s\ge4\) with \(2s\le n+1\).
\end{corollary}
\begin{proof}
Identify \(\Lie\mathrm{SO}(V)\) with \(\bigwedge^2 V\) via the polar
form. In order \(E,ke\) this sends
\(R=\left(\begin{smallmatrix}p&v\\v^\top&0\end{smallmatrix}\right)\)
to \(\left(\begin{smallmatrix}pJ&0\\v^\top J&0\end{smallmatrix}\right)\),
giving \cite[(4.1)--(4.2) and Prop.~4.1]{AHS}. Square zero
means \(L=\langle v,\im p\rangle\) is isotropic for \(J\) (omit
\(v\) for \(i=0\)). The form \(q\) need not vanish on \(L\).
The transpose has image \(JL\) in \(E\), so the rank is \(\dim L\).
Varying a \(J\)-isotropic \(r\)-plane containing \(L\) gives
irreducibility. We can fill it by taking \(p\) of maximal even rank,
adding \(v\) outside its image for odd \(r\). Thus the dimension is
\(r(2n-r)-\binom r2+\binom r2+ir=r(m-r)\).

As \(\im(vv^\top+p)=L\), we get the same points as on the untwisted
invariant spectrum in Proposition~\ref{prop:symplectic} (reduced
alternating locus for \(i=0\)). Both rings are reduced, so agree as
\(k\)-algebras in \(v,p\). Bihomogeneity of the \(c_I\) permits the
new grading. The plane description also gives irreducibility on the
symplectic side. Apply Proposition~\ref{prop:restriction} and
Corollary~\ref{cor:faces}.

Isotropy already bounds the rank by \(n\). In even dimension
set \(v=0\) and discard \(pJv\). The scalar relations of
Corollary~\ref{cor:minimal} remain necessary since the block test
used \(v=0\). They now have degree \(s\), and all other nonlinear
equations are quadratic.

Use the diagonal torus and split Chevalley data over \(\F_2\), with
\(\varepsilon_j=\operatorname{wt}(e_j)\),
\(\varepsilon_j\pm\varepsilon_\ell>0\) for \(j<\ell\) and
\(\varepsilon_j>0\) in odd dimension. The central cover identifies
the unique nonzero \(\F_2\)-vectors on corresponding root lines.
Thus for \(w\) negating just the first \(r\) coordinates, \(X_w\) projects to
\(\sum_{\text{odd }j<r}f_j\wedge(e_{j+1}+f_{j+1})\) (plus
\(f_r\wedge e\) if \(r\) is odd), of rank \(r\) and orbit dimension
\(r(m-r)\) by \eqref{eq:dimensions}. The label is open by
\eqref{eq:pairs}. Thus the orbit closure of \(X_w\) maps onto
\(Y_i\) by finiteness and dimension.

By \cite[Prop.~C.3.10, Lemma~C.4.1 and
Prop.~C.4.10 with its preceding paragraph]{Conrad},
\(\mathrm{Spin}_m\to\mathrm{SO}_m\) is the simply connected central
cover with kernel \(\mu_2\). Upstairs \(X_*(\widetilde T)\) is the
even-sum sublattice of \(\Z^n\). Twice the first coordinate vector
is primitive there and negated by \(w\). On \(\mu_2\) it parametrizes
the kernel, so \(\mu_2\subset(1-w)\widetilde T\).
Thus \(C_-=C=\mu_2\) and \eqref{eq:central-tangent} holds.
By Corollary~\ref{cor:translations} the cone map and its restriction
to the closure are \(\alpha_2\)-torsors. The closure lies in the scheme
preimage of \(Y_i\). Both are finite flat of rank two over \(Y_i\),
so coincide. The closure is normal by that corollary and Gorenstein
by the complete-intersection fibers and \cite[Tag~0BJL]{Stacks}.
\end{proof}

\begin{corollary}
If \(G\) has no factor of type \(E,F\),\label{cor:classical}
then \(\NN\) is normal and Gorenstein and is the scheme tangent
cone to \(\II\) at \(1\).
\end{corollary}
\begin{proof}
Normality descends along the full torsors by Corollary~\ref{cor:translations},
and Gorensteinness by \cite[Tag~0BJL]{Stacks}. By
Corollary~\ref{cor:normalcone} it thus suffices to treat simple simply
connected groups. Apply Theorem~\ref{thm:exponential} and
Corollary~\ref{cor:ordinary} in \(A,C\), the largest allowed \(r\)
above in \(B,D\), and Example~\ref{ex:change-type} with descent from
\(\SL_4\) in \(G_2\).
\end{proof}

\emph{An alternative for reduced matrix loci.}
In \(\mathfrak{sl}_m\) the square-zero rank-\(\le r\) locus is the
\(\SL_m\)-saturation of \(\operatorname{Hom}(k^m/U,U)\) for an
\(r\)-plane \(U\), \(1\le r\le m/2\). For symmetric matrices
and \(Y_i\) use \(\mathrm{Sp}(E)\) and a \(J\)-isotropic \(r\)-plane.
Saturate the divided square \(\Gamma^2 U\) in \(\Gamma^2 E\) and
\(\bigwedge^2 U\oplus U^{\oplus i}\) in
\(\ker(J:\bigwedge^2 E\to k)\oplus E^{\oplus i}\), respectively.
Omit zero fiber summands with their ambient summands. Take \(U\)
Borel-stable. In each ambient Weyl module the Levi of the plane
stabilizer generates the fiber from the highest line.

For good filtrations on ambient and fiber coordinate rings use
L\H{o}rincz \cite[\S\S4.1--4.2]{Lorincz} and, for tensor products
and symplectic restriction, Brundan \cite[Thm.~3.1 and Prop.~3.3(i)]{Brundan}.
Quotient by trace or contraction preserves goodness since each ideal
is a degree shift of the polynomial ring. L\H{o}rincz
\cite[(1.1), Thm.~1.3 with \(X=V\), then Thm.~1.2]{Lorincz}
now gives a good filtration on the saturation's coordinate ring,
then strong \(F\)-regularity and normality.
\subsection{Reducedness of the square equations}\label{subsec:reduced}

\begin{theorem}[Reducedness]
Either scheme\label{thm:reduced} \(x^{[2]}=0\) in \(\g\) or \(y^2=1\)
in \(G\) is reduced precisely when \(G\) is a product of symplectic
groups (including the empty product).
\end{theorem}
\begin{proof}
Over every test algebra, \(x^2=0\) means \(1+x\) is its own inverse.
It is then symplectic exactly when \(x\) is self-adjoint, identifying
the two schemes for symplectic groups. Apply
Proposition~\ref{prop:symplectic}. Conversely, both tangent spaces at
the origin are \(\g\), so \eqref{eq:span} forces \(G\) semisimple with
\'etale simply connected cover. Work locally at \(1\), factor by
factor (symplectic groups have no nontrivial \'etale center).

Count \(A_1,B_2\) as type \(C\). In all other types normalize the
complex invariant form \(B_0\) so shortest coroots have squared
length \(2\). Opposite root vectors pair to half the squared
coroot length, so \(q(v)=B_0(v,v)/2\) is integral on the Chevalley
lattice. Modulo two it is invariant with nonzero polarization on
\(\tfr\), since \(B_0\) pairs the simple coroots of a long-root
\(A_2\) to \(-1\). By density and scaling \(q\) vanishes on \(\NN\).
But the square equations restrict to squares on \(\tfr\), so the
Lie scheme is nonreduced.

At \(1\) the equations of \(y^2=1\) have order at least two,
so their quadratic terms, the Lie equations, span degree two of
the initial ideal. In the remaining classical types and \(G_2\),
reducedness would put \(q\) in this span by
Corollary~\ref{cor:classical}, again impossible.

For \(E_6,E_7,E_8,F_4\) use the ambient inversion chart before reduction
in the proof of Corollary~\ref{cor:models} at the highest-root
reflection (highest short root in \(F_4\)). The perpendicular systems
are \(A_5,D_6,E_7,B_3\), respectively. Thus \(M\) is the simply connected
derived group of a Levi. Its involution scheme is nonreduced at \(1\)
by the preceding cases (\(E_7\) for \(E_8\)) since nilpotent support
is closed and invariant. Under \(M\times T_-\to N'\) the fixed scheme
pulls back to the involution scheme of \(M\) times \(T_-\).
Its reduction \(\II_M\times T_-\) is stable under \(M\cap T_-\) by
Corollary~\ref{cor:translations}, so descends to a proper closed
subscheme with the same support near \(1\). Thus the involution scheme
of \(G\) is nonreduced.
\end{proof}

\section*{Scope of formal verification}\label{sec:formal-scope}
OpenAI Codex and Gemini~4 Neon agents developed the
\href{https://github.com/LucBefpon/characteristic-two-cohomology/tree/v1.0.1}{original partial formalization}.
AI agents subsequently expanded the
\href{https://github.com/LucBefpon/characteristic-two-cohomology/tree/df3714515d26650f69b14c5b5ff1b72df40fb0a2/hexagon-v2}{Lean~4.36.0 supplement}.
Its \href{https://github.com/LucBefpon/characteristic-two-cohomology/blob/df3714515d26650f69b14c5b5ff1b72df40fb0a2/hexagon-v2/Index.md}{index} lists 64 numbered or lettered results and 18 other passages.

Over any field of characteristic two, \texttt{PhaseTwo.Manuscript.main}
covers Theorem~\ref{thm:main} and Corollary~\ref{cor:field} in coordinate
rings and (4) \(\Leftrightarrow\) (6) of Theorem~\ref{thm:exponential}
for the full restricted varieties using absolute types. Over algebraically
closed \(k\) it also covers Theorems~\ref{thm:weights}--\ref{thm:exponential},
including \'etale local comparisons at matching \(k\)-points, all six
tests, the orbit refinements and both relative Frobenius postcompositions.

The \href{https://github.com/LucBefpon/characteristic-two-cohomology/tree/d1aedcb4ba38118fb3a320151dd25eec910a6084/hexagon-v2/comparisons}{comparisons} treat derived fixed vectors, sheaf splittings,
section algebras, canonical modules, Picard groups, complex forms,
the Chow pullback by the graph construction in Lemma~\ref{lem:chow}
and Spin via Clifford algebras. General embeddings in
Section~\ref{sec:orbits} still need matching with Lean's explicit
locally ringed spaces.

The supplement with comparisons (7,519 project modules) passed fresh
kernel replay and four checks of one proof export. The examples and
\href{https://github.com/LucBefpon/characteristic-two-cohomology/tree/2f8335d3ac344e7defa7374b6f0c374d5743085e/hexagon-v2/applications}{geometric applications} (111 modules), including Theorem~\ref{thm:embeddings}
on paired orbits, passed a separate replay outside that export.
Both dependency audits found only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. Proofs can differ. For example, Lean proves
(6) \(\Rightarrow\) (4) in Theorem~\ref{thm:exponential} by a parity
argument without Lemma~\ref{lem:chow}. Correspondence between the formal
statements and the manuscript, the written proofs, references and priority
require separate judgment.

\noindent\textit{Citations} use the numbering of linked arXiv or author texts unless noted.
Some page ranges and series names link to full texts.

\raggedbottom
\providecommand{\linkedtitle}[2]{\href{#2}{#1}}

\end{document}